\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}
\newcommand{\R}{\mathbb R}
\newcommand{\Hg}{\operatorname{Hg}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\HC}{\mathrm{HC}}
\newcommand{\TC}{\mathrm{TC}}
\newcommand{\GHC}{\mathrm{GHC}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\lev}{\mathrm{lev}}
\hypersetup{pdftitle={Effective finite tests for Hodge coniveau and Tate classes on arbitrary products},pdfauthor={Santiago Pineda Montoya}}
\title[Finite tests on powers]{Effective finite tests for Hodge coniveau and Tate classes on arbitrary products}
\newcommand{\bC}{\mathbb C}
\newcommand{\bQ}{\mathbb Q}
\newcommand{\bZ}{\mathbb Z}
\newcommand{\bN}{\mathbb Z_{\geq 0}}
\newcommand{\bbG}{\mathbf G_m}
\newcommand{\bSym}{\operatorname{Sym}}
\newcommand{\bGL}{\operatorname{GL}}
\newcommand{\bH}{B_{\rm H}}
\newcommand{\bM}{B_{\rm M}}
\begin{document}
\begin{abstract}
We give explicit bounds for generating the rational Hodge coniveau filtration by external products on disjoint positions. For the full cohomology of smooth projective complex varieties with sum of total Betti numbers $b$, block lengths at most $\exp(O(b^2\log(b+1)))$ suffice. Over finitely generated fields we bound the lengths for fixed and potential Tate classes by $\exp(O(n^2\log(n+1)))$, counting all cohomology and a Tate line in $n$. In characteristic zero this assumes semisimplicity on the repeated factors only. In positive characteristic we allow the arithmetic unipotent radical. When all factors can repeat, intersection ranks and top poles test simultaneous surjectivity with semisimplicity. In characteristic zero over fields without CM subfields the short potential tests themselves imply this semisimplicity. We also give a separate uniform bound for classes fixed over the base. Over finite fields we treat arbitrary smooth projective varieties without assuming Frobenius semisimplicity. Full symplectic factors admit smaller tests even with a shared auxiliary. For generalized Hodge these include support tests on primitive exterior powers, illustrated by the odd Dwork pencils.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
A class on a power may involve every factor. A uniform reduction would allow us to handle it by taking products of classes on short subproducts. For generalized Hodge the codimensions of the supports have to add up to the required codimension on the long product. The largest Hodge exponent of a rational representation can come from a different complex constituent in different factors. This makes tracking the rational filtration essential.

\subsection*{Notation and conventions}
Unless specified otherwise the varieties are smooth, projective and geometrically connected. A word is a finite list of positions labelled by varieties or cohomology groups. Its length counts positions with multiplicity. A partition into blocks gives external products on disjoint subproducts, followed by the permutation restoring the original order. The empty word represents the unit.

For a complex variety $Z$, use rational Betti cohomology. Let $M^cH^k(Z)$ be its largest rational Hodge substructure with both indices at least $c$, and let $N^cH^k(Z)$ consist of classes vanishing away from a closed algebraic subset of codimension at least $c$. Write $\CH^r$ for codimension-$r$ cycles modulo rational equivalence. The assertions $\HC(Z)$ and $\GHC(Z)$ are, respectively,
\[
 \operatorname{im}\bigl(\CH^r(Z)\otimes\Q \xrightarrow{\rm cl} H^{2r}(Z)\bigr)
     = M^rH^{2r}(Z),\qquad M^cH^k(Z)=N^cH^k(Z)
\]
for all $r$ and all $k,c\ge0$. On a Hodge substructure $W\subset H^k(Z)$ the support condition means $M^cW\subseteq N^cH^k(Z)$ in the ambient variety. The analogous class condition asks that every Hodge class of $W$ belong to the ambient cycle image.

\begin{introtheorem}\label{intro:univ}
For a nonempty list $X_1,\ldots,X_s$ over $\C$ put $b=\sum_{i,k}\dim_\Q H^k(X_i,\Q)$. There exists an explicit $B(b)\le\exp(O(b^2\log(b+1)))$ with the following property. Write $X_I$ for the product associated with a labelled word $I$ and $\tau_{\mathcal P}$ for reordering the factors of a partition $\mathcal P$ of $I$. Then
\[
 M^cH^k(X_I)=
 \sum_{\substack{\mathcal P,\ |J|\le B(b)\ (J\in\mathcal P)\\
                  \sum_J k_J=k,\ \sum_J c_J=c}}
 \tau_{\mathcal P}\left(\boxtimes_{J\in\mathcal P} M^{c_J}H^{k_J}(X_J)\right),
\]
where $k_J,c_J$ are nonnegative integers. In particular the ordinary and the generalized Hodge conjectures each reduce to the corresponding assertions on the short products.
\end{introtheorem}
The sharper bound is proved in Corollary~\ref{b:geom} using \eqref{b:eq}. The bound is uniform in the rational forms and periods. Section~\ref{cv:sec} gives a formula in terms of invariant generators and a monoid. Even for a single threefold this need not be an efficient way of deciding which cycles to seek. Our second result retains information about a specified auxiliary variety, even when its cohomology contains some of the same representations.

For a variety $Z$ over a field $K$ finitely generated over its prime field let $G_K=\operatorname{Gal}(\overline K/K)$ and $H^j(Z)=H^j_{\mathrm{\acute et}}(Z_{\overline K},\Q_\ell)$ with $\ell\ne\operatorname{char}K$. Parentheses denote Tate twists. In our convention $\Q_\ell(1)$ carries the cyclotomic character. We distinguish two targets
\[
 \begin{aligned}
 T^r_{\rm base}(Z)&=H^{2r}(Z)(r)^{G_K},\\
 T^r_{\rm pot}(Z)&=\bigcup_{[K':K]<\infty} H^{2r}(Z)(r)^{G_{K'}}.
 \end{aligned}
\]
Here $K'\subset\overline K$. Rational Tate surjectivity means equality with the image of $\CH^r(Z)\otimes\Q_\ell$ in the first case and of $\CH^r(Z_{\overline K})\otimes\Q_\ell$ in the second, for every $r$. We abbreviate the potential assertion to $\TC_\ell$. On a summand we again ask for inclusion of its classes in the ambient image.

For the next two theorems take complex varieties in the Betti setting and varieties over a number field in the arithmetic setting. Let $V_i\subset H^{w_i}(X_i)$ have odd weight $w_i$ and dimension $2g_i>0$. Assume that each is cut out by an algebraic projector zero on other degrees and has a perfect alternating pairing to the Tate line of twist $-w_i$, with algebraic evaluation and inverse tensor. These assumptions are spelled out in Section~\ref{mix:setup}. Put $S=\prod_i\Sp(V_i)$ for the product of the groups preserving the pairings. Assume, respectively,
\[
 \Hg\left(\bigoplus_i V_i\right)=S,\qquad
 \overline{\operatorname{im}\left(G_K\longrightarrow
          \GL(\bigoplus_i V_i)\right)}^{\,\mathrm{Zar},\circ}\supseteq S .
\]
The Hodge group $\Hg$ is the smallest rational algebraic group containing the Hodge circle, acting by $z^{p-q}$ on bidegree $(p,q)$ for $|z|=1$. The arithmetic condition is imposed after any finite extension needed to define the correspondences. The superscript $\circ$ denotes the identity component.

Fix an auxiliary variety $Y$. List the positive exponents $p-q$ of each $V_i$, with multiplicity, as $h_{i1}\ge\cdots\ge h_{ig_i}$. In the arithmetic case use the centered Hodge--Tate indices $2p-w_i$ at one common place above $\ell$, with $\Q_\ell(-1)$ of index one. Take $D$ to be the largest absolute centered index on all degrees of $Y$, so $D\le\dim Y$. For a tuple $\mu=(\mu_i)$ of partitions with at most $g_i$ rows each, padded by zeros, define
\[
 \mathbf b(\mu)=(|\mu_i|)_i,\qquad L(\mu)=\sum_{i,r}h_{ir}\mu_{ir},
 \qquad B_V(D)=\max_{L(\mu)\le D}\sum_i|\mu_i|.
\]
Here $|\mu_i|$ is the sum of the parts, and the empty partition is allowed.

\begin{introtheorem}\label{intro:mix}
On the summands
\begin{equation}\label{intro:words}
             \bigotimes_i V_i^{\otimes m_i}\otimes H^j(Y)
\end{equation}
for all $j$ and multiplicities, each of $\HC$ and $\TC_\ell$ is equivalent, under its respective hypothesis, to its restriction to $\mathbf m=\mathbf b(\mu)$ with $L(\mu)\le D$. In particular $B_V(D)\le D$ suffices. No independence from $Y$ is assumed.
\end{introtheorem}

\begin{introtheorem}\label{intro:ghc}
Under the Hodge hypothesis, $\GHC$ on all summands \eqref{intro:words} is equivalent to $\GHC$ on the short summands with $\mathbf m=\mathbf b(\mu)$ and $L(\mu)\le D$, together with the inclusions
\[
 P_{ik}=\ker(\Lambda^k V_i\longrightarrow\Lambda^{k-2}V_i(-w_i))
 \ \subset\ N^{c_{ik}}H^{kw_i}(X_i^k),\qquad
 c_{ik}=\frac{kw_i-\sum_{r=1}^k h_{ir}}2.
\]
Here $1\le k\le g_i$. The map is contraction with the polarization and is zero for $k=1$.
\end{introtheorem}

Theorems~\ref{cv:finite} and \ref{cv:explicit} give the preliminary bound. Corollary~\ref{b:geom} proves Theorem~\ref{intro:univ} with the sharper exponent. Section~\ref{mix:setup} contains the \hyperref[pf:mix]{proof for classes} and the \hyperref[pf:ghc]{proof for supports}.

If $D<\min_i h_{i1}$, the only short mixed test concerns $Y$. For the rank-four part of a Dwork quintic, the two columns have codimensions zero and one. At $D=3$ a new test may use one copy. At $4\le D\le6$ one must also allow the second column.

For arithmetic applications one may have no description of the group.
We give uniform reductions independent of the monodromy group. In a list with an auxiliary $Y$ the length counts only repeated factors. Semisimplicity means that each indicated $\Q_\ell[G_K]$-module is a direct sum of irreducible modules. A CM field is a totally imaginary quadratic extension of a totally real number field.

\begin{introtheorem}\label{intro:nf}
Over a number field, fix a prime $\ell$, repeated varieties $X_1,\ldots,X_s$ and one auxiliary $Y$. Write $b(Z)=\sum_j\dim H^j(Z)$. Set
\[
 n=1+b(Y)+\sum_i b(X_i),\qquad
 B_{\rm pot}=B_{\rm ar}(n),\qquad B_{\rm base}=P_n B_{\rm ar}(n)
\]
with the constants of \eqref{nf:formula} and Lemma~\ref{nf:components}.
Assume semisimplicity at $\ell$ on the repeated cohomologies. Both rational Tate spaces are generated by external products on disjoint blocks with at most $B_{\rm pot}$ or $B_{\rm base}$ repeated positions, respectively, with $Y$ used in one block. For potential classes the equivalence of surjectivity on all products with surjectivity on all short products also holds without assumed semisimplicity under the following condition. For every $i$, either $X_i$ admits a model up to geometric isomorphism over a field without CM subfields, or a complex conjugation carries $X_i$ to a variety geometrically isomorphic to a member of the list.
\end{introtheorem}

\begin{introtheorem}\label{intro:ff}
Over a finite field of characteristic $p$, take nonempty smooth projective varieties $X_i$, allowing geometric disconnectedness. Put $b=1+\sum_i b(X_i)$ and write $X^{\mathbf m}=\prod_i X_i^{m_i}$, $|\mathbf m|=\sum_i m_i$. For either Tate target, denote surjectivity in every codimension by $\mathcal T$. There is an explicit bound $B$ depending only on $b$ and the chosen target such that
\[
 \mathcal T(X^{\mathbf n})\iff
 \mathcal T(X^{\mathbf m})\quad\text{for all }\mathbf m\le\mathbf n,\quad |\mathbf m|\le B ,
\]
where the order is coordinatewise. The same bounds hold for all $\ell\ne p$ and all finite extensions of the base, without any assumption on Jordan blocks.
\end{introtheorem}
Theorems~\ref{nf:bound}, \ref{nf:fixed} and \ref{nf:short} give the
number-field implications. Theorem~\ref{ff:main} treats finite fields,
and Corollary~\ref{ff:rank} gives a test by intersection matrices for
a stronger assertion simultaneously at all coefficient primes.

\begin{introtheorem}\label{intro:fields}
Let $K$ be finitely generated over its prime field and $\ell\ne\operatorname{char}K$. Take repeated varieties $X_i$ and an optional auxiliary $Y$ used once. Set $n=1+\sum_i b(X_i)$, adding $b(Y)$ if $Y$ is present. In characteristic zero assume semisimplicity at $\ell$ on the repeated factors. In characteristic $p>0$ impose no such condition. The disjoint lengths for both rational Tate problems admit explicit choices satisfying
\[
 B_{\rm pot}\le B_{\rm base}\le \exp(O(n^2\log(n+1))).
\]
In positive characteristic, with all factors repeatable, for either problem the assertion on all products of surjectivity with semisimplicity at one prime is equivalent to the same assertion at all primes and to the finite intersection tests of Theorem~\ref{fg:transfer}.
\end{introtheorem}
See \hyperref[fg:length]{the length theorem}, \hyperref[fg:socle]{the socle criterion in characteristic zero} and \hyperref[fg:poles]{the pole formula}. The two-step estimates are retained because one may take the smaller of the applicable bounds. In particular the slope estimate over finite fields can be smaller.
\subsection{Position of the results}
Our focus in Theorem~\ref{intro:univ} is simultaneous generation with the coniveau indices, including rational descent for each factor. The symplectic results use the classical description of intertwiners by pairings \cite{LZ} and primitive highest weights \cite[\S17]{cvFH}. The transfer for rational mirror quintics with auxiliaries of low level in \cite{Monodromy} provides one point of comparison. Theorems~\ref{intro:mix} and \ref{intro:ghc} retain the shared constituents at arbitrary auxiliary level. Their proofs exhibit the maps that propagate a proposed cycle or support, without a conjectural algebraic projection on the auxiliary variety. The arithmetic and Betti assertions are separate implications.

\subsection*{Related results}
The explicit integral mirror basis and its possible intersection denominators are studied in \cite[Theorems~A--B]{Series02}. The support of the primitive rank-five block on a square of a Dwork threefold is investigated in \cite[Theorems~B and E--F]{Series07}. Theorem~\ref{intro:univ} bounds the number of positions in each disjoint block. It does not supply algebraic representatives for a basis on a block. In \cite[Theorem~A]{Series11} the starting point is a specified tuple of tensors with closed geometric orbit. The bound there counts copies of those tensors in each summand of an expression allowing contractions, and the resulting space is the invariant space of their stabilizer. To apply this to a geometric target one still needs equality with the desired invariant space. Corollary~\ref{cv:stab} concerns the stabilizer of \emph{all} short Hodge classes. It does not identify an arbitrary list of algebraic cycles with that complete input.

For recognition of the identity component, mixed words of length
$\exp(O(b\log(b+1)))$ suffice on full cohomology by
\cite[Theorem~6.2 and Corollary~6.3]{Series11}. This bound concerns the
pointwise stabilizer and allows dual positions. Our bounds for
generation on disjoint blocks answer a different question.

\section{Proof strategy and dependencies}
There are two ways of shortening a tensor. The first works with all highest vectors and a semigroup of admissible codimensions. The second extracts a single irreducible representation paired against the auxiliary cohomology. In the support problem its entire multiplicity space must be retained. An evaluation involving a second small tensor achieves this without a correspondence acting on $Y$.
\begin{figure}[H]\centering
\begin{tikzpicture}
\node[outside] (a) at (0,0) {Unipotent invariants and polarization};
\node[inside] (b) at (0,-1.7) {Rational packets and integral inequalities};
\node[result] (c) at (0,-3.4) {Preliminary bound\\Theorem~\ref{cv:explicit}};
\node[assume] (d) at (5,0) {Full joint symplectic action on the $V_i$};
\node[outside] (e) at (10,0) {Pairing diagrams and highest weights};
\node[inside] (f) at (5,-1.7) {Extreme weights of a shared constituent};
\node[inside] (g) at (10,-1.7) {Evaluation through a short mixed word};
\node[result] (h) at (5,-3.4) {Theorem~\ref{intro:mix}\\classes};
\node[result] (i) at (10,-3.4) {Theorem~\ref{intro:ghc}\\supports};
\foreach \x/\y in {a/b,b/c,d/f,e/g,e/f,f/h,f/g,g/i} \draw[arr] (\x)--(\y);
\end{tikzpicture}
\figlegend
\end{figure}
Theorem~\ref{red:tate} establishes a finite Tate test for a reductive image on the repeated factors. Theorem~\ref{odd:box} then uses specialization to separate finitely many odd Dwork pencils from a fixed auxiliary on integer boxes. The existence argument is independent of the explicit symplectic argument. The latter gives a small list in terms of the Hodge exponents and uses only the full group on the designated summands. We first treat the independent case, where one can also truncate at a specified multiplicity. We then allow an arbitrary auxiliary.

\begin{figure}[H]\centering
\begin{tikzpicture}[node distance=9mm and 8mm]
\node[assume] (z) {Characteristic zero\\semisimple repeats};
\node[outside,right=of z] (d) {Deligne in positive\\characteristic \cite{fgWeilII}};
\node[outside,right=of d] (t) {Trace formula\\\cite{fgSGA}};
\node[inside,below=of z] (a) {Specialization\\\cite{fgCad}};
\node[inside,below=of d] (b) {Central radical\\Lemma~\ref{fg:rad}};
\node[inside,below=of t] (c) {Top pole\\Lemma~\ref{fg:poles}};
\node[inside,below=of a] (p) {Components\\Lemma~\ref{fg:pack}};
\node[result,below=of b] (l) {Short words\\Theorem~\ref{fg:length}};
\node[result,below=of c] (e) {Transfer\\Theorem~\ref{fg:transfer}};
\node[result,below=of l] (f) {Theorem~\ref{intro:fields}};
\foreach \x/\y in {z/a,d/b,t/c,b/c,a/l,b/l,p/l,c/e,l/e,l/f,e/f} \draw[arr](\x)--(\y);
\end{tikzpicture}\figlegend
\caption{The arithmetic bounds. The length proof uses Lemmas~\ref{cv:orbit}, \ref{cv:highestbound}, \ref{nf:components}, \ref{ff:slopes} and \ref{ff:jordan}. Theorem~\ref{fg:socle} gives a separate way to discharge the characteristic-zero hypothesis under the short cycle tests. The sharper Betti argument is diagrammed in Section~\ref{b:entry}.}
\end{figure}

\section{Finite generation of Hodge coniveau on products}\label{cv:sec}

We now ask for supports of positive-dimensional Hodge structures.
An invariant tensor describes a substructure of level zero. In higher
level a single irreducible representation may have several conjugates
with different extreme Hodge indices. Keeping the inequalities for
\emph{all} the conjugates will make it possible to bound the number
of factors needed to generate the entire filtration.

Throughout this section varieties are smooth, projective and connected
over \(\C\), and cohomology is Betti cohomology with coefficients in
\(\Q\). For \(c\geq 0\) put
\begin{align*}
 N^c H^k(X)&=\sum_{\operatorname{codim}_X Z\ge c}
 \ker\bigl[H^k(X)\longrightarrow H^k(X\setminus Z)\bigr],\\
 M^c H^k(X)&=\sum_{D} D,\qquad
 D_\C\subseteq\bigoplus_{\substack{p+q=k\\p,q\ge c}}H^{p,q}(X).
\end{align*}
Here \(Z\) ranges over closed algebraic sets and \(D\) over rational
Hodge substructures. Write \(\mathrm{GHC}(X)\) for the equality
\(M^cH^k(X)=N^cH^k(X)\) for all \(k,c\). Deligne's rational comparison
of the two geometric coniveau filtrations
\cite[Theorem~2.1]{cvBO} writes \(N^c\) as a sum of images from smooth
proper varieties by proper pushforward with codimension shift at least
\(c\). These are Hodge substructures with both indices at least \(c\).
In particular \(N^c\subseteq M^c\). At \(k=2c\) the sources contribute
only degree zero and \(N^c\) is the span of algebraic cycle classes.
Both filtrations are multiplicative for external products. For \(M\)
one tensors the substructures. For \(N\) one takes the external product
in cohomology with supports in \(Z_1\times Z_2\), whose codimension
is the sum of the two codimensions.

\begin{thm}[Bounded generation of the rational filtration]\label{cv:finite}
Let \(X_1,\ldots,X_s\) be as above. Put
\[
 X^{\mathbf n}=\prod_{i=1}^s X_i^{n_i},\qquad
 |\mathbf n|=\sum_i n_i,\qquad b=\sum_{i,k}\dim H^k(X_i).
\]
There is a positive integer \(B=B(b)\) with the following property.
For every \(\mathbf n\), \(k\) and \(c\ge0\),
\begin{equation}\label{cv:span}
 M^c H^k(X^{\mathbf n})=
 \sum_{\sigma,\,(\mathbf n_j,k_j,c_j)}
 \sigma^*\left(\boxtimes_j M^{c_j}H^{k_j}(X^{\mathbf n_j})\right).
\end{equation}
The indices are nonnegative, their sums are
\((\mathbf n,k,c)\), and \(1\le|\mathbf n_j|\le B\). We identify the
products in the order prescribed by the labels \(i\), then allow all
permutations \(\sigma\) of slots with the same label. The empty product
gives \(\Q\) for \(\mathbf n=0\), \(k=c=0\).
Consequently
\begin{equation}\label{cv:criterion}
 \mathrm{GHC}(X^{\mathbf n})
 \ \Longleftrightarrow\
 \mathrm{GHC}(X^{\mathbf m})\quad
 \text{for every }\mathbf m\le\mathbf n\text{ with }|\mathbf m|\le B.
\end{equation}
The same equivalence holds for the ordinary rational Hodge conjecture.
\end{thm}

The assertion about generation precedes any assertion of algebraicity.
In particular the generators in \eqref{cv:span} need no algebraic
K\"unneth projectors. The theorem gives a bound in terms of representation
data below and a uniform existence statement in terms of \(b\). It
does not provide a small numerical bound for a general variety.

\paragraph{Relation to earlier arguments.}
Highest weights and levels enter Hazama's theorem for stably
nondegenerate abelian varieties with simple factors of types I and II
\cite[Theorem~5.1]{cvHa}. Abdulali \cite{cvAb} relates ordinary and
general Hodge for classes of abelian varieties, and Vial
\cite[Theorem~3.7]{cvVial} proves a strong support statement for
Lefschetz subrepresentations in the totally real case. In
Theorem~\ref{cv:finite} the object generated is the entire \emph{rational
Hodge coniveau filtration}, with the filtration index carried through
each factorization. This construction does not assert that its finite
set of tests holds. The symplectic specialization below makes the
remaining geometric requirements explicit.

\subsection{Rational substructures and the Hodge circle}

Write \(a=(i,k)\), \(W_a=H^k(X_i)\), \(d_a=k\) and \(b_a=\dim W_a\),
omitting zero summands. Let \(V=\bigoplus_a W_a\) and take \(G\) to
be the smallest \(\Q\)-algebraic subgroup of \(\mathrm{GL}(V)\) whose
real points contain the Hodge circle \(h\), acting on \(H^{p,q}\)
by \(z^{p-q}\) for \(|z|=1\). The circle lies in the identity component,
so \(G\) is connected. It preserves each summand. Inside a tensor
product of fixed weight, a rational subspace is \(G\)-stable precisely
when it is a Hodge substructure. Indeed its stabilizer is defined over
\(\Q\), and the pair \(p+q,p-q\) determines \(p,q\). The same reasoning
applies to direct sums of words of the same weight. Each \(W_a\) is
semisimple by polarization. Hence \(G\) is reductive, since its unipotent
radical acts trivially on every simple constituent of this faithful
representation. Explicitly the fixed vectors of a connected unipotent
normal subgroup in a simple module form a nonzero stable subspace,
as one sees over an algebraic closure and then descends the fixed space.

Choose a maximal torus \(T\) and a Borel subgroup containing it over
\(\overline{\Q}\), with unipotent radical \(U\). Fix an embedding
\(\overline{\Q}\hookrightarrow\C\). Conjugate the complexified circle
to a dominant cocharacter \(\mu\) of \(T_\C\), with the convention that
positive roots pair nonnegatively with \(\mu\). Let \(\Gamma\) denote
the finite image of the Galois action on the based character lattice.
To obtain this action one transports each conjugate torus and Borel
back by inner conjugacy. The ambiguity is conjugation by \(T\), which
acts trivially on its character group. The action factors through a
finite extension over which the torus splits and the chosen pair is
defined. For the representation theory used here, see \cite{cvFH,cvSpr}.

\begin{lem}[Test on a highest weight]\label{cv:packet}
Let \(D\) be a tensor word in the \(W_a\) of total cohomological degree
\(d\). Then \((M^cD)_\C\) is the sum of the full isotypic components
with highest weights \(\lambda\) satisfying
\begin{equation}\label{cv:ineq}
 \langle\gamma\lambda,\mu\rangle\le d-2c
 \qquad(\gamma\in\Gamma).
\end{equation}
Here \(M^cD\) denotes Hodge coniveau in the word itself.
\end{lem}
\begin{proof}\label{proof:loc1}
Every weight of the simple module of highest weight \(\lambda\)
is obtained by subtracting a sum of positive roots, so the largest
circle exponent on it equals \(\langle\lambda,\mu\rangle\).
The isotypic components over \(\overline{\Q}\) are canonical, and
Galois carries the one indexed by \(\lambda\) to that indexed by
\(\gamma\lambda\). The same labels and multiplicities persist after
extension to \(\C\). Every simple type appearing in a rational stable
subspace occurs there with all its conjugates. Thus \eqref{cv:ineq}
is necessary. Conversely, the sum of the indicated components descends
by Galois stability to a rational subspace. Its largest exponent is at
most \(d-2c\). Complex conjugation exchanges exponents \(e\) and \(-e\)
on that subspace, so its smallest exponent is at least \(2c-d\).
These inequalities are precisely the two required Hodge inequalities.
This argument makes no descent assertion about a single copy of an
absolutely irreducible representation.
\end{proof}

\subsection{A finite list of tensor lengths}

All symmetric algebras in this proof are ordinary commutative symmetric
algebras of complex vector spaces. Odd cohomological degree affects the
sign of a geometric permutation, which does not change a linear span.
For multiplicities \(\mathbf m=(m_a)_a\) put
\[
 A(\mathbf m)=\operatorname{Sym}
 \left(\bigoplus_a W_{a,\C}\otimes\C^{m_a}\right),\qquad
 A=A((b_a)_a).
\]
On each copy space \(\C^{m_a}\) the group acts trivially. Grade by the
number of letters of each kind \(a\).

\begin{lem}[Polarization with bounded multiplicities]\label{cv:pol}
For every multidegree \(\mathbf r=(r_a)\) and highest weight \(\lambda\),
the \(U\)-fixed vectors of \(T\)-weight \(\lambda\) in
\(A(\mathbf m)_{\mathbf r}\) are spanned by the images of vectors with
these same properties in \(A_{\mathbf r}\) under substitutions
\(\C^{b_a}\to\C^{m_a}\).
\end{lem}
\begin{proof}\label{proof:loc2}
The full homogeneous piece is spanned by products \(\prod_a w_a^{r_a}\)
with \(w_a\in W_{a,\C}\otimes\C^{m_a}\), by ordinary polarization
in characteristic zero. Each \(w_a\), viewed as a map from
\(W_{a,\C}^*\), has image of dimension at most \(b_a\). Hence it is
the image of some tensor with copy space \(\C^{b_a}\) under one such
substitution. Since the homogeneous piece is finite dimensional,
finitely many tuples of substitutions give a surjection from a direct
sum of copies of \(A_{\mathbf r}\). This surjection is \(G_\C\)-equivariant.
Complete reducibility gives an equivariant section, which lifts
the specified highest vectors as asserted.
\end{proof}

The finite generation theorem for maximal unipotent invariants
\cite[Theorem~3.13]{cvPV} applies to \(A\), a finitely generated
algebra with rational action of a connected reductive group over \(\C\).
Choose algebra generators \(f_1,\ldots,f_t\) of \(A^U\) homogeneous
for the grading and the torus action. Such a choice follows by taking
the finitely many homogeneous weight components of any generating
set, since \(T\) normalizes \(U\). Drop constants. Write
\[
 \mathbf r_j=\deg f_j,\qquad
 \ell_j=\sum_a r_{ja},\qquad d_j=\sum_a d_a r_{ja},\qquad
 \lambda_j=\operatorname{wt}_T(f_j).
\]
All \(\ell_j\) are positive. The following monoid records coniveau
alongside polynomial exponents:
\begin{equation}\label{cv:monoid}
 \mathcal S=\left\{(\mathbf e,c)\in\Z_{\ge0}^{t+1}\ \middle|\
 2c\le\sum_j e_j\bigl(d_j-\langle\gamma\lambda_j,\mu\rangle\bigr)
 \ \text{for every }\gamma\in\Gamma\right\}.
\end{equation}
It is finitely generated by Gordan's lemma. Indeed its real cone is
rational polyhedral and lies in the nonnegative orthant. Slice it by
the condition that the sum of coordinates is one and scale the finitely
many rational vertices of the resulting bounded polytope to integral
ray vectors. In any nonnegative linear combination of these vectors
subtract the integer parts of the coefficients. For an integral input
the remainder is a lattice point in a bounded region of the cone.
Together with the rays this gives a finite generating set. Fix such a
set \(\mathcal E\), omitting zero, and put
\begin{equation}\label{cv:bound}
 B_0=\max\left(\{1\}\cup
 \left\{\sum_j e_j\ell_j:(\mathbf e,c)\in\mathcal E\right\}\right).
\end{equation}
No nonzero element has \(\mathbf e=0\). Recording \(c\) in
\eqref{cv:monoid} avoids any assumption that the largest exponent
over all conjugates is additive under multiplication.

\begin{proof}[Proof of Theorem~\ref{cv:finite} for the fixed data]\label{proof:loc3}
The K\"unneth decomposition is a direct sum of rational Hodge
structures, and each component projection preserves \(M^c\).
Fix a word with \(r_a\) slots of kind \(a\). After complexification
identify it with the subspace of \(A(\mathbf r)\) of degree one in
each individually labelled copy. The isomorphism sends a pure tensor
to the product of its letters in their distinct copies. It is
\(G_\C\)-equivariant.

Take a highest vector in the word with weight satisfying
\eqref{cv:ineq}. By Lemma~\ref{cv:pol} it is a sum of substitutions
of elements of \(A^U\) of the same multidegree and weight, followed
by projection onto the individually multilinear part. Expand each
element in monomials \(f^{\mathbf e}=\prod_j f_j^{e_j}\), retaining
only terms of that multidegree and weight. Since
\(\lambda=\sum_j e_j\lambda_j\), we have \((\mathbf e,c)\in\mathcal S\).
Write this element as a sum of members
\((\mathbf e_u,c_u)\) of \(\mathcal E\). Consequently
\[
 f^{\mathbf e}=\prod_u f^{\mathbf e_u},\qquad
 \sum_u c_u=c,\qquad 1\le\sum_j e_{uj}\ell_j\le B_0.
\]
After substitution the individually multilinear part is the sum over
ordered partitions of the labels into disjoint sets, one set for
each \(u\). In a given term the \(u\)-th polynomial is projected to
degree one on the assigned labels and zero on all others. These
operations commute with \(G_\C\), so a nonzero term from that factor is
a highest vector of weight \(\sum_j e_{uj}\lambda_j\) in the indicated
subword. By \eqref{cv:monoid} and Lemma~\ref{cv:packet} it belongs to
the complexification of \(M^{c_u}\) there. The product therefore lies
in the complexification of the right side of \eqref{cv:span} with
\(B=B_0\), up to an immaterial permutation sign.

That side is a rational Hodge substructure. Its complexification is
stable under \(G_\C\), and the highest vectors just obtained generate
all components on the left by complete reducibility. The reverse
inclusion follows by external products. Equality after scalar extension
implies equality over \(\Q\).

For sufficiency in \eqref{cv:criterion}, apply multiplicativity of
geometric coniveau to each summand. Conversely, write
\(X^{\mathbf n}=X^{\mathbf m}\times Z\) and pull back a class of
\(M^c H^k(X^{\mathbf m})\) by the projection. If its pullback has
geometric coniveau \(c\) or higher, choose one closed support of
codimension at least \(c\), taking a finite union if needed. For a
general \(z\in Z\) the support meets \(X^{\mathbf m}\times\{z\}\)
in codimension at least \(c\) or misses it, by the fibre dimension
theorem applied to its components. Restriction to this fibre recovers
the original class with the required support. Finally, for \(k=2c\)
every nonzero term in \eqref{cv:span} has \(k_j\ge 2c_j\), forcing
equality for each \(j\). This proves the ordinary assertion.
\end{proof}

\subsection{Uniformity in the Betti numbers}

\begin{prop}\label{cv:uniform}
The choices in \eqref{cv:bound} can be made so that the resulting
lengths have a common upper bound depending only on \(b\).
\end{prop}
\begin{proof}\label{proof:loc4}
We prove finiteness of the complex representation data together
with the dominant circle and the image of the based Galois action.
There are finitely many lists of dimensions \(b_a\) and degrees \(d_a\).
Indeed \(s\le b\), and powers of an ample class up to the dimension
of each \(X_i\) are nonzero, so \(d_a\le 2(b-1)\). Every circle
exponent on \(V\) has absolute value at most \(2(b-1)\).

First decompose each \(W_{a,\C}\) into irreducible \(G_\C\)-modules,
keeping separate labels for the copies. Denote all blocks by \(D_u\)
and their dimensions by \(m_u\). The connected center acts by scalars
on each \(D_u\), which therefore remains irreducible for the derived
group. There are finitely many possibilities for the embedded derived
group up to a change of bases in the labelled blocks. Indeed its Lie
algebra has dimension at most \(b^2\), and the classification of complex
semisimple Lie algebras gives finitely many types in that range.
In a simple module of dimension at most \(b\) the pairing of the highest
weight with each simple coroot is at most \(b-1\), by the corresponding
\(\mathfrak{sl}_2\) string. This gives finitely many modules by highest
weight theory \cite{cvFH}. A connected complex algebraic subgroup of
a general linear group is determined by its Lie algebra.

For the central torus a bound on the number of blocks alone would
allow subtori of arbitrarily large slope. To control those slopes,
write \(G^{\mathrm{ab}}=G/G^{\mathrm{der}}\), and consider the map
\[
 \delta:G^{\mathrm{ab}}_\C\longrightarrow(\mathbf G_m)^{\#\{u\}},
 \qquad \bar g\longmapsto
       \bigl(\det(g|D_u)\bigr)_u.
\]
The determinants kill the derived group. Their restrictions to the
connected center are \(z_u^{m_u}\) in the block scalar coordinates,
so \(\delta\) has finite kernel, since the connected center surjects
onto \(G^{\mathrm{ab}}_\C\). Although the individual blocks need not
be rational, their isomorphism types are defined over \(\overline{\Q}\).
Galois permutes these types with their multiplicities. It thus permutes
the determinant characters, with identical characters on repeated
copies.

Let \(\bar\mu\) be the image of the circle in \(G^{\mathrm{ab}}_\C\).
It is a cocharacter over \(\overline{\Q}\), since a morphism of split
tori is given by integers. Its Galois translates span
\(X_*(G^{\mathrm{ab}})\otimes_\Z\Q\), with the lattice taken over
\(\overline{\Q}\). Otherwise their rational span would define a proper
subtorus over \(\Q\), by intersecting with the cocharacter lattice
and descending the saturated sublattice. Its inverse image in \(G\)
would be a proper rational subgroup containing the Hodge circle,
contrary to minimality. Inner conjugation used to choose \(\mu\) has
no effect in this quotient. Consequently the rational cocharacter
space of \(\operatorname{im}\delta\) is spanned by permutations of the
vector
\[
 \left(\sum_{e} e\dim D_u(e)\right)_u,
\]
where \(D_u(e)\) is the exponent \(e\) space for \(\mu\).
Each coordinate has absolute value at most \(2b(b-1)\). There are
only finitely many such spans and hence only finitely many image
subtori. The embedded connected center equals the identity component
of the inverse image of \(\operatorname{im}\delta\) under
\((z_u)\mapsto(z_u^{m_u})\) on the block scalar torus. Indeed it is
contained in that component and maps onto the image by a finite
isogeny, so the dimensions agree. The derived group and the connected
center generate \(G_\C\). This proves the required finiteness of the
embedded complex groups.

Finally fix a torus and Borel in each representative. The weights
of \(V_\C\) span \(X^*(T)\otimes_\Z\Q\) by faithfulness. Their pairings
with \(\mu\) are bounded integers, so only finitely many cocharacters
can occur. Every based Galois action permutes these same weights
because \(V\) is rational and inner transport preserves its isomorphism
class. Its image is therefore a subgroup of a fixed finite permutation
group acting faithfully on the weight configuration. For each of the
finitely many resulting data choose generators in \eqref{cv:monoid}
and \eqref{cv:bound} once, and take the maximum. This proves the
uniform version of Theorem~\ref{cv:finite}.
\end{proof}

\begin{cor}[A fixed auxiliary variety]\label{cv:relative}
For fixed \(X,Y\), the assertions \(\mathrm{GHC}(Y\times X^n)\) for
all \(n\ge0\) are equivalent to the assertions for \(0\le n\le B\),
where \(B\) is taken for the list \(X,Y\). No independence of Hodge
groups is needed.
\end{cor}
\begin{proof}\label{proof:loc5}
Apply \eqref{cv:criterion} to \((n,1)\). The required tests on \(X^m\)
alone follow by restricting from \(Y\times X^m\) to a general fibre
as in the proof of the theorem.
\end{proof}

\begin{cor}[Transfer to motivated varieties]\label{cv:mot}
Fix a single \(X\). If \(\mathrm{GHC}(X^m)\) holds for
\(1\le m\le B(\sum_k\dim H^k(X))\), then \(\mathrm{GHC}(Z^n)\)
holds for every \(n\) and every smooth projective \(Z\) motivated by
\(X\) in the sense of \cite{cvAra}. The assertion also holds with
ordinary rational Hodge in both places.
\end{cor}
\begin{proof}\label{proof:loc6}
Theorem~\ref{cv:finite} gives the corresponding conjecture on every
power of \(X\). These are precisely the source hypotheses of Arapura's
transfer lemma \cite[Lemma~4.2]{cvAra}. The motivation hypothesis here
is the one in its first assertion.
\end{proof}

\section{Effective bounds and the exact length of generation}\label{cv:effective}

The finiteness argument with determinants controls the possible
centres of Hodge groups. We give a second proof of uniformity which
avoids enumerating these centres. First we bound the degrees of the
highest vectors using only the derived group. Then we compare the
circle exponents, dividing the exponent cone into regions on each
of which \emph{one} conjugate computes the level of every product.
The rank of the comparison matrix controls this second step even
when there are many conjugates and generators.

\subsection{Two bounds}

More generally let the letters \(W_a\) be a finite nonempty list of
nonzero polarizable rational pure Hodge structures of weights \(d_a\),
all effective, meaning \(p,q\ge0\). Use the notation of
Section~\ref{cv:sec}, with \(b=\sum_a b_a\) and
\(h=\max_{a,p,q}\{|p-q|:W_a^{p,q}\ne0\}\). We count the number of
letters in a tensor word. Subproducts in this setting mean subwords
on disjoint sets of positions. This includes projected summands
irrespective of the algebraicity of their projectors.

Put
\begin{align*}
 R_b&=\lfloor b/2\rfloor,\qquad D_b=b(b+1)/2,\qquad
 P_b=\lfloor D_b/2\rfloor,\\
 F(N,D,m)&=\max\{2,\lceil(3N/8)\max(1,Dm)^{2D}\rceil\},\\
 L_b&=F(b^2+R_b2^{P_b},D_b,\max\{1,b-1,P_b\}),\\
 L_b^0&=F(b^2,D_b,\max\{1,b-1\}),\\
 C(r,M)&=(2M+1)^r(r+1)!\max(1,M)^r .
\end{align*}
In particular \(C(0,M)=1\).

\begin{thm}[Explicit lengths]\label{cv:explicit}
For these letters, the full filtration in \eqref{cv:span} and its
level-zero part \(M^{d/2}\) in even weight \(d\) admit the respective
bounds
\begin{align}
 B_{\GHC}(b,h)&=L_b C(R_b,hL_b),&
 B_{\HC}(b,h)&=L_b^0 C(R_b,hL_b^0).
 \label{cv:formula}
\end{align}
For the complete cohomology in Theorem~\ref{cv:finite}, one may
substitute \(h=b-1\) in both bounds. Thus
\(\exp(O(b^3\log(b+1)))\) suffices for either test in
\eqref{cv:criterion}.
\end{thm}

The indices on \(B\) refer to the corresponding applications.
The bounds concern linear spans of products, before any cycles or
supports have been constructed. For complete cohomology the inequality
\(h\le b-1\) follows from \(|p-q|\le\dim X_i\) and the distinct
nonzero powers of a hyperplane class, including the unit.
A bound on the weights \(d_a\) is unnecessary in the general
version with \(h\) specified.

\subsection{Effective control of highest vectors}

Let \(S\) be the simply connected cover of the derived group of
\(G_\C\). Write \(D=\dim S\), \(s=\operatorname{rank} S\), and let
\(P\) be the number of positive roots. The circle preserves each
polarization, hence \(G\) preserves it by rationality. Its connected
image therefore lies in the product of the corresponding special
orthogonal and symplectic groups. In particular
\[
 \operatorname{rank}G\le\sum_a\lfloor b_a/2\rfloor\le R_b,\qquad
 D\le\sum_a b_a(b_a+1)/2\le D_b,\qquad 2P=D-s.
\]
We use the following form of the orbit argument underlying degree
bounds in invariant theory. We include the separation step to avoid
any need for bounds on defining equations of \(S\).

\begin{lem}\label{cv:orbit}
Suppose \(S\ne1\) acts on a complex vector space \(R\) of dimension
\(N\), and on each root subgroup the action matrices in the additive
parameter have degree at most \(m\ge1\). Then
\(\C[R]^S\) is generated in degrees at most \(F(N,D,m)\).
\end{lem}
\begin{proof}\label{proof:loc7}
The span of the adjoint conjugates of the root vectors is an ideal
meeting each simple ideal in a nonzero vector. Thus it is the whole
Lie algebra. Choose a basis of \(D\) such conjugates. Multiplying
the corresponding one-parameter subgroups in order gives a morphism
\(\Phi:\mathbb A^D\to S\) with invertible differential at the origin,
hence dominant. Its action matrix has total degree at most \(K=Dm\),
because a product of \(D\) matrices adds at most their degree bounds.

Let \(x\) be a point where a positive-degree homogeneous invariant
does not vanish. Then the closure \(Z=\overline{Sx}\) in \(R\) misses
zero, since that invariant is constant on \(Z\). Let \(p=\dim Z\).
The polynomial map \(u\mapsto\Phi(u)x\) has rank \(p\) at the origin
by smoothness of the orbit map in characteristic zero. Restrict to a
linear \(p\)-plane on which the differential still has this rank.
The image remains dense in \(Z\), which is irreducible.

Let \(\widehat Z\subset\PP(\C\oplus R)\) be the projective closure,
with coordinates \([t:y]\). Linear forms on \(R\) have no common zero
on \(\widehat Z\), since \([1:0]\) is absent. Choose \(p+1\) such
forms \(u_0,\ldots,u_p\) with no common zero there, successively
avoiding all components of the preceding intersection. The morphism
\[
 [t:y]\longmapsto[t:u_0(y):\cdots:u_p(y)]
\]
has closed image and finite fibres. Indeed each fibre is projective
and lies in the affine open where a selected nonzero target coordinate
pulls back to a nonvanishing linear form. Thus the image is an
irreducible hypersurface in \(\PP^{p+1}\) missing \([1:0:\cdots:0]\).
Its affine equation \(f\) has \(f(0)\ne0\). Write \(\delta=\deg f\).
Pullback along the dense parametrization by the chosen \(p\)-plane
embeds the filtered affine coordinate ring in \(\C[z_1,\ldots,z_p]\),
multiplying the degree bound by at most \(K\). For \(j\ge\delta\)
this gives
\[
 \binom{j+p+1}{p+1}-\binom{j-\delta+p+1}{p+1}
 \ \le\ \binom{Kj+p}{p}.
\]
Indeed the relations of degree at most \(j\) are the multiples of
\(f\) by polynomials of degree at most \(j-\delta\). Comparing
coefficients of \(j^p\) gives \(\delta\le K^p\), also for \(p=0\).

The polynomial \(1-f(u_0,\ldots,u_p)/f(0)\) is one on \(Z\)
and zero at the origin. Averaging over a compact real form of \(S\)
preserves both values and the degree bound. The average is invariant
under \(S\) by Zariski density. Some positive-degree homogeneous
component is therefore nonzero at \(x\), in degree at most \(K^D\).
This proves the null-cone bound \(\sigma(R)\le K^D\), with the
constant invariant ring case immediate. Derksen's theorem
\cite[Theorem~1.1]{cvDer} gives the generating degree
\[
 \beta(R)\le
 \max\{2,(3/8)\dim(\C[R]^S)\,\sigma(R)^2\},
\]
where the dimension is Krull dimension, at most \(N\). This proves
the lemma.
\end{proof}

Put \(E=\bigoplus_a W_{a,\C}\otimes\C^{b_a}\), so
\(A=\C[E^*]\), and let \(F_i\) be the irreducible \(S\)-modules of
fundamental highest weights \(\omega_i\), with highest vectors \(v_i\).
Consider the representation
\[
 R=E^*\oplus\bigoplus_{i=1}^{s} F_i .
\]
Using the cover allows every fundamental weight, even if some do
not descend to the given derived group.

\begin{lem}\label{cv:highestbound}
The algebra \(A^U\) has multihomogeneous \(T\)-weight generators of
length at most \(L_b\). For \(A^S\) one may use \(L_b^0\).
For \(S=1\) both lengths may be replaced by one.
\end{lem}
\begin{proof}\label{proof:loc8}
Restriction of \(\C[R]^S\) at \((v_i)_i\) takes values in \(A^U\)
because the positive maximal unipotent of \(S\) fixes all the \(v_i\)
and maps onto \(U\). To check surjectivity let \(f\) be a homogeneous
highest vector in \(A\) with restricted highest weight
\(\sum_i n_i\omega_i\). In
\(\bigotimes_i\operatorname{Sym}^{n_i}F_i\) the tensor
\(\bigotimes_i v_i^{n_i}\) generates a simple submodule of that weight.
Its highest space is one-dimensional, since attaining the sum of
highest weights forces every letter to be highest. Send this vector
to \(f\) by an equivariant map, extended by zero on a complementary
submodule using complete reducibility. Evaluating the map on
\(\bigotimes_i y_i^{n_i}\) and evaluating the resulting polynomial at
\(\xi\in E^*\) gives an invariant polynomial in \((\xi,(y_i))\).
Its restriction is \(f\). Decomposing into highest weights proves
surjectivity. Restriction can only decrease total degree.

For each positive coroot \(\alpha^\vee\), its height is at most
\(P\). In fact a positive nonsimple coroot admits subtraction of a
simple coroot with positive pairing against the corresponding simple
root, leaving a positive coroot by the root-string property. Iterating
gives distinct positive coroots down to height one. The Weyl
dimension formula, with \(\rho\) the sum of fundamental weights,
now gives
\[
 \dim F_i=\prod_{\alpha>0}
 \left(1+\frac{\langle\omega_i,\alpha^\vee\rangle}
                  {\langle\rho,\alpha^\vee\rangle}\right)\le2^P,
\]
because each numerator in the fraction is at most the height in
the denominator. On \(F_i\) the largest eigenvalue of any coroot
is at most \(P\). Indeed one can move the coroot to the dominant
chamber, where its maximum is attained on \(\omega_i\). The
\(\mathfrak{sl}_2\) strings then bound the degree of the root
exponential by \(P\). On \(E^*\) the degree is at most \(b-1\),
since a root vector acts nilpotently on each of the original dual
letters. These are the usual root and highest weight computations
of \cite{cvFH,cvSpr}.

If \(S\ne1\), apply Lemma~\ref{cv:orbit} with
\(N=\sum_a b_a^2+\sum_i\dim F_i\) and
\(m=\max(1,b-1,P)\). This gives the asserted bound by the preceding
estimates. For \(A^S\) use only \(E^*\) and \(m=\max(1,b-1)\).
In either algebra taking the multidegree and weight components
preserves membership because the grading tori and \(T\) normalize
the corresponding group. The components still generate, since their
span contains the original generators. If \(S=1\), both algebras
are polynomial on the letters.
\end{proof}

\subsection{Integral points in the comparison regions}

A count of the generators of \(A^U\) could be much larger than
their degree bound. The following observation removes this count.
A nonzero element of an additive monoid in a nonnegative orthant
is called an atom if it is not a sum of two nonzero elements.

\begin{lem}\label{cv:atoms}
Let \(J\) be an integral matrix of rank \(r\) with entries of absolute
value at most \(M\), and let \(q\) be the number of distinct columns.
An atom of
\(\{e\in\Z_{\ge0}^{t}:Je\ge0\}\) has coordinate sum at most
\[
 q(r+1)!\max(1,M)^r\le C(r,M).
\]
Equality constraints are allowed by adjoining the opposite rows.
\end{lem}
\begin{proof}\label{proof:loc9}
Sum the coordinates within each class of identical columns.
Every decomposition of this shortened vector lifts, by distributing
the requested numbers of occurrences within each class. An atom
therefore maps to an atom. The entries in \(r\) independent rows
determine a column, so \(q\le(2M+1)^r\).

Work with the shortened cone in \(\R^q\). If an extreme ray has
support of size \(k\), the rows active on this support have rank
\(k-1\) there. Otherwise one could perturb a point of the ray in
two opposite directions independent of the ray while preserving
the equalities and the finitely many strict inequalities.
Thus \(k\le r+1\). Taking maximal minors of \(k-1\) independent
rows on the support gives a nonzero integral vector along the ray,
up to sign. Its coordinates are bounded by
\((k-1)!\max(1,M)^{k-1}\) by determinant expansion, including the
empty minor for \(k=1\). The primitive ray vector has no larger
coordinates, hence coordinate sum at most
\((r+1)!\max(1,M)^r\).

Every point of the cone is a nonnegative combination of its primitive
ray vectors, as follows by slicing at coordinate sum one. At most
\(q\) rays are needed, since a linear dependence allows one coefficient
to be reduced to zero while keeping the others nonnegative. If an
integral atom admits a coefficient at least one, subtracting the
corresponding primitive ray shows that it must equal that ray.
Otherwise summing the bounds over the at most \(q\) rays proves the
claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cv:explicit}]\label{proof:loc10}
Use the \(f_j\) in Lemma~\ref{cv:highestbound} for \(A^U\), with
lengths bounded by \(L=L_b\). Put
\[
 x_{\gamma j}=\langle\gamma\lambda_j,\mu\rangle,\qquad
 a_{\gamma j}=(d_j-x_{\gamma j})/2 .
\]
Each conjugate occurs in the same multidegree of the symmetric
algebra, which has a rational form by using rational copy spaces.
Its highest circle exponent has absolute value at most \(h\ell_j\),
is at most \(d_j\), and is congruent to \(d_j\) modulo two. Thus
all \(a_{\gamma j}\) are nonnegative integers. The index available
for \(e\) in \eqref{cv:monoid} is
\[
 c_{\max}(e)=\min_\gamma\sum_j a_{\gamma j}e_j .
\]
Choose one minimizer \(\eta\) at \(e\). The entire region where
\(\eta\) is a minimizer is given by \(e\ge0\) and
\[
 J_\eta e\ge0,\qquad
 (J_\eta)_{\gamma j}=a_{\gamma j}-a_{\eta j}
                 =(x_{\eta j}-x_{\gamma j})/2 .
\]
Its entries have absolute value at most \(hL\), and its rank is at
most \(\min(\operatorname{rank}G,|\Gamma|-1)\), since each row
evaluates a linear functional on the same \(\lambda_j\).

Decompose \(e=\sum_u e_u\) into integral atoms \emph{in this region},
by induction on the coordinate sum. Then
\[
 c_{\max}(e)=\sum_j a_{\eta j}e_j
            =\sum_u c_{\max}(e_u).
\]
For any requested \(0\le c\le c_{\max}(e)\), assign to each \(u\)
in turn the smaller of \(c_{\max}(e_u)\) and the unassigned remainder.
This gives nonnegative integers \(c_u\) summing to \(c\). Each
\((e_u,c_u)\) lies in \eqref{cv:monoid}, and by Lemma~\ref{cv:atoms}
its length is at most \(LC(R_b,hL)\). Ties among minimizers cause
no problem, since the whole decomposition uses one closed region.
This is the required bounded generating set. Lemma~\ref{cv:pol}
and the individually multilinear projection used in the proof of
Theorem~\ref{cv:finite} apply without change to the effective letters.

For ordinary Hodge classes use \(A^S\) in place of \(A^U\).
Every weight \(\chi_j\) of a generator is now a character of
\(G^{\mathrm{ab}}_\C\). The product is \(G_\C\)-invariant precisely
when
\[
 \sum_j e_j\chi_j=0
 \quad\Longleftrightarrow\quad
 \sum_j e_j\langle\gamma\chi_j,\mu\rangle=0
                  \quad(\gamma\in\Gamma).
\]
Indeed the conjugates of the circle span the rational cocharacter
space of the abelianization by minimality, as in the proof of
Proposition~\ref{cv:uniform}. Equivalently, a character vanishing
on all these cocharacters has all its conjugates trivial on the
circle, and the intersection of their kernels descends to a rational
subgroup containing the circle. The matrix has rank at most
\(\dim G^{\mathrm{ab}}\) and entries bounded by \(hL_b^0\).
Lemma~\ref{cv:atoms} gives the second bound. In a word of fixed
weight, rational invariance under the circle is equivalent to
being of type \((d/2,d/2)\), which forces even weight for a nonzero
class. Polarization for invariants follows from the same equivariant
splitting as in Lemma~\ref{cv:pol}. This proves both assertions.
Finally \(\log L_b=O(b^2\log(b+1))\) and \(R_b\le b\), giving the
stated growth rate.
\end{proof}

\subsection{A terminating procedure and the role of relations}

For actual input one can use \(F(N,D,m)\) with the dimensions
and root-string degrees in the proof, then the actual numbers of
distinct columns, ranks and largest entries for each \(J_\eta\).
In particular when the comparison rows vanish the original generator
length suffices. A generator of high polynomial degree need not force
a test on as many varieties. We now describe how to account even for
linear dependencies which arise only after passage to multilinear
tensors.

\begin{prop}[Exact length for the product span]\label{cv:exact}
Given the split representation matrices of the labelled letters
over a number field, the based root datum, the based Galois image
and the dominant circle, one can compute the least positive uniform
length in \eqref{cv:span} for all tensor words, and separately for
level zero. The same procedure computes the least lengths for
complete cohomology with its indicated labels.
\end{prop}
\begin{proof}\label{proof:loc11}
All operations below may be performed over a common splitting field,
enlarged to contain the finitely many matrix entries. The actual
Hodge filtration in a period basis is unnecessary.

\smallskip
\noindent\emph{Generators and relations.}
In each multidegree through the bound of Lemma~\ref{cv:highestbound},
decompose into torus weights and solve for the joint kernel of the
positive simple root operators. These generate the positive nilpotent
Lie algebra, and exponentiation detects invariance under the connected
unipotent group. For \(A^S\) use both signs. Multiplying the previously
retained polynomials in all possible lower-degree combinations and
taking a complement in each kernel discards redundant generators.
The degree bound proves termination and generation. To compute the
ideal of relations, introduce variables \(Y_j\) and eliminate the
letter variables \(X\) from
\((Y_j-f_j(X))_j\subseteq K[X,Y]\), with \(K\) the working field.
Substitution identifies the quotient with \(K[X]\), so intersection
with \(K[Y]\) gives the kernel. A Gr\"obner basis for an elimination
order computes this intersection by the elimination theorem
\cite[Chapter~3, \S1]{cvCLO}. Termination follows from the ascending
chain condition on monomial ideals.

\smallskip
\noindent\emph{Index and length.}
For every \(\eta\), enumerate the nonnegative integral vectors up to
the coordinate-sum bound in Lemma~\ref{cv:atoms} and keep those in
its region. Attach all indices from zero to \(c_{\max}(e)\) to each
nonzero vector. The union generates \(\mathcal S\) by the proof of
Theorem~\ref{cv:explicit}. Delete exactly the elements which split
as two nonzero members of \(\mathcal S\), by checking their finitely
many coordinatewise subvectors. Any atom must belong to every
generating set, and repeated splitting terminates. The survivors
are exactly the Hilbert basis, giving \eqref{cv:bound}.
For ordinary classes use the character kernel alone.

\smallskip
\noindent\emph{Linear relations between all partitions.}
Let \(I\) be a nonempty set of labelled positions,
\(W_I=\bigotimes_{i\in I}W_{a_i}\) in a chosen order. Compute
\[
 Q_I^c=
 \frac{M^cW_I}{
 \displaystyle\sum_{\varnothing\ne J\subsetneq I}\ 
 \sum_{u=0}^{c}
 \sigma_J\bigl(M^uW_J\otimes M^{c-u}W_{I\setminus J}\bigr)} .
\]
Here \(\sigma_J\) restores the chosen order. For cohomology it carries
the sign of each interchange of odd letters. To compute \(M^c\) after
scalar extension, take the highest weight kernels, retain the weights
of Lemma~\ref{cv:packet}, and close their full kernels under the
negative simple root operators until the span stabilizes. Complete
reducibility gives precisely the required isotypic spaces, with all
multiplicities. Rational descent is automatic for the full spaces
even when an individual simple module has nontrivial Schur index.
Matrix ranks then compute each quotient dimension.

Any decomposition into at least two blocks belongs to the denominator
by grouping blocks. Conversely, vanishing of the quotient expresses
the entire space using strictly smaller words. Thus the largest
\(|I|\) with \(Q_I^c\ne0\), or one if larger, is the least positive
length by induction. It suffices to enumerate through the preceding
bound and through \(0\le 2c\le\sum_{i\in I}d_{a_i}\). For the
ordinary version retain only equality, since in a nonzero summand
both parts must also attain equality. For complete cohomology the
K\"unneth projections split the product span into these same word
spans. Indeed every projected product is the product of the
corresponding projected subwords, and each subword embeds in its
cohomology group. This proves exactness in that case as well.
\end{proof}

This computes the least length for generation by disjoint products
and permutations. A geometric proof may additionally use a diagonal
map or a correspondence, so the least length for a particular
algebraicity argument may be smaller. No generation algorithm here
decides the existence of the required supports. Nor does the procedure
recover the Hodge group from equations. For instance a sufficient
certificate for a proposed rational group consists of explicit
Hodge tensors whose common stabilizer has this identity component,
together with a proved lower bound containing that component inside
the Hodge group. The two inclusions force equality. A lower bound
proved only at a very general fibre does not give that inclusion at
a specified fibre.

\subsection{Recognition of the group and comparison at a prime}

The ordinary bound has another use when the group itself is unknown.
Here the additional input is a list of rational Hodge spaces in
bounded degree, without any specified group.

\begin{cor}[Bounded stabilizer test]\label{cv:stab}
The pointwise stabilizer in \(\GL(V)\) of all rational Hodge classes
in the labelled words of length at most \(B_{\HC}(b,h)\) is precisely
\(G\). In particular a list of bases of those spaces, if proved
complete, determines equations for the embedded group.
\end{cor}
\begin{proof}\label{proof:loc12}
Call the stabilizer \(H\). By the ordinary part of
Theorem~\ref{cv:explicit}, \(H\) fixes the invariants in every
\(V^{\otimes k}\). In detail, the word decomposition is \(G\)-stable
and the invariants in every word are its rational Hodge classes.
Here one can use ordinary positional permutations, since the Koszul
sign is a fixed scalar on each chosen word. Products and these
permutations commute with the ambient linear action, even before
we know that \(H\) preserves the letters. Each \(G\)-invariant nondegenerate polarization
identifies a letter with its dual as a \(G\)-module. Their direct sum
gives a \(G\)-equivariant isomorphism \(V^*\to V\), itself a fixed
tensor in \(V^{\otimes 2}\). It is therefore \(H\)-equivariant.
Thus \(H\) fixes every \(G\)-invariant in any mixed tensor space.

For completeness, put \(L=\GL(V)\) and choose finitely many defining
equations for \(G\) in \(\Q[L]\). All belong to a finite-dimensional
right-translation module \(M\) of functions with a common denominator
\(\det^j\) and numerators of bounded degree. Write
\(I=M\cap I(G)\). The stabilizer in \(L\) of the subspace \(I\)
equals \(G\). Indeed right translation by \(g\in G\) preserves
vanishing on \(G\), and evaluating translates of the equations at
the identity proves the reverse inclusion. By reductivity choose
a \(G\)-equivariant projection \(M\to I\), viewed as an element
of \(\End M\). This module embeds \(L\)-equivariantly into a finite
direct sum of mixed tensor spaces. To see this, each row of coordinate
functions under right translation is a copy of the standard module,
symmetric powers split off tensor powers in characteristic zero,
and \(\det^{-j}\) is a tensor power of the top exterior power of
\(V^*\). Dualizing and tensoring these direct summands gives the
assertion for \(\End M\). Thus \(H\) fixes the projection and preserves
its image \(I\). We obtain \(H\subseteq G\), and the other inclusion
is immediate. All these arguments commute with extension of scalars.
\end{proof}

\begin{cor}[A finite comparison test]\label{cv:comparison}
Suppose the letters are the complete cohomology of smooth projective
varieties over a number field \(K\), with a fixed complex embedding.
Identify Betti and \(\ell\)-adic spaces by comparison. Let
\(\rho_a\) be the action on the letter of degree \(d_a\), and
\(\chi_\ell\) the cyclotomic character on \(\Q_\ell(1)\).
Let \(H_\ell\) be the Zariski closure over \(\overline{\Q}_\ell\)
of the subgroup
\[
 \left\{\bigoplus_a u^{d_a}\rho_a(\sigma):
     \sigma\in\operatorname{Gal}(\overline K/K),\
     u^2=\chi_\ell(\sigma)\right\}.
\]
Then \(H_\ell^\circ\subseteq G_{\overline{\Q}_\ell}\) if and only
if all Hodge classes in the words through \(B_{\HC}(b,b-1)\)
become fixed after a finite extension, with their usual Tate twists.
This inclusion suffices for the same conclusion on all powers.

If, independently, \(G_{\overline{\Q}_\ell}\subseteq H_\ell^\circ\)
and ordinary rational Hodge holds through this length, then rational
Tate holds for all products, both for classes fixed over finite
extensions and for classes fixed over \(K\).
\end{cor}
\begin{proof}\label{proof:loc13}
On each even-weight word the normalization is exactly the action
after twisting by half its weight. Both choices of square root give
the same action there. For such a vector, being fixed over some finite
extension is equivalent to being fixed by \(H_\ell^\circ\).
A finite orbit under the dense subgroup remains finite on taking
Zariski closure, so the identity component fixes it pointwise.
Conversely, a vector fixed by the identity component has a finite
orbit, and continuity gives an open stabilizer. Apply
Corollary~\ref{cv:stab} after scalar extension. This proves the
equivalence without requiring reductivity of \(H_\ell\).

Under the last hypotheses Theorem~\ref{cv:finite} supplies algebraic
cycles spanning every Hodge class space. Their classes can be
represented over \(\overline K\). Indeed any integral subvariety
gives a complex point of a projective Hilbert scheme for a fixed
Hilbert polynomial, defined over \(\overline K\). Stratify its
reduction into smooth connected locally closed strata over
\(\overline K\), by successively taking smooth loci and their
complements. The stratum containing the complex point remains
connected over \(\C\) and has a point over \(\overline K\) by
the Nullstellensatz. Restrict the flat universal family to this
stratum. Its cohomology class restricts to the classes of its
fibres, by flatness and compatibility of cycle classes with regular
pullback \cite[Chapters~10 and 19]{cvFulton}. The two inclusions
of fibres into the product with the stratum are homotopic over
\(\C\), so the two cycles have the same class.
Each cycle so obtained is defined over a finite extension. Thus
the bounded comparison test gives equality of the two connected
groups under the stated lower inclusion. Their invariants in each
even word agree after scalar extension and hence over \(\Q_\ell\)
by comparison and faithful scalar extension. The chosen cycles
span the space fixed over finite extensions. For a \(K\)-fixed
linear combination, choose a common finite Galois field of definition
and average its cycles by corestriction divided by the extension
degree. This preserves the class and gives cycles over \(K\) with
\(\Q_\ell\)-coefficients. This last division makes no assertion
about integral Tate.
\end{proof}

\subsection{Lower bounds and the significance of the letters}

We give one obstruction for complete cohomology and another for
projected summands. Both concern the numerator and denominator in
Proposition~\ref{cv:exact}. Neither implies the existence of a
nonalgebraic Hodge class.

\begin{prop}[Unbounded length for complete cohomology]\label{cv:weil}
For every even \(n\ge2\) there exists a complex abelian variety \(A\)
of dimension \(n\) for which both lengths of
Proposition~\ref{cv:exact} are at least \(n\). Here
\(b=2^{2n}\), so this gives \(\tfrac12\log_2 b\) along this sequence.
\end{prop}
\begin{proof}\label{proof:loc14}
We use the special unitary group of a general abelian variety of
Weil type, cf.\ \cite[Theorem~1.14]{cvMil}. We recall a construction
to make the existence and the representation explicit. Put
\(K=\Q(i)\), \(V=K^n\), and
\(H(v,w)=\bar v^{\,t}Jw\) with
\(J=\operatorname{diag}(I_{n/2},-I_{n/2})\).
On the lattice \(\Z[i]^n\) the alternating form
\(\psi(v,w)=\operatorname{Im} H(v,w)\) is integral. The complex
structure \(J_0=iJ\) preserves \(\psi\), and
\(\psi(v,J_0v)=\bar v^{\,t}v>0\) for \(v\ne0\). The same two
Riemann bilinear relations hold for every \(gJ_0g^{-1}\) with
\(g\in SU(H)(\R)^\circ\). Thus the resulting complex tori are
polarized abelian varieties by the Riemann criterion.

The circle for \(J_0\) is
\(\operatorname{diag}(zI_{n/2},\bar zI_{n/2})\), up to inversion.
Its conjugates by the indicated real group generate a Zariski
dense subgroup of \(SU(H)\). Indeed the Lie algebra of the complex
closure contains the nonzero infinitesimal circle and is stable
under the real adjoint action, hence is an ideal in the simple
algebra \(\mathfrak{sl}_n(\C)\). For a proper rational algebraic
subgroup the set of \(g\) whose conjugate circle it contains is
closed with empty interior. If it contained an open set, real
analytic continuation on the connected parameter group for each
point of the circle would put every conjugate in that subgroup.
There are countably many rational algebraic subgroups, so the Baire
theorem gives a choice with Hodge group \(SU(H)\). Passing to the
dual representation for \(H^1\) does not change that group.

Over \(\C\), \(H^1(A)\) is \(U_0\oplus U_0^*\) for the standard
module of \(\SL_n\). This follows by splitting the two embeddings
of \(K\), which are paired by the form. In the word of \(n\)
degree-one slots, the alternating determinant tensor in
\(U_0^{\otimes n}\) is a nonzero invariant. In contrast, projection
of any invariant on \(k\) slots to \(U_0^{\otimes k}\) is zero for
\(0<k<n\). The scalar centre \(\boldsymbol\mu_n\) acts there by
the nontrivial character \(\zeta\mapsto\zeta^k\).
Consequently the determinant survives the quotient of
Proposition~\ref{cv:exact} after scalar extension, hence that
rational quotient is nonzero. Projection to the degree-one slots
excludes products using other cohomological degrees. The total
Betti number is \(2^{2n}\) by the exterior algebra description of
the cohomology of a complex torus.
\end{proof}

\begin{example}[Fixed dimension and varying level]\label{cv:cm}
Even among geometric summands, the dimension of the letters alone
does not suffice. Let \(E_0\) be the elliptic curve with lattice
\(\Z[i]\). The action of \(i\) on \(H^1(E_0)\) splits it over
\(\Q(i)\) into conjugate lines \(L_+\), \(L_-\) of circle exponents
\(1,-1\). For \(m\ge1\) take the rational summand \(T_m\) of
\(H^1(E_0)^{\otimes m}\) whose complexification is
\(L_+^{\otimes m}\oplus L_-^{\otimes m}\). Its projector is the sum
of the two conjugate tensor powers of the eigenspace projectors.
These are polynomials in the algebraic action of \(i\), with
coefficients in \(\Q(i)\), and the sum has rational coefficients.
The degree-one projectors on the curve are obtained by subtracting
the point and fundamental projectors from the diagonal. Thus these
are algebraic projected summands of powers of a single elliptic curve.

For coprime positive \(a,b'\) use only \(T_a,T_{b'}\), of combined
dimension four. In \(b'\) copies of the first and \(a\) of the second
choose the exponents \(+a\) and \(-b'\), respectively. The resulting
line is contained in the complexification of a rational Hodge class
space, since its conjugate and itself descend together and both are
of type \((ab',ab')\). For a product of shorter Hodge classes to
have a nonzero component on that line, a proper nonempty block would
require \(ra=sb'\) with \(0\le r\le b'\) and \(0\le s\le a\).
Coprimality excludes this. The required length is at least \(a+b'\).

In this example \(a+b'\) is the exact length for both filtrations.
To check the upper bound, decompose the complex word into lines with
letters of signed exponents \(\pm a,\pm b'\). A line of total weight
\(d\) and signed sum \(x\) has capacity \((d-|x|)/2\), since the
conjugate pair descends. It suffices to partition each signed list
into blocks of length at most \(a+b'\) whose sums have the same weak
sign, so that the capacities add. Reverse all signs if needed to
have \(x\ge0\), and remove opposite pairs of the same kind. If all
remaining signs agree, use singletons. Otherwise interchange the
names if needed so that there are \(r\) copies of \(+a\) and \(s\)
of \(-b'\). While \(r+s>a+b'\), either \(r\ge b'\) and \(s\ge a\),
in which case remove a zero-sum block of size \(a+b'\), or \(s<a\)
and \(r>b'\), in which case removing one positive singleton still
leaves a nonnegative sum. Indeed \(r<b'\) would force \(s<a\)
by \(ra\ge sb'\), contradicting the length condition. Induction
finishes the partition. For \(x=0\) every resulting sum must vanish.
The same distribution of the requested index as in the proof of
Theorem~\ref{cv:explicit} gives the full filtration assertion.

The two conjugate lines in the lower bound are algebraic. On a pair of
elliptic factors the degree-one part of the diagonal has nonzero
components on both \(L_+\otimes L_-\) and \(L_-\otimes L_+\) by
perfect duality. Applying \(i\) to one factor separates these
components over \(\Q(i)\). Products of \(ab'\) such pairs and
permutations supply the chosen line and its conjugate, and equality
of the corresponding spans descends to \(\Q\). Thus a long block
can occur for entirely algebraic reasons once finer slots are
hidden in the choice of letters.
\end{example}

\section{Primitive support tests for symplectic cohomology}\label{cv:spsec}

For a full symplectic group the bounded factors can be written down
without computing the invariant algebra. We first state the geometric
assumptions. Let \(X_i\) have odd dimension \(d_i\). Suppose that its
only odd cohomology is \(V_i=H^{d_i}(X_i)\) of dimension \(2g_i>0\),
and that its even cohomology is spanned by algebraic classes. Let \(Y\)
be smooth projective, possibly a point, and require the following
identity of the joint Hodge group in its given representation:
\begin{equation}\label{cv:joint}
 \Hg\left(\bigoplus_i V_i\oplus H^*(Y)\right)
   =\left(\prod_i \Sp(V_i)\right)\times \Hg(H^*(Y)).
\end{equation}
Here the group of a graded space is defined by the circle used above
and the symplectic forms are the middle cup products. A repeated
\(X_i\) is handled by the exponent \(n_i\), with one group acting
diagonally on all those slots.

The circle exponents on \(V_i\) occur in opposite pairs. Write the
positive half, with repetitions, as
\(d_i\ge a_{i1}\ge\cdots\ge a_{ig_i}\ge1\). They are all odd.
For \(1\le j\le g_i\) put
\begin{align}
 P_{i,j}&=\ker\left(\bigwedge^j V_i
     \xrightarrow{\ \Lambda_i\ }
     \left(\bigwedge^{j-2}V_i\right)(-d_i)\right)
        \ \subset H^{jd_i}(X_i^j),\label{cv:primitive}\\
 L_{i,j}&=\sum_{v=1}^j a_{iv},\qquad
 c_{i,j}=\frac{jd_i-L_{i,j}}2 .\label{cv:levels}
\end{align}
The target is zero for \(j=1\). With \(\psi_i(v,w)=\int_{X_i}v\cup w\),
the map \(\Lambda_i\) sums the terms
\((-1)^{r+s-1}\psi_i(v_r,v_s)\) times the wedge with letters \(r,s\)
omitted, over \(r<s\). The inclusion takes a wedge to the alternating
tensor divided by \(j!\), then uses external products. Thus the
exterior power here is the ordinary one on the vector space. The
geometric action of a transposition on odd middle cohomology includes
the Koszul sign.

\begin{thm}[Exact symplectic tests]\label{cv:symplectic}
Under \eqref{cv:joint}, for every \(\mathbf n\) one has
\[
 \mathrm{GHC}\left(Y\times\prod_i X_i^{n_i}\right)
 \quad\Longleftrightarrow\quad
 \begin{cases}
 \mathrm{GHC}(Y),\\
 P_{i,j}\subseteq N^{c_{i,j}} H^{jd_i}(X_i^j)
    & (1\le j\le\min(g_i,n_i),\ \text{all }i).
 \end{cases}
\]
In particular one test for each \(i,j\) with \(c_{i,j}>0\) suffices
for the whole tower over \(Y\). For the ordinary rational Hodge
conjecture only the condition on \(Y\) is needed.
\end{thm}

\begin{proof}\label{proof:loc15}
Fix \(i\) temporarily and omit its index. Choose a symplectic basis
\(e_1,\ldots,e_g,f_1,\ldots,f_g\) over \(\C\) in which the circle has
exponents \(a_1,\ldots,a_g,-a_1,\ldots,-a_g\), with standard torus
characters \(\varepsilon_v\) on \(e_v\). The dominant weights of
\(\Sp_{2g}\) are the sums \(\lambda=\sum_{j=1}^g m_j\omega_j\) with
\(m_j\ge0\) and \(\omega_j=\sum_{v=1}^j\varepsilon_v\).
The fundamental representation of highest weight \(\omega_j\)
is the kernel of symplectic contraction in degree \(j\)
\cite[Theorem~17.5]{cvFH}. In particular a highest vector of \(P_j\) is
\(e_1\wedge\cdots\wedge e_j\). The maximal circle exponent there is
\(L_j\), and the minimum is \(-L_j\). Thus its Hodge coniveau is
exactly \(c_j\) from \eqref{cv:levels}. Necessity follows by passing
to the subproducts as in \eqref{cv:criterion}.

We explain why permutations and insertion of the inverse pairing
suffice even when a simple type has large multiplicity. If a type
\(\lambda\) occurs in \(V_\C^{\otimes m}\), set
\[
 t=\sum_j j m_j,\qquad q=(m-t)/2 .
\]
A tensor weight is a sum of \(m\) signed basis characters
\(\pm\varepsilon_v\). The sum of the coordinates of \(\lambda\) is
\(t\), hence \(q\) is a nonnegative integer. Inside
\(V_\C^{\otimes t}\) the tensor of the \(m_j\) highest wedges for
all \(j\) generates a copy \(D_\lambda\) of this simple type by
highest weight theory and semisimplicity. Any map of this copy into
\(V_\C^{\otimes m}\) equivariant for \(\Sp(V_\C)\) extends to an
equivariant map from \(V_\C^{\otimes t}\), by choosing an equivariant
complement. Identify the source duals with \(V_\C\) via the form.
The multilinear part of the first fundamental theorem for the
symplectic group \cite[\S10.3]{cvKP} spans the space of such maps
by perfect pairings of the \(t+m\) slots. A pair of source slots
contracts two \(e_v\)'s on the chosen highest tensor and vanishes,
since their span is isotropic. Such a diagram vanishes on
\(D_\lambda\) by equivariance. Each remaining diagram links all
source slots to output slots, inserting \(q\) inverse pairings in the
other outputs, up to permutation and sign. As the images of all the
maps exhaust the isotypic component, that component lies in the span
of permutations of
\begin{equation}\label{cv:diagrams}
 \bigotimes_j (P_{j,\C})^{\otimes m_j}
       \ \otimes\  \eta^{\otimes q},
\end{equation}
where \(\eta\) is the inverse pairing tensor.

This last tensor in two slots has geometric coniveau \(d\). Indeed
take a homogeneous algebraic basis \(u_{k,v}\) in each even degree
\(k\) and the Poincar\'e-dual basis \(u_{k,v}^{\vee}\) in degree
\(2d-k\), also algebraic. The class
\[
 [\Delta_X]-\sum_{\substack{k\ \mathrm{even}\\ v}}
 u_{k,v}^{\vee}\boxtimes u_{k,v}
 \quad\in H^{2d}(X^2)
\]
acts as identity on the middle cohomology and as zero elsewhere,
by the defining duality and the action of the diagonal. Its only
component is therefore the inverse pairing up to the convention for
sign, and the displayed difference is algebraic of codimension \(d\).
Each even slot in \(H^{2u}(X)\) separately contributes codimension
\(u\).

Restore all labels and fix a K\"unneth summand of total degree \(k\),
with \(H^h(Y)\) in the auxiliary slot and total degree \(2u\) in
even slots of the \(X_i\). Use \(m_{ij},q_i\) as in
\eqref{cv:diagrams} for each symplectic type. On a Galois orbit
of auxiliary types of \(H^h(Y)\), let \(L_Y\) be the maximum circle
exponent and put \(c_Y=(h-L_Y)/2\). Every symplectic factor is split
over \(\Q\). Its highest weights are fixed by the based Galois action.
By \eqref{cv:joint} the complex simple types are external tensor
products, so the largest exponent over the joint orbit is
\(L_Y+\sum_{i,j}m_{ij} L_{i,j}\). The Hodge coniveau of the whole
orbit in degree \(k\) is consequently
\begin{equation}\label{cv:total}
 \frac{k-L_Y-\sum_{i,j}m_{ij}L_{i,j}}{2}
 =u+c_Y+\sum_i d_iq_i+\sum_{i,j}m_{ij}c_{i,j}.
\end{equation}
The auxiliary orbit is contained in the complexification of
\(M^{c_Y}H^h(Y)\). The assumed support tests, the diagonal calculation,
\(\mathrm{GHC}(Y)\) and multiplicativity give geometric coniveau
at least the right side of \eqref{cv:total} on all the spanning
products in \eqref{cv:diagrams}, including the even and auxiliary
slots. Permutations preserve supports and their codimensions.
Lemma~\ref{cv:packet} and descent of the resulting inclusion prove
sufficiency. At level zero, \(L_Y\ge0\) and each \(L_{i,j}>0\),
so no primitive factor occurs, and only level zero is used on \(Y\).
\end{proof}

\subsection{Threefolds and the effect of the first support tests}

\begin{cor}\label{cv:threefold}
Suppose each \(X_i\) in Theorem~\ref{cv:symplectic} has dimension
three and \(h^{3,0}=1\). Assume \(\mathrm{GHC}(Y)\). Then
\(L_{i,j}=j+2\) and \(c_{i,j}=j-1\). Fix \(r\ge1\) and suppose the
primitive tests hold for every \(j\le\min(r,g_i,n_i)\). Write
\(Z=Y\times\prod_i X_i^{n_i}\). Then
\begin{align}
 M^cH^k(Z)&=N^cH^k(Z) &&\text{if } k-2c\le r+2,\label{cv:small}\\
 M^cH^k(Z)&\subseteq N^{\lceil (r-1)c/r\rceil}H^k(Z)
                                  &&\text{for all }k,c.\label{cv:fraction}
\end{align}
In particular \eqref{cv:small} holds through level three without
any primitive support hypothesis.
\end{cor}
\begin{proof}\label{proof:loc16}
The positive exponents are \(3,1,\ldots,1\), giving the two formulas.
For a summand of \(M^cH^k\), the left side in \eqref{cv:total} is
at least \(c\). Thus every occurring column has \(j+2\le k-2c\),
which proves \eqref{cv:small} by the proof of the theorem.

For \eqref{cv:fraction}, divide the \(j\) slots of an arbitrary column
into \(\lceil j/r\rceil\) groups of sizes at most \(r\). The image
of \(P_{i,j}\) lies in the tensor product of the corresponding shorter
primitive spaces. Indeed total alternation implies alternation within
each group. Contracting any two slots on the alternating tensor gives,
up to sign and a nonzero scalar, the alternating tensor of its
symplectic contraction, which is zero. More explicitly, grouping the
terms in the normalized alternation by the unordered pair in the first
two positions gives the scalar \(2/(j(j-1))\) for \(j\ge2\).
The intersection of the kernels of the separate group contractions
is their tensor product of kernels, by splitting each domain as its
kernel plus a complement. Therefore the shorter tests give coniveau
at least
\[
 j-\lceil j/r\rceil=\lceil (r-1)(j-1)/r\rceil .
\]
Apply this estimate in \eqref{cv:diagrams}. All other contributions
in \eqref{cv:total} are attained in full. The result is an integral
lower bound at least \((r-1)c/r\), as claimed.
\end{proof}

\begin{cor}[Surface auxiliaries]\label{cv:surface}
In the situation of Corollary~\ref{cv:threefold}, suppose the joint
group on the \(V_i\) alone is \(\prod_i\Sp(V_i)\). If \(Y\) is a
smooth projective surface, in particular a K3 surface, the joint
condition \eqref{cv:joint} and \(\mathrm{GHC}(Y)\) are automatic.
\end{cor}
\begin{proof}\label{proof:loc17}
The joint group projects onto the two given groups by minimality.
Its Lie algebra is reductive and its derived algebra over \(\C\) is
a sum of simple ideals. A surjection onto
\(\mathfrak{sp}(V_{i,\C})\) restricts to an isomorphism on one of
these ideals and kills the others, since their images commute and
are ideals. The chosen ideals for different \(i\) are distinct by
the assumed product projection. The adjoint circle on each such
ideal has exponent \(6\), using the equivariant identification
\(\mathfrak{sp}(V_{i,\C})\simeq\operatorname{Sym}^2 V_{i,\C}\)
and the square of a vector of exponent \(3\).
The Lie algebra on \(Y\) embeds in \(\bigoplus_k\End(H^k(Y)_\C)\),
whose exponents have absolute value at most \(4\), since
\(|p-q|\le2\) on a surface. A nonzero projection of a simple ideal
would be injective and preserve circle exponents, a contradiction.
Thus the joint Lie algebra contains the full symplectic factor in the
kernel of the second projection. Surjectivity onto the second factor
gives equality of Lie algebras and connectedness gives equality of
groups.

On a surface, degree two and coniveau one follow from the Lefschetz
\((1,1)\) theorem. In degree three hard Lefschetz gives
\(H^3(Y)=[H]\cup H^1(Y)\) for a smooth ample section \(H\), and
these products vanish off \(H\). The class of a point spans degree
four. All other cases follow from the Hodge indices.
\end{proof}

For \(g_i=2\) the unique nontrivial requirement on that factor is
\[
 \ker\bigl[\textstyle\bigwedge^2 H^3(X_i)\longrightarrow\Q(-3)\bigr]
       \subseteq N^1H^6(X_i^2).
\]
The kernel has dimension \(\binom42-1=5\). The reduction identifies
the precise divisor support still needed in this case. The diagonal
accounts for the complementary line. Algebraicity of that line gives
no such support for the kernel. When \(g_i>2\), proving the first
nontrivial test would yield at least \(\lceil c/2\rceil\) in
\eqref{cv:fraction}, with equality of the two filtrations through
level four. These statements apply only after the stated Hodge group
has been verified for the cohomology under consideration.

\section{Mixed tensors without independence}\label{mix:setup}
We now allow arbitrary auxiliary cohomology, including auxiliary representations containing the standard representation itself. The first task is to bound the complexity of a tensor before asking whether it is algebraic.

\subsection{Realizations and allowed maps}
In the Hodge setting all varieties are complex. In the Tate setting they are defined over a number field $F$, cohomology is geometric with coefficients $\Q_\ell$, and we enlarge $F$ finitely whenever necessary. In degree $2r$ a class means a rational vector of type $(r,r)$ or a vector fixed by an open subgroup of $\operatorname{Gal}(\overline F/F)$ after twisting by $r$, respectively. Algebraicity means membership in the linear span of cycle classes over $\C$ or $\overline F$, with the respective coefficients. If a Tate vector is fixed over a specified extension, averaging any expression for it over a finite Galois field of definition descends that expression by normalized pushforward. The division in this operation is important. For generalized Hodge on $T\subset H^k(Z)$ we ask that every rational Hodge substructure of $T$ with indices $\ge c$ lie in $N^cH^k(Z)$.

Assume $V_i$ is cut out in degree $w_i$ by an algebraic projector acting by zero in every other degree. All maps need be idempotent or inverse only on cohomology. Require an alternating perfect pairing to $\Q(-w_i)$, or $\Q_\ell(-w_i)$, whose evaluation and inverse tensor are realized by algebraic correspondences. For a self-adjoint projector on the middle degree these are supplied by the diagonal and the projected diagonal. The arithmetic assumption concerns the projection to the $V_i$ alone. Polarization puts the group in a product of similitude groups with multipliers the actions on the Tate lines.

Put $T_{\mathbf m}=\bigotimes_i V_i^{\otimes m_i}$, $X^{\mathbf m}=\prod_i X_i^{m_i}$, $W_{\mathbf m}=\sum_i m_iw_i$ and $S=\prod_i\Sp(V_i)$. Write $E(-a)$ for a shift increasing both Hodge indices by $a$. Every $S$-map from $T_{\mathbf a}$ to $T_{\mathbf m}$ is induced by a linear combination of correspondences of degree
\begin{equation}\label{mix:degree}
                       (W_{\mathbf m}-W_{\mathbf a})/2 .
\end{equation}
Indeed the pairing theorem \cite{LZ,cvKP} applied separately to each factor gives diagrams of evaluations, inverse tensors and permutations after identifying input duals with standard spaces. A nonzero map requires even $m_i-a_i$ for each $i$ by the central involutions. An inverse tensor of label $i$ contributes $w_i$ and an evaluation contributes $-w_i$. Geometric permutations are multiplied by their Koszul signs on the indicated degrees. The spanning assertion descends from an algebraic closure by equality of ranks. With the degree shift inserted all maps are equivariant under the realizations in question.

A correspondence of degree $u$ from $Z$ to $Z'$ sends $N^c$ into $N^{c+u}$, with nonpositive steps interpreted as the entire space. Write the class as a sum of pushforwards from smooth projective $T$ of dimensions at most $\dim Z-c$ using \cite[Theorem~2.1]{cvBO}. Compose the correspondence with each graph. On $T\times Z'$ the composed cycle has dimension $\dim T+\dim Z'-\dim Z-u$ and its projections to $Z'$ have dimension at most $\dim Z'-c-u$. Its action vanishes on the complement of their union. This also gives functoriality for restriction at a point in an unused factor.

\subsection{The smallest tensor carrying a specified type}
For a tuple $\mu$ let $U_\mu$ denote one fixed copy of its simple $S$-module in $T_{\mathbf b(\mu)}$. The copy can be chosen over the coefficient field. For each column of height $k$ take the wedge of the first $k$ vectors of a symplectic isotropic basis. The tensor of these wedges is a highest vector of weight $\mu$. Its span under $S$ is the desired simple copy, inside the product of the primitive columns \cite[\S17]{cvFH}. Choosing a different symplectic basis does not change that copy, because the bases are conjugate under $S$. Complete reducibility gives a projector, and the preceding diagram formula makes it algebraic. The same argument supplies maps to all other copies.

\begin{lem}\label{mix:length}
If a type $\mu$ occurs in $T_{\mathbf m}$, then $\mathbf m-\mathbf b(\mu)$ has nonnegative even entries. Each corresponding simple summand is isomorphic in the given realization to
\[
 U_\mu(-q),\qquad q=(W_{\mathbf m}-W_{\mathbf b(\mu)})/2 .
\]
The extremes of the centered indices $2p-W_{\mathbf b(\mu)}$ on $U_\mu$ are $\pm L(\mu)$, also for the Hodge--Tate grading with the convention that $\Q_\ell(-1)$ has index one.
\end{lem}
\begin{proof}\label{proof:loc18}
The weight $\mu_i$ is a sum of $m_i$ signed coordinate vectors. Summing coordinates proves both assertions about the length. An isomorphism on a copy extends to an $S$-map by splitting off a complement. Equation~\eqref{mix:degree} gives its twist. In a symplectic eigenbasis the circle is dominant in the order chosen above. Subtracting positive roots cannot increase its exponent. The highest wedge tensor therefore gives the maximum $L(\mu)$ and exchanging the two isotropic halves gives the minimum.

For the local statement let $F_v$ be the completion at the chosen place over $\ell$ and $\C_\ell$ the completed algebraic closure. The filtered comparison of \cite[\S3.6]{BeilHT}, in associated degree zero, gives for each smooth projective $X/F_v$
\[
 H^w(X)\otimes_{\Q_\ell}\C_\ell
 \simeq\bigoplus_p H^{w-p}(X,\Omega^p_{X/F_v})
                           \otimes_{F_v}\C_\ell(-p).
\]
This grading is compatible with tensor operations. Injections of Hodge--Tate representations stay injective in each index by functoriality and scalar extension. An idempotent therefore cuts out a direct summand on each graded piece. For rational algebraic projectors the resulting ranks agree with the Betti Hodge numbers at a common embedding. Indeed the comparison preserves pullbacks, products and Chern classes \cite[remark after the proof in \S3.6]{BeilHT}. The trace on each connected smooth projective variety of dimension $a$ is determined by its value $\deg(H^a)$ on a top power of a hyperplane class $H$. Pushforwards are then determined by adjunction. Resolving the components of a correspondence in characteristic zero expresses its action as sums of pullbacks followed by pushforwards. Thus comparison respects this action, and the ranks of its de Rham graded pieces are unchanged by base extension. For an idempotent with only $\Q_\ell$ coefficients one uses its local indices directly. The form pairs index $p$ perfectly with $w_i-p$. Thus the centered grading again takes values in $S$ and gives the same eigenbasis calculation. In particular duality reverses the indices and twisting translates them, without changing the difference between the largest and smallest indices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:mix}]\label{proof:loc19}\phantomsection\label{pf:mix}
Set $D_j=\max_{p+q=j,\ H^{p,q}(Y)\ne0}|p-q|$ when $H^j(Y)\ne0$. This is precisely the length of the interval of first indices, by symmetry. Decompose the first tensor in \eqref{intro:words} as in Lemma~\ref{mix:length}. Its projections are algebraic and act trivially on the auxiliary position. With $2r=W_{\mathbf m}+j$, a nonzero class on one copy gives a nonzero equivariant map
\[
                U_\mu^\vee\longrightarrow H^j(Y)(r-q).
\]
In the Hodge case this is a map of pure structures. Its source is simple, since every substructure is stable under the Hodge group on the $V_i$. In the arithmetic case the map is equivariant over some finite extension. The Zariski closure after any finite extension still contains the original identity component, since the original group is covered by finitely many translates of the new closure. Thus the source is again irreducible. In both cases the map is injective. In the arithmetic case the injection remains one on the Hodge--Tate grading at the chosen place after finite extension. Consequently $L(\mu)\le D_j$. No splitting on $H^j(Y)$ is used.

Applying the inverse isomorphism of the copy gives a class in $U_\mu\otimes H^j(Y)$ of codimension $r-q$. This is among the proposed tests. Its algebraicity propagates back by the forward correspondence, with the auxiliary diagonal. Summing proves sufficiency and the converse is restriction of the list. Since every $h_{ir}\ge1$, $B_V(D)\le D$.
\end{proof}

In fact one need only test the indicated simple copies, with $D_j$ replacing $D$ separately for each $j$. The arithmetic argument also works with an upper bound for $D_j$ taken at a single local realization. It uses neither an orbit statement about periods nor semisimplicity on the auxiliary whole cohomology.

\subsection{Recovering supports in the presence of shared factors}
We now work over $\Q$ in the Betti realization. If $R$ is a nonzero pure structure, let $\nu(R)$ be the least first index, allowing negative values. By symmetry it is also the least second index. Extreme components of a tensor product of nonzero spaces are nonzero, so $\nu$ adds on tensor products, as does the maximum of $|p-q|$, denoted by $\lev$. Put
\[
                 C(\mu)=\nu(U_\mu)=(W_{\mathbf b(\mu)}-L(\mu))/2 .
\]
In particular the primitive column tests in Theorem~\ref{intro:ghc} give
\begin{equation}\label{mix:col}
 U_\mu\subset N^{C(\mu)}H^{W_{\mathbf b(\mu)}}(X^{\mathbf b(\mu)}).
\end{equation}
Indeed the selected copy lies in the tensor product of the primitive columns and $C(\mu)$ adds over columns. This uses only external products of supports.

\begin{lem}\label{mix:split}
Write $H=H^j(Y)$. There is a decomposition by rational Hodge structures
\[
 H=\bigoplus_\mu U_\mu\otimes R_\mu,\qquad
 R_\mu\subset U_\mu^\vee\otimes H,\qquad
 L(\mu)+\lev(R_\mu)\le D_j
\]
for all nonzero terms. The subspaces $R_\mu$ are trivial under a rational Lie algebra lifting $\Lie S$ in the joint Hodge group. No algebraicity of this decomposition is asserted.
\end{lem}
\begin{proof}\label{proof:loc20}
The joint group $G=\Hg((\bigoplus_i V_i)\oplus H)$ projects onto $S$ by minimality. Its Lie algebra is reductive by polarizability. In its derived algebra take the sum $\mathfrak s$ of the rational simple ideals projecting nontrivially to $\Lie S$. Distinct such images commute and have zero intersection since the target is semisimple. The restriction $\mathfrak s\to\Lie S$ is an isomorphism. The kernel of the original projection commutes with $\mathfrak s$. As $G$ is connected, the ideal is stable under conjugation.

Take $R_\mu=\Hom_{\mathfrak s}(U_\mu,H)$. This is a Hodge substructure of the internal Hom by conjugation stability. Evaluation is a Hodge map. It gives the asserted isomorphism by complete reducibility for the split Lie algebra $\mathfrak s$ and absolute simplicity of its standard highest-weight modules. The bound follows by addition of levels on every nonzero summand. If $R_\mu$ has negative weight the same calculation holds, since it concerns only differences of indices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:ghc}]\label{proof:loc21}\phantomsection\label{pf:ghc}
Necessity of the mixed tests is immediate. The column tests follow by taking $j=0$ and restricting at a point of $Y$. For sufficiency let $A\subset T_{\mathbf m}\otimes H$ be a rational Hodge substructure of indices at least $c$. Project $A$ abstractly to each summand of Lemma~\ref{mix:split}, then onto a fixed simple copy in $T_{\mathbf m}\otimes U_\mu$. Put $\mathbf b=\mathbf b(\mu)$, $\mathbf a=\mathbf b(\lambda)$ for its highest weight $\lambda$, and
\[
       \Delta=(W_{\mathbf m}+W_{\mathbf b}-W_{\mathbf a})/2.
\]
By Lemma~\ref{mix:length} this copy is $U_\lambda(-\Delta)$. The projected space is
\[
                 U_\lambda(-\Delta)\otimes R',\qquad R'\subset R_\mu .
\]
Indeed the image is stable under $\mathfrak s$, which acts trivially on the multiplicity space. Applying $\Hom_{\mathfrak s}(U_\lambda(-\Delta),-)$ to it recovers a Hodge substructure $R'$ by the same conjugation argument. Ignore zero images. Since every projection used is a Hodge map,
\begin{equation}\label{mix:ine}
                     C(\lambda)+\Delta+\nu(R')\ge c.
\end{equation}
These abstract projections locate spaces we will support individually. We never apply them to an algebraic cycle on $Y$.

The evaluation $U_\mu\otimes R'\to H$ corresponds by duality to
\[
 R'(-W_{\mathbf b})\hookrightarrow U_\mu\otimes H
                       \subset T_{\mathbf b}\otimes H.
\]
Here $U_\mu^\vee\simeq U_\mu(W_{\mathbf b})$ by self-duality for the symplectic group, using the diagram description or a polarization. In a basis this injection sends $r$ to $\sum_v u_v^\sharp\otimes r(u_v)$, where $u_v^\sharp$ denotes the vector dual to $u_v$ under a fixed invariant perfect form with the indicated twist. Its image has least first index $W_{\mathbf b}+\nu(R')$. By Lemma~\ref{mix:split} this is a short test, so the image has geometric coniveau at least that integer.

Take the external product with $U_\lambda$ supported by \eqref{mix:col}. The chosen inclusion of the simple copy is, on underlying spaces, an $S$-map $f:U_\lambda\to T_{\mathbf m}\otimes U_\mu$. Contract its last slot against the input $U_\mu$, choosing the order of the form dual to the preceding coevaluation. This gives an $S$-map $U_\lambda\otimes U_\mu\to T_{\mathbf m}$. Extend by zero on invariant complements in the two ambient tensor powers. By \eqref{mix:degree} it is algebraic of degree
\[
            (W_{\mathbf m}-W_{\mathbf a}-W_{\mathbf b})/2
                      =\Delta-W_{\mathbf b}.
\]
Apply it with the identity on $Y$. Contracting the displayed basis sum sends $u\otimes r$ to $(1\otimes r)f(u)$, exactly the desired image in $T_{\mathbf m}\otimes H$. Its geometric coniveau is at least
\[
 C(\lambda)+W_{\mathbf b}+\nu(R')+\Delta-W_{\mathbf b}
             = C(\lambda)+\Delta+\nu(R')\ge c
\]
by \eqref{mix:ine}. Since $A$ lies in the sum of these supported images, the proof is complete.
\end{proof}

\begin{cor}\label{mix:whole}
If the remaining cohomology of each $X_i$ is a sum of algebraic Tate lines split by algebraic correspondences, the tests in Theorems~\ref{intro:mix} and \ref{intro:ghc} suffice for the entire products with $Y$. They are necessary if one asks for the corresponding assertion for every product. For generalized Hodge only the short spaces
\[
       (U_\mu\otimes H^j(Y))^{\mathfrak s}
              \simeq R_\mu(-W_{\mathbf b(\mu)})
\]
and their rational Hodge substructures need be tested in addition to the columns.
\end{cor}
\begin{proof}\label{proof:loc22}
Tensoring the decompositions gives a direct sum of the words with Tate shifts. Inclusion and projection are correspondences of the appropriate degrees. Applying both directions of coniveau functoriality gives the assertion on supports. The last assertion follows by inspecting the injection in the preceding proof. Necessity holds because every substructure in the list is a substructure of the corresponding product cohomology.
\end{proof}

\begin{rem}
In a different situation one may have only a split algebraic embedding of the entire cohomology in a sum of shifted words. Sufficiency then persists by projection. Necessity on words not occurring as retracts would require an extra argument. The distinction matters for a quotient and for the complementary cohomology of the original Dwork hypersurface.
\end{rem}

\subsection{A completely explicit threefold test}
\begin{cor}\label{mix:three}
Assume $w_i=3$ and $h_{i1}=3$ for all $i$, and let $Y$ be a smooth projective threefold. In Theorem~\ref{intro:mix} the only tests beyond the classes of $Y$ are algebraicity of the maps
\[
 V_i\longrightarrow H^3(Y)
\]
that are Hodge morphisms or Galois equivariant over finite extensions, respectively. In the Hodge setting these maps, the primitive column tests and $\GHC(Y)$ together are equivalent to generalized Hodge on all the mixed words. If $\dim V_i^{3,0}=1$ for each $i$ and $h^{3,0}(Y)=1$, at most one label can contribute and the space of maps for that label has dimension at most one.
\end{cor}
\begin{proof}\label{proof:loc23}
The width $D_j$ is at most $\min(j,6-j)$. Only $j=3$ allows a nonconstant type, and a type of cost at most three consists of a single box on one label. The duality $V_i^\vee=V_i(3)$ identifies the mixed classes with the indicated maps. In Lemma~\ref{mix:split} the corresponding multiplicity has weight zero and level zero. Its supported image after the twist $(-3)$ is exactly a space of $(3,3)$ classes. The trivial type in that lemma is already covered by $\GHC(Y)$. This proves the equivalence by Corollary~\ref{mix:whole} and the proof of Theorem~\ref{intro:ghc}.

For the last assertion the $V_i$ are absolutely simple and pairwise inequivalent under the joint group. The evaluation of the sum of all copies furnished by independent maps is injective. Indeed this source is semisimple. A nonzero kernel would contain a simple subobject and thus give a scalar dependence among maps from the same label, by the scalar endomorphism property. For the arithmetic version take one finite extension for a basis of the potential maps. Comparing the first-index-three pieces in the injection proves the bound. No semisimplicity hypothesis on $Y$ is needed.
\end{proof}
For example, if the auxiliary is itself one of the repeated threefolds, the map on its designated summand given by the projected diagonal is already available. An arbitrary threefold with $h^{3,0}=1$ may require constructing one new correspondence. The dimension bound alone gives no such construction.

\section{What survives for other groups?}\label{mix:red}
The use of symplectic invariants gave a bound depending on the width of the auxiliary Hodge numbers. There is a weaker finite reduction for Tate classes with no prescribed classical group. It needs semisimplicity only on the repeated factors.

\begin{thm}\label{red:tate}
Fix smooth projective $X_1,\ldots,X_s,Y$ over a number field and a prime $\ell$. Suppose the connected algebraic monodromy on $\bigoplus_{i,k}H^k(X_i,\Q_\ell)$ is reductive. There is an integer $B_\ell$ such that rational potential Tate surjectivity for $X^{\mathbf n}\times Y$ is equivalent to the same assertion for $X^{\mathbf m}\times Y$ with $\mathbf m\le\mathbf n$ and $|\mathbf m|\le B_\ell$. Neither reductivity on $Y$ nor any algebraic projector on $Y$ is required.
\end{thm}
\begin{proof}\label{proof:loc24}
Pass to a finite extension so that the joint algebraic group $G$ on the generating cohomologies, $H^*(Y)$ and the line $L=\Q_\ell(1)$ is connected. The space of potential invariants in any tensor construction is now exactly the invariant space of $G$. Put $W_a=H^k(X_i)$ for $a=(i,k)$ and let $R$ be the image on $\bigoplus W_a\oplus L$. Its unipotent radical projects trivially both to the reductive image on the $W_a$ and to the torus on $L$, so $R$ is reductive. Put $K=\ker(G\to R)$ and $F_j=H^j(Y)^K$. These spaces are $R$-modules by normality. Every invariant in a tensor with a single $H^j(Y)$ slot belongs to the subspace obtained by replacing that slot by $F_j$, since $K$ acts trivially everywhere else.

Let $b_a=\dim W_a$. Form the ordinary commutative algebra
\[
   A=\operatorname{Sym}\left(\bigoplus_a W_a\otimes\Q_\ell^{b_a}
                    \ \oplus\ L\ \oplus\ \bigoplus_j F_j\right).
\]
The multigraded ring $A^R$ is finitely generated by the finite generation theorem for reductive invariants \cite{cvPV}. This can also be seen by generating the ideal of positive-degree invariants in $A$ by finitely many homogeneous invariants. Equivariant projection to the trivial isotypic component is linear over invariants by complete reducibility. Applying it to a homogeneous expression in the ideal proves generation by induction on degree. Choose multihomogeneous generators. Keep just those with total $F$-degree zero or one.

For a multidegree $(\mathbf r,t,\mathbf f)$ with $|\mathbf f|\le1$ set
\[
             \delta=\sum_{a=(i,k)}kr_a+\sum_j jf_j-2t.
\]
Each retained generator has $\delta=0$. Indeed at a common prime of good reduction its ambient tensor has Frobenius eigenvalues of complex absolute value $(\#\kappa)^{\delta/2}$ by purity \cite{Weil}. The same holds on stable subspaces and symmetric powers, and invariance supplies eigenvalue one.

Take $B_\ell$ to be at least one and at least the maximum total $W$-degree of the retained generators. Under substitutions on the copy spaces, all invariants multilinear in arbitrarily many $W$ slots, of total $F$-degree at most one, are spanned by products of the short ones. Indeed the argument of Lemma~\ref{cv:pol} works with the extra fixed tensor factors. Exactness of $R$-invariants gives the lifts, and projecting to the individually multilinear component partitions the labels as in Theorem~\ref{cv:finite}. The powers of the one-dimensional line $L$ just record the twists. Each nonzero short factor is a Tate class on a subproduct with or without $Y$ and exactly one uses $Y$ if the original tensor does. Separate K\"unneth components of an invariant are invariant since $G$ preserves this decomposition. Algebraicity on small products without $Y$ follows by multiplying by its unit and restricting to a geometric point. The same restriction to omitted factors proves necessity. External products and permutations now give sufficiency.
\end{proof}

\subsection{Uniform length over number fields}\label{sec:nf}
The spaces $F_j$ of Theorem~\ref{red:tate} need not form compatible
systems. We estimate the characters of generators without constructing
motives for these spaces. Let $n$ be one plus the sum of the total
Betti numbers of $X_1,\ldots,X_s,Y$, allowing for the line $L$. Put
\begin{equation}\label{nf:formula}
  J_n=F(n^2,n^2,n),\quad A_n=\operatorname{lcm}(1,\ldots,n),\quad
  B_{\rm ar}(n)=J_n\, C(n,2n A_n J_n).
\end{equation}
\begin{thm}\label{nf:bound}
In Theorem~\ref{red:tate} one can take $B_\ell=B_{\rm ar}(n)$.
Every potential Tate space is spanned by external products in
disjoint positions of potential Tate classes of length at most
$B_{\rm ar}(n)$ in the $X_i$, using the auxiliary position exactly
once. This holds over every number field at every $\ell$ for which
the repeated cohomology is semisimple. The bound is at most
$\exp(O(n^3\log(n+1)))$.
\end{thm}

\begin{proof}\label{proof:loc25}
Use $G,R,W_a,F_j,L$ of Theorem~\ref{red:tate}, passing to the
connectedness field for this $\ell$ only. Work over an algebraic
closure of $\Q_\ell$. Taking invariants and images of product maps
commutes with scalar extension by linear algebra, so an equality
of spans descends.

Write $E=\bigoplus W_a\oplus L\oplus\bigoplus F_j=\bigoplus_{u=1}^e D_u$
as a sum of irreducible $R$-modules refining the indicated decomposition.
Let $d_u=\dim D_u$. Faithfulness gives $\dim R^{\rm der}\le n^2$.
In the symmetric algebra $A$ of Theorem~\ref{red:tate} the space of
letters with copies has dimension at most $n^2$. On its dual the
root exponentials of the simply connected cover of $S=R^{\rm der}$
have degree at most $n-1$ by nilpotence on each dual $D_u$.
Lemma~\ref{cv:orbit} gives generators $f_i$ of $A^S$ of degrees at
most $J_n$ (linear generators if $S=1$). The characteristic-zero
argument applies by abstract identification of the algebraic closure
of $\Q_\ell$ with $\C$. Take multihomogeneous components for all
copies and all $D_u$. Let $m_{ui}$ count the occurrences of $D_u$
in $f_i$, omitting constant generators.

The connected centre acts by scalars on each $D_u$. Its product
with $S$ surjects onto $R$, so each $f_i$ spans a character line
of character $\lambda_i$. For $D=n!$, on the centre and on $S$,
hence on $R$, one has
\begin{equation}\label{nf:det}
  \lambda_i^D=\prod_u(\det D_u)^{D m_{ui}/d_u}.
\end{equation}
Here $\det D_u$ denotes the determinant character.

Use all primes $v$ of the connectedness field of good reduction,
of residue degree one over $p\ne\ell$, and write $\phi_v$ for a
geometric Frobenius. Its eigenvalues on the original cohomologies
and $L$ belong to a common splitting field $P_v$ of degree at most
$n!$ over $\Q$, by rationality and the degree of their characteristic
polynomials \cite{Weil}. We use the copy of this field inside
$\overline{\Q}_\ell$ determined by the eigenvalues. Those on every
$D_u$ are a submultiset. Thus $\lambda_i(\phi_v)$ is a product of at
most $J_n$ of these eigenvalues, by its occurrence in a multihomogeneous
component. This assertion does not require semisimplicity of an
individual Frobenius.

For each place $w\mid p$ in $P_v$ form the row
\[
    a_{vw,i}=\frac{A_n}{\operatorname{ord}_w(p)}\operatorname{ord}_w(\lambda_i(\phi_v)),
\]
using the integer valuation. The entries are integers. Each eigenvalue
comes from a polynomial of degree at most $n$ over $\Q$. Its valuation
normalized at $p$ has denominator dividing a ramification index at
most $n$, hence dividing $A_n$. Each untwisted eigenvalue $\alpha$ in
degree $k$ is integral, and $p^k/\alpha$ is integral by complex
conjugation and purity. Consequently it is a unit away from $p$
and its valuation lies between zero and $k$ after normalizing at $p$. On $L$
the eigenvalue is $p^{-1}$. Since $k\le2n$ by the hyperplane
powers, every entry is bounded in absolute value by $2n A_n J_n$.
Equation~\eqref{nf:det} expresses every row as a rational linear
combination of the $e$ rows $(m_{ui})_i$. Retain a basis among
these valuation rows, obtaining a matrix $A_0$ of rank at most $n$.

For a nonnegative exponent vector $z$ we claim that
\[
                 \prod_i\lambda_i^{z_i}=1
                 \quad\Longleftrightarrow\quad A_0z=0 .
\]
The forward implication is immediate. Conversely write $\lambda$
for the character on the left. Its value at every indicated
$\phi_v$ is a unit at every finite place. All archimedean absolute
values coincide by purity in each multidegree. Their product is one
by the norm, so each is one. Hence the value is a root of unity
by Kronecker's lemma (the monic integral polynomials of the powers
have bounded degrees and bounded coefficients). Its order $m$
satisfies $\varphi(m)\le n!$, so $m\le2(n!)^2$ by multiplication
of the prime-power inequalities for $\varphi(m)^2/m$. Raising to
the factorial of this last bound kills all the values simultaneously.
Degree-one prime ideals suffice for Chebotarev since those of higher
degree have Dirichlet density zero. Conjugacy invariance and continuity
therefore give this character identity on the entire Galois image.
Zariski density and connectedness of $R$ imply $\lambda=1$.

The invariant algebra is spanned by the monomials just detected.
The polynomial algebra on the $f_i$ maps onto $A^S$ and taking
the trivial character component preserves surjectivity. By
Lemma~\ref{cv:atoms} the indecomposable exponent vectors have
coordinate sum at most $C(n,2n A_n J_n)$. Factoring until the
sum decreases to zero proves the bound on generating degrees.
Keeping auxiliary degree at most one and polarizing as in
Theorem~\ref{red:tate} now gives the assertion. Purity forces the
correct twist separately for each short factor.
Finally $\log J_n=O(n^2\log(n+1))$ and the formula for $C$ gives
the stated estimate.
\end{proof}

This argument uses the same integer for all eligible primes. It
does not identify the short invariant spaces at different primes.
Replacing an arbitrary auxiliary representation by its
semisimplification could increase fixed spaces.

\subsection{When short Tate tests force semisimplicity}
For an equivalence concerning \emph{all} powers it can be wasteful to
assume reductivity. We quantify the determinant argument of Moonen
\cite[Theorem~1 and Remarks (i), (ii) and (iv)]{nfMoonen}, using the splitting
by Hodge--Riemann and contraction attributed there to Scholze. The distinction
between a single product and the full collection matters here.

\begin{lem}\label{nf:parallel}
Let $K$ be a number field, $N$ its normal closure in $\C$, and
$\ell$ a prime. Assume either that $K$ contains no CM subfield or
that a decomposition group at $\ell$ in $\operatorname{Gal}(N/\Q)$
contains a complex conjugation. Every $\Q_\ell$-valued character
arising as the determinant of a stable subspace of a single degree
of smooth projective cohomology over $K$ is a power of the
cyclotomic character times a finite character.
\end{lem}

\begin{proof}\label{proof:loc26}
Let $\psi$ be the character. It is unramified outside finitely many
places and Hodge--Tate at each $v\mid\ell$ by Hodge--Tate comparison
and stability under subobjects and exterior powers. As a
one-dimensional $\Q_\ell$-representation it has one weight at $v$.
After twisting it to weight zero it is $\C_\ell$-admissible and
has finite inertia image by Sen's theorem \cite[Corollary~1]{nfSen}.
Thus on an open subgroup of local units the original character
under reciprocity is $\operatorname{Norm}_{K_v/\Q_\ell}^{a_v}$
for an integer $a_v$, with a single reciprocity convention. At
finite places away from $\ell$, local units have finite image,
since their open pro-$p$ subgroup maps to a group with an open
pro-$\ell$ subgroup. Global reciprocity on a finite-index subgroup
of totally positive units therefore gives
\[
       \prod_{\sigma:K\hookrightarrow N}\sigma(u)^{a_\sigma}=1,
       \qquad a_\sigma=a_{v(\sigma)}
\]
using a fixed embedding of $N$ into $\overline{\Q}_\ell$.
The identity holds in $N$ by injectivity of this embedding.

Let $a^0$ be this vector minus its mean. Apply any automorphism
of $N$ to the identity, then take complex absolute values and
logarithms. By Dirichlet's unit theorem the log vectors span the
hyperplane of sum zero in the subspace fixed by complex conjugation
on the full list of embeddings, with both members of each pair
counted. The plus part of every translate of $a^0$ consequently
vanishes. Thus every conjugate of complex conjugation acts by
$-1$ on $a^0$. If one belongs to the decomposition group it
also fixes $a^0$, by the definition of $a_\sigma$.

Otherwise let $H$ denote the subgroup generated by products of two
complex conjugations in $\operatorname{Gal}(N/\Q)$, allowing all
conjugates. It is normal and fixes $a^0$. Identifying the embeddings
with cosets modulo $\operatorname{Gal}(N/K)$ shows that $a^0$
factors through the embeddings of $K'=K\cap N^H$. In the quotient
by $H$ complex conjugation is central, so it preserves $K'$.
If $a^0$ is nonzero it acts nontrivially there. In every embedding
it acts as ordinary conjugation. Thus $K'$ is totally imaginary
and quadratic over its totally real fixed field, a CM subfield.

In either case of the lemma the $a_v$ coincide. Removing the corresponding
cyclotomic power leaves finite inertia at every finite place, trivial
away from finitely many places. A common power is everywhere unramified
and has finite image by the finiteness of the narrow class group.
The original quotient then also has finite image.
\end{proof}

\begin{thm}[A test without assumed reductivity]\label{nf:short}
Suppose each $X_i$ admits a model over a number field $K_i$
satisfying Lemma~\ref{nf:parallel} at $\ell$, up to geometric
isomorphism. The auxiliary $Y$ can be defined over any number field.
Then potential rational Tate surjectivity on all $X^{\mathbf m}
\times Y$ with $|\mathbf m|\le B_{\rm ar}(n)$ implies it on all
such products, with no prior semisimplicity hypothesis. The converse
is immediate. In particular this works at every prime for models
over fields without CM subfields.

The same bound works if for each $X_i$ not covered above there
exists a complex conjugation $c_i$ such that $X_i^{c_i}$ is
geometrically isomorphic to a member of the list. In particular
one need not include the entire orbit of conjugates. The short
tests include $\mathbf m=0$.
\end{thm}

\begin{proof}\label{proof:loc27}
Surjectivity without the auxiliary follows in the tested range by
restriction at a geometric point. Take one model $X/K$ in the first
assertion. Fix $H=H^k(X_{\overline K},\Q_\ell)$ and any nonzero
$G_K$-stable subspace $V$ of dimension $m$. The line
$\bigwedge^m V$ lies in $H^{km}(X^m_{\overline K},\Q_\ell)$ by
alternation and K\"unneth. Lemma~\ref{nf:parallel} and purity show
that $km$ is even and the line becomes trivial after the twist
$r=km/2$ and a finite extension. Since $m\le n\le B_{\rm ar}(n)$,
it lies in the $\Q_\ell$-span of codimension-$r$ cycles.

We spell out why this gives a complement without assuming the
Lefschetz standard conjecture. On $H^{2r}(X^m)(r)$ take the
polarization induced by a fixed ample class, using hard Lefschetz,
primitive decomposition and the Hodge--Riemann signs. This rational
Betti pairing transports to a Galois invariant $\ell$-adic pairing:
cup product, trace and the unique inverses of the hard Lefschetz
isomorphisms commute with Galois with the indicated twists.
Choose finitely many cycles spanning the determinant vector over
$\Q_\ell$, over a common finite extension. Their rational Betti
span is of type $(0,0)$ after twisting. The pairing restricted to
that span is definite over $\R$ and therefore nondegenerate over
$\Q_\ell$ by comparison. The orthogonal complement is stable over the
extension, and the cycle span is trivial there. It follows that
$\bigwedge^m V$ is a direct summand over that extension, also inside
$\bigwedge^m H$ by restriction of the retraction and removal of the
twist.

Given the retraction $\pi:\bigwedge^m H\to\bigwedge^m V$, send
$x\in H$ to the functional $z\mapsto\pi(x\wedge z)$ on
$\bigwedge^{m-1}V$. Via the perfect wedge pairing this is an
equivariant retraction $H\to V$. Average its conjugates over the
finite coset space to obtain a $G_K$-retraction. This proves
semisimplicity. Restriction to an open subgroup preserves it by
the finite-index restriction theorem (for a normal subgroup take
the sum of translates of a simple submodule, then pass to the
normal core and average). Thus all repeated cohomologies are
semisimple over a common field.

For a remaining $X=X_i$ let $c=c_i$ and choose a common normal
number field $N$ defining the models and geometric identifications.
Now start with any $G_N$-stable $V\subset H$. With $L_0=\det V$ of
character $\psi$, transport by $c$ gives a line $L_0^c$ of character
$g\mapsto\psi(c^{-1}gc)$ in the corresponding exterior power for
$X^c$. Use the first half of the proof of Lemma~\ref{nf:parallel}
over $N$, before imposing the field condition. With embeddings
indexed by $\sigma\in\operatorname{Gal}(N/\Q)$, functoriality of
local reciprocity gives exponents $a_{\sigma c}$ for the transported
character. Every complex conjugation acts by minus one on the
vector of mean zero. Applying this to $\sigma c\sigma^{-1}$ gives
\[
        a_\sigma+a_{\sigma c}=2\bar a\in\Z,
        \qquad \bar a=[N:\Q]^{-1}\sum_{\sigma}a_\sigma .
\]
Thus the product has parallel weights. The last argument of that
lemma and purity make $(L_0\otimes L_0^c)(km)$ potentially trivial.
This time use the test on $X^m\times(X^c)^m$ of length
$2m\le 2n\le B_{\rm ar}(n)$. As above, the line splits after finite
extension. Remove the twist, restrict its retraction to
$\bigwedge^m H\otimes L_0^c$ and tensor with $(L_0^c)^\vee$. The
resulting map retracts onto $L_0$, so contraction and averaging
finish the proof of semisimplicity. Apply Theorem~\ref{nf:bound}.
\end{proof}

For completely arbitrary models, it therefore suffices to supplement
the short potential tests by just one test per missing conjugate,
on $X_i^{b_i}\times (X_i^{c_i})^{b_i}$ where $b_i=\max_k\dim H^k(X_i)$.
Restricting at points gives every smaller determinant test. This is
a sufficient condition. Necessity for tests outside the list has
not been established.

For a fixed list of models the primes in the first assertion
contain a positive density Chebotarev set: prescribe the class of
complex conjugation in the common normal closure. For $\ell\equiv1\pmod4$, the elliptic curve
$y^2=x^3-x$ over $\Q(i)$ with all its CM endomorphisms defined there illustrates the issue with omitting the field
condition in the determinant lemma. Its two one-dimensional
eigenspaces in $H^1$ cannot become Tate after an integral twist,
by their odd weight. This example concerns the determinant
argument only.

\subsection{A separate length for classes fixed over the base}
Let $K$ now denote the base number field. For a smooth projective
$Z/K$ and $\Lambda=\Q_\ell$ or $\Z_\ell$, the map at issue is
\[
 \operatorname{cl}^r_{K,\Lambda}:
 {\rm CH}^r(Z)\otimes_{\Z}\Lambda
 \longrightarrow H^{2r}_{\mathrm{\acute et}}
 (Z_{\overline K},\Lambda(r))^{G_K}.
\]
A short potential test also suffices for base-field surjectivity by
averaging over finite extensions with rational coefficients. There is
a different question if one only knows the short \emph{base-field}
tests. We give a uniform bound also in this direction.

\begin{lem}\label{nf:components}
Let $R$ be the full algebraic image on the repeated cohomologies
and the Tate line, of dimension of representation at most $n$,
with $R^\circ$ reductive. Put
\[
     U_n=2(n!)^2,\qquad E_n=n!U_n,
     \qquad P_n=n!\,E_n^{\,2n^6+n}.
\]
Then $|\pi_0(R)|\le P_n$.
\end{lem}
\begin{proof}\label{proof:loc28}
Work over an algebraic closure. For a good Frobenius $g$, the
multiplicative group generated by its eigenvalues lies in a number
field of degree at most $n!$. Its torsion has order at most $U_n$,
as above. For $h=g^m$, with $m$ the order of that torsion, this
eigenvalue group is torsion-free. The closure of the powers of its
semisimple part is connected, since its character group is the torsion-free
finitely generated group of eigenvalues. The unipotent part lies in a connected
one-parameter subgroup or is trivial. Both parts belong to the
closure of the powers of $h$ by Jordan decomposition in algebraic
groups, so $h\in R^\circ$. Chebotarev in the component quotient
gives the same bound on individual orders there.

Choose a maximal torus $T$ of $R^\circ$. Every component meets
$N_R(T)$ by conjugacy of maximal tori. The finite group
$\Gamma=N_R(T)/T$ maps onto the components with kernel the Weyl
group. The latter acts faithfully on the at most $n$ distinct
$T$-weights in the given representation, since these generate the
character lattice. Hence each element of $\Gamma$ has order at most $E_n$ and the kernel
$\Gamma_1$ of its action on the weights is of index at most $n!$.
On the weight spaces $V_i$ the preimage of $\Gamma_1$ acts
block diagonally. Conjugation on $\bigoplus_i\End(V_i)$ factors
through $\Gamma_1$. Its kernel consists of block scalars modulo
$T$, hence embeds in a torus of dimension at most $n$, and has
order at most $E_n^n$ since the exponent of a finite abelian
group is attained by one of its elements.

The image is a finite linear group of degree $d\le n^2$ with element
orders at most $E_n$. After passage to $\C$ conjugate it into a unitary group
by averaging a positive form. Choose a basis of its complex matrix
span from the group. Each group element is determined by the
traces of its products with the inverses of the basis elements,
by the positive Hilbert--Schmidt pairing. Each trace is a sum of
$d$ roots of unity of orders at most $E_n$, giving at most $E_n^{2d}$
choices. There are at most $d^2$ basis elements. Multiplication of
the three bounds proves the lemma.
\end{proof}

\begin{thm}\label{nf:fixed}
Assume semisimplicity on the repeated cohomologies only. For
surjectivity of $\operatorname{cl}^r_{K,\Q_\ell}$ in every codimension
on a product $X^{\mathbf n}\times Y$, it is necessary and sufficient
to have this surjectivity over $K$ for all $\mathbf m\le\mathbf n$
with $|\mathbf m|\le P_n B_{\rm ar}(n)$. The same integer works
for every finite extension of $K$.
\end{thm}

\begin{proof}\label{proof:loc29}
Keep the full joint image, take the full kernel of projection to
$R$, and take its invariants in the auxiliary cohomologies just
as in Theorem~\ref{red:tate}. These invariant spaces are
representations of $R$ and need not be the corresponding spaces
for the connected joint group. The proof of Theorem~\ref{nf:bound}
applied to $R^\circ$ on these letters still bounds the generating
degrees of $A^{R^\circ}$ by $B_{\rm ar}(n)$. Indeed it bounds
\emph{all} degrees of generators before discarding high auxiliary
degrees, and uses only the inclusion of the auxiliary letters in
the original graded cohomology over a connectedness field.

Let $h=|\pi_0(R)|$. The finite group acts on the sum of the
positive homogeneous pieces through this bound. A polynomial algebra
on that finite-dimensional space maps equivariantly onto
$A^{R^\circ}$, and averaging preserves surjectivity on invariants.
For clarity, the finite-group bound on this polynomial algebra
follows from $\prod_{\gamma}(T-\gamma x)$ for any linear $x$.
Its coefficients below the leading term are positive-degree
invariants of degrees at most $h$ or zero. Substitution of $x$
shows that $x^h$ is in their ideal. Such powers span degree $h$
by polarization. Thus all higher degrees belong to the ideal
generated by invariants through $h$, and averaging the coefficients
of an ideal expression proves algebra generation by induction.
Taking multigraded components after mapping back gives the bound
$hB_{\rm ar}(n)$. Purity and polarization apply as before since
$R$ is linearly reductive in characteristic zero.

For necessity, use a closed point on each omitted factor and divide
the pullback followed by trace by its degree. This extracts the
original class from its external product with the unit. The same
operation on $Y$ supplies small tests without $Y$ in the sufficiency
argument. The proof is unchanged over any finite extension.
\end{proof}

The length bound controls rational spans only. Neither division by
point degrees nor averaging a component group is available integrally
at primes dividing the corresponding orders. Nor would integral
descent alone establish saturation of the lattice generated by
short classes.

\begin{cor}\label{nf:fixedshort}
For the equivalence on all products over $K$ in Theorem~\ref{nf:fixed}
the semisimplicity assumption may be omitted in either of the
following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The base $K$ satisfies Lemma~\ref{nf:parallel} at $\ell$.
\item The field $K$ is normal over $\Q$ and for each repeated
variety a complex conjugate is \emph{isomorphic over $K$} to
a member of the list.
\end{enumerate}
\end{cor}
\begin{proof}\label{proof:loc30}
Start with a $G_K$-stable $V$ as in Theorem~\ref{nf:short}.
In (i) its twisted determinant line has finite character. In (ii)
the product with the conjugate line, twisted as in that proof, has
finite character over $K$ itself. Let $h$ be its order in the
respective case. By Chebotarev some common good Frobenius realizes a
generator of its finite cyclic image. This eigenvalue is a product
of eigenvalues, including twists, from the original list since the
identifications in (ii) are over $K$. Its field lies in the splitting
field used in Lemma~\ref{nf:components}. Consequently $h\le U_n$.

The $h$-th tensor power of the line is fixed over $K$ and uses
at most $2nU_n\le P_nB_{\rm ar}(n)$ positions. The small
base-field tests give its algebraicity, removing the auxiliary by
a degree-one rational zero-cycle. The polarization argument of
Theorem~\ref{nf:short} splits this tensor power. Restrict the
retraction to the ambient first copy tensored with the remaining
$h-1$ lines and cancel those lines by their duals. This splits the
first line. In (ii) one further cancels the conjugate line.
Contraction now splits $V$, giving the required semisimplicity.
This proof uses the tests for all short multiplicities and makes
no inference from a single product lacking those positions.
\end{proof}

\subsection{A common certificate using reductions}
There is a simple way of using the uniform lengths with the same
cycles at every prime. It has a limitation even for a full
symplectic group, which we explain below.

\begin{prop}\label{nf:common}
Fix a nonempty smooth projective $Z/K$ of pure dimension $d$,
an integer $0\le r\le d$, and a choice of base-field or potential
Tate classes. At two good places of different residue characteristics
count with algebraic multiplicity the eigenvalues on $H^{2r}(r)$
equal to one, or roots of unity in the potential case. Write $s$
for an upper bound for both counts. Suppose there are $s$ cycles
$A_i$ of codimension $r$ and $s$ cycles $B_j$ of codimension $d-r$
over the indicated field ($K$ or $\overline K$), with
\[
             D=\det(\deg(A_i\cdot B_j))\ne0 .
\]
Then the $A_i$ are a basis of the corresponding rational Tate
space for every $\ell$. For integral cycles and torsion-free
$H^{2r}(Z_{\overline K},\Z_\ell(r))$, the quotient of the
corresponding integral fixed space by their $\Z_\ell$-span is
killed by $D$.

If these certificates are available in every codimension on the
short products of Theorem~\ref{nf:bound} or \ref{nf:fixed}, the same
lists, with external products, permutations and restrictions by
degree-one rational zero-cycles, suffice rationally on all products
at every prime where the semisimplicity condition holds. For tests on
all short products one may instead use the respective criteria of
Theorem~\ref{nf:short} or Corollary~\ref{nf:fixedshort}.
\end{prop}
\begin{proof}\label{proof:loc31}
Choose for each $\ell$ a listed place away from $\ell$. The
eigenvalue count is independent of the coefficient prime by smooth
proper base change and the Weil conjectures. Every potential vector
is fixed by a power of Frobenius, and every base-field vector by
Frobenius itself. This gives dimension at most $s$, without
assuming diagonalizability. Pairing with the $B_j$ bounds the
dimension below by $s$ since the intersection matrix is rational.
In the integral case write an integral vector in the rational basis
and pair it with every $B_j$. The adjugate matrix puts all its
coefficients in $D^{-1}\Z_\ell$, and torsion-freeness gives the
claimed identity on the lattice. For the final assertion the short
spaces without $Y$ are obtained by the unit and restriction as
before. The span equalities used in the cited theorems then apply.
\end{proof}

For example, on powers of projective space monomials in hyperplane
classes and their complementary monomials have unimodular pairing
and realize the full bound. On the endomorphisms of
a rank-four absolutely irreducible representation with connected
symplectic derived group the global commutant has dimension one.
Every regular semisimple Frobenius with four distinct eigenvalues
fixes a four-dimensional diagonal subspace. A count from one
Frobenius at a time can therefore overestimate the space even
when algebraic correspondences are known. A nonunit $D$ likewise
does not prove failure of saturation. The integral conclusion of
Proposition~\ref{nf:common} applies to the individual tested
lattices, without integral propagation to long words.

\subsection{Determinant tests for particular groups}
\begin{prop}[An orthogonal summand]\label{red:orth}
Let $V$ be an algebraically projected summand of even weight $2a$ with perfect symmetric pairing and inverse given by cycles. Write $n=\dim V$. Suppose that on $V(a)$ the Hodge group or the connected arithmetic group is the full special orthogonal group. Suppose moreover that in the joint group this factor acts independently of $H^*(Y)$ and of the Tate line. Then surjectivity in the respective realization on all $V^{\otimes m}\otimes H^*(Y)$ is equivalent to surjectivity on $Y$ and algebraicity of a nonzero volume tensor in $\Lambda^n V$.
\end{prop}
\begin{proof}\label{proof:loc32}
Restricting to $m=0$ and then to $m=n$ with $H^0(Y)$ gives necessity. For sufficiency the special orthogonal invariant theorem \cite{SO} spans the normalized invariant spaces by inverse forms, permutations and one possible alternating tensor of order $n$. The square of a volume tensor is a scalar multiple of the determinant of the inverse form with two sets of indices. Each of these tensors is algebraic after restoring weights. Expansion in a basis among these spanning tensors leaves classes on $Y$, by independence. All assertions concern rational spans, since scalar extension detects equality of subspaces.
\end{proof}

\begin{prop}[An unbalanced unitary summand]\label{red:unit}
Let $V$ have weight one, a polarization with algebraic inverse, an algebraic projector and an algebraic action of an imaginary quadratic field. Suppose the two eigenspaces after coefficient extension are $W$ and $W^\vee(-1)$, each of dimension $n$, paired perfectly. Assume the joint group contains $\SL(W)$ acting by the standard and dual actions on these spaces and trivially on $H^*(Y)$ and the Tate line. Suppose $W$ has first indices $1,0$ of multiplicities $p,q$ with $p\ne q$. Use the grading at a fixed embedding for the arithmetic assertion. In either realization the rational class tests on all $V^{\otimes m}\otimes H^*(Y)$ reduce to the tests at
\[
                  m=nk,\qquad 0\le k\le \left\lfloor D/|p-q|\right\rfloor .
\]
Only the two pure determinant powers against the auxiliary are needed at positive $k$.
\end{prop}
\begin{proof}\label{proof:loc33}
All projections to eigenwords are algebraic after extending coefficients and are defined over a finite base extension in the arithmetic case. In the Hodge case we extend the rational invariant subspace, so its elements are fixed by the full Hodge group. In a word with $u$ standard and $v$ dual letters, invariants require $u-v$ divisible by $n$ by the center. If $u-v=nk\ge0$, the multilinear invariant theorem for the special linear group \cite{cvKP} spans them by $v$ inverse pairings and $k$ standard alternating tensors. Indeed an opposite pair of alternating tensors expands as a determinant of pairings. The case $v>u$ uses the other eigenspace. For a fixed word all these copies of the determinant character have the same action of the projected group, since it preserves the eigenspaces and acts by the specified duality with multiplier. Choose an independent sublist. The inverse pairings in each embedding come from the diagonal pairing tensor by the two projectors. Thus the coefficients of a class in this basis, with their determinant lines retained, are precisely classes on the smaller words up to Tate twists. One can extract them by equivariant coordinate maps on this invariant space, without asserting that such extractions are algebraic.

The centered index on the $k$-th determinant power is $k(p-q)$ or $k(q-p)$, while pairings have centered index zero. A nonzero class forces the opposite index in $H^j(Y)$. In the local case this follows by applying Hodge--Tate comparison to the resulting one-dimensional character map, using a coefficient embedding into $\C_\ell$. Thus $k|p-q|\le D$. Insert the algebraic pairings to return to the original word. Equality of the cycle span with the invariant space descends by faithful extension of scalars. Necessity holds because the small words are among the original tests.
\end{proof}
For balanced signature the argument gives no bound on $k$. Theorem~\ref{red:tate} still applies with its own reductivity assumption, and Theorem~\ref{intro:univ} applies to the full varieties in the Betti case. These two determinant criteria do not assert independence of the indicated simple factors.

\section{Uniform Tate tests over finite fields}\label{ff:section}

Over a finite field the Zariski closure of the action can fail to
be reductive if Frobenius has nontrivial Jordan blocks. Nevertheless
all of its unipotent action is accounted for by a single nilpotent
operator. We can bound the degrees of its polynomial invariants
by using an auxiliary \(\SL_2\), and then impose the multiplicative
relations on Frobenius eigenvalues. These two steps replace the
reductivity hypothesis of Theorem~\ref{red:tate} in this setting.

Let \(k=\F_q\), \(q=p^f\), and let \(X_1,\ldots,X_s\) be nonempty
smooth projective varieties over \(k\). We allow geometric
disconnectedness. Throughout this section \(\ell\ne p\) and
\(H^j(Z)=H^j_{\mathrm{\acute et}}(Z_{\bar k},\Q_\ell)\).
Write \(\Phi\) for geometric Frobenius, acting by \(q^{-1}\)
on \(\Q_\ell(1)\). For \(e\ge1\) put \(k_e=\F_{q^e}\) and define
\[
 T_e^r(Z)=\ker(\Phi^e-1\mid H^{2r}(Z)(r)),\qquad
 T_\infty^r(Z)=\bigcup_{e\ge1}T_e^r(Z),\qquad k_\infty=\bar k.
\]
The union is directed by divisibility. For
\(a\in\{1,2,\ldots,\infty\}\) the surjectivity in question is that of
\begin{equation}\label{ff:map}
 \CH^r(Z_{k_a})\otimes_\Z\Q_\ell\longrightarrow T_a^r(Z).
\end{equation}
In particular the fixed-field question for \(k\) uses \(a=1\).
We consider all codimensions whenever we speak of surjectivity on
a variety.

\begin{thm}[All products over finite fields]\label{ff:main}
Set
\[
 \begin{aligned}
 b&=1+\sum_{i,j}\dim H^j(X_i),&
 L&=F(b^2+2,3,b),\\
 B_\infty&=L\,C(b,2b\,b!\,L),&
 B_{\rm fix}&=2(b!)^2 B_\infty ,
 \end{aligned}
\]
where \(F,C\) are the explicit functions in
Section~\ref{cv:effective}. Set \(B_a=B_{\rm fix}\) for finite \(a\).
For every \(\ell\ne p\), every \(\mathbf n\), every \(r\) and every
\(a\) one has
\begin{equation}\label{ff:span}
 T_a^r(X^{\mathbf n})=
 \sum_{\sigma,\,(\mathbf n_u,r_u)}
 \sigma^*\left(\boxtimes_u T_a^{r_u}(X^{\mathbf n_u})\right).
\end{equation}
The positions are disjoint, the multidegrees sum to \(\mathbf n\),
the nonnegative \(r_u\) sum to \(r\), and
\(1\le|\mathbf n_u|\le B_a\). The empty product contributes only
the unit in codimension zero. Consequently \eqref{ff:map} is
surjective on \(X^{\mathbf n}\) if and only if it is surjective on
every \(X^{\mathbf m}\) with \(\mathbf m\le\mathbf n\) and
\(|\mathbf m|\le B_a\).

There is a single \(m\le 2(b!)^2\) with
\(T_\infty^r(X^{\mathbf n})=T_m^r(X^{\mathbf n})\) simultaneously
for all \(\ell,\mathbf n,r\). For finite \(a\) the bound may be
replaced by \(B_\infty m/\gcd(m,a)\).
No semisimplicity of Frobenius is assumed.
\end{thm}

In the abelian case Zarhin \cite[Theorems~1.10 and 1.11]{ffZ}
bounds the weights of nonnegative relations and gives generation
by classes of bounded cohomological dimension on self-products over
a sufficiently large field. See also the corrigendum \cite{ffZc}
to Proposition~6.6 there. For K3 surfaces Li
\cite[Theorems~A and C]{ffLi} gives much smaller, specialized
geometric detection and ordered tensor bounds. The result here
concerns disjoint sets of positions in products of arbitrary smooth
projective varieties. It keeps the fixed field as well as the
potential version, and does not require a diagonalizable action.

\subsection{Slopes and the finite group of roots of unity}

Let \(P\) be the product of the characteristic polynomials of
\(\Phi\) on the untwisted letters \(H^j(X_i)\), with one additional
factor \(t-q^{-1}\) for the Tate line. Its degree is \(b\).
By Deligne \cite[Th\'eor\`eme~1.6]{Weil} the untwisted polynomials
are integral and independent of \(\ell\), and every eigenvalue
\(\alpha\) on \(H^j\) has absolute value \(q^{j/2}\) at every
complex embedding. Let \(K\) be the splitting field of \(P\) over
\(\Q\). Thus \([K:\Q]\le b!\), since the Galois group permutes
the roots faithfully. For each place \(v\mid p\) on \(K\) write
\(s_v(\alpha)=v(\alpha)/v(q)\).

\begin{lem}\label{ff:slopes}
The untwisted slopes belong to \([0,j]\) in degree \(j\). Their
denominators divide \(b!\). The slope of the Tate line is \(-1\).
For any product \(\xi\) of these eigenvalues, including the Tate
line, one has
\[
 \xi\in\mu(K)\quad\Longleftrightarrow\quad
 s_v(\xi)=0\quad\text{for every }v\mid p.
\]
If so, its untwisted cohomological degree equals twice the number
of Tate letters. The cyclic group \(\mu(K)\) has order
\(m\le 2(b!)^2\).
\end{lem}

\begin{proof}\label{proof:loc34}
Complex conjugation sends \(\alpha\) to \(q^j/\alpha\), which is
also an algebraic integer. This gives both slope inequalities and
shows that \(\alpha\) is a unit away from \(p\). The same unit
property holds for the Tate line. Thus vanishing of the slopes makes
\(\xi\) an algebraic unit. If the untwisted degree is \(d\) and the
number of twists is \(t\), all complex absolute values of \(\xi\)
are \(q^{d/2-t}\). Its norm has absolute value one, so \(d=2t\).
All positive powers of \(\xi\) are algebraic integers of bounded
degree with all conjugates on the unit circle. Their monic minimal
polynomials have bounded integral coefficients by the elementary
symmetric functions, so there are only finitely many such powers.
This proves the root of unity assertion. Its converse is immediate.

To check the denominator, first take a smooth projective geometrically
connected component over its field of definition, written for now as
\(\F_q\). By Katz--Messing \cite[Theorem~1]{ffKM}, the same polynomial
in degree \(j\) is that of \(\varphi^f\) on rational crystalline
cohomology over \(K_0=W(\F_q)[1/p]\), where \(\varphi\) is semilinear
for Witt Frobenius \(\sigma\). Fix the embedding at \(v\) and use
\(v_p(p)=1\). For a slope \(s\), group the generalized eigenspaces
of \(\varphi^f\) with \(v_p(\alpha)=fs\). Their sum descends to
\(K_0\) by invariance of the valuation under its absolute Galois
group. It is \(\varphi\)-stable, since \(\varphi\) takes eigenvalues
to their \(\sigma\)-translates after extension of \(\sigma\) to an
algebraic closure, preserving valuations. In dimension \(u\) on
this summand write \(\varphi=A\sigma\). Then
\[
 ufs=v_p\det\bigl(A\sigma(A)\cdots\sigma^{f-1}(A)\bigr)
     =f\,v_p(\det A).
\]
As \(K_0\) is unramified, \(us\in\Z\). This argument counts
algebraic multiplicities and uses no splitting of the Jordan blocks.

For a general \(X_i\), Frobenius permutes the geometric components.
On an orbit of length \(d_0\), its \(d_0\)-th power on a single
component is the Frobenius over \(\F_{q^{d_0}}\). The characteristic
polynomial on the orbit is obtained from that of this return map by
substitution \(t\mapsto t^{d_0}\), as follows from the cyclic block
matrix after identifying successive summands by \(\Phi\). Moreover
\(v_p(\alpha^{d_0})/(fd_0)=v_p(\alpha)/f\). The argument on a
component therefore proves the denominator bound on each orbit and
also justifies the purity and independence assertions in that case.

Finally the roots of unity in \(K\) form a finite cyclic group, by
the bounded-polynomial argument and the finite subgroups of
\(\C^\times\). Its order satisfies \(\phi(m)\le[K:\Q]\) by the
cyclotomic degree formula. For each prime power \(l^u\Vert m\),
\[
 \frac{\phi(l^u)^2}{l^u}=l^{u-2}(l-1)^2
\]
is at least one except for \(l^u=2\), where it is \(1/2\).
Multiplication gives \(m\le2\phi(m)^2\), as required.
\end{proof}

\subsection{Polynomial invariants for the Jordan blocks}

Extend scalars to \(\overline{\Q}_\ell\) and fix an embedding
\(K\hookrightarrow\overline{\Q}_\ell\). Split each letter into
generalized eigenspaces and keep the geometric label, cohomological
degree and eigenvalue in the new label \(\nu\). Include the Tate
line as a separate label. Write \(V_\nu\) for a resulting space,
\(b_\nu=\dim V_\nu\), and
\[
 \Phi|_{V_\nu}=\alpha_\nu\exp N_\nu,\qquad
 N_\nu=\log(\alpha_\nu^{-1}\Phi|_{V_\nu}).
\]
The logarithm is a finite nilpotent series. On a word with counts
\(d_\nu\), put \(\xi=\prod_\nu\alpha_\nu^{d_\nu}\) and let \(N\)
be the sum of the nilpotents acting in the individual positions.
The action is \(\xi\exp N\). When \(\xi^e\ne1\), \(\Phi^e-1\) is
invertible. Otherwise its kernel is \(\ker N\), since
\(\exp(eN)-1\) is \(N\) times an invertible polynomial in \(N\).
In particular the potential space on this word is \(\ker N\)
exactly when \(\xi\in\mu(K)\), and is zero otherwise. This proves
the simultaneous field assertion of Theorem~\ref{ff:main}.
Scalar extension of the potential spaces is legitimate since this
one power \(m\) suffices in every word.

Form the ordinary symmetric algebra
\[
 A=\operatorname{Sym}\left(\bigoplus_\nu
         V_\nu\otimes\overline{\Q}_\ell^{\,b_\nu}\right),
\]
graded by counts of the labels. The single additive group
\(\mathbb G_a\) acts by \(\exp(tN_\nu)\) on every letter with the
same parameter \(t\). Its fixed spaces on words are precisely the
kernels just computed.

\begin{lem}\label{ff:jordan}
The ring \(A^{\mathbb G_a}\) has generators homogeneous in all
the labels of total degree at most \(L\). If the action is trivial,
degree one suffices.
\end{lem}
\begin{proof}\label{proof:loc35}
On a Jordan block of \(N_\nu\) of size \(u\), the positive root
operator of \(\SL_2\) on
\(\operatorname{Sym}^{u-1}(\overline{\Q}_\ell^2)\)
has a single Jordan block of size \(u\). Indeed its successive
coefficients in a monomial basis are the nonzero integers from one
through \(u-1\) in a suitable order. Choose an identification
matching these nilpotents. Taking the direct sum gives one
\(\SL_2\) preserving all labels whose upper unipotent induces the
given additive action. This is an auxiliary representation and
asserts no geometric \(\SL_2\)-action.

As in Lemma~\ref{cv:highestbound}, add the standard module to the
dual of the space generating the symmetric algebra and restrict
invariants at a highest vector of that module. The restriction is
onto by the equivariant extension of each highest vector used
there. The enlarged space has dimension
\(\sum b_\nu^2+2\le b^2+2\). Both root subgroups have polynomial
degree at most \(\max(1,\max_\nu b_\nu-1)\), also on the dual.
Lemma~\ref{cv:orbit} gives the bound \(F(b^2+2,3,b)\).
These arguments apply over the present coefficient field because
the chosen Jordan models, root operators and restriction maps are
defined over \(\Q\). The finite-degree kernels and multiplication
maps commute with field extension, so the degree bound over \(\C\)
descends to \(\Q\) in the models and then extends to
\(\overline{\Q}_\ell\). Splitting the generators into their
multihomogeneous parts preserves invariance and generation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ff:main}]\label{proof:loc36}
Take nonconstant generators \(f_j\) as in Lemma~\ref{ff:jordan},
of respective multidegrees \(d_{\nu j}\). The semisimple
eigenvalue on each such multidegree is
\(\xi_j=\prod_\nu\alpha_\nu^{d_{\nu j}}\). It is independent of
which vector of that multidegree was chosen. Put
\[
 J_{vj}= b!\,s_v(\xi_j)
       = b!\sum_\nu d_{\nu j}s_v(\alpha_\nu)
             \qquad(v\mid p).
\]
This integral matrix has rank at most the number of labels, at
most \(b\). Each entry has absolute value at most \(2b\,b!\,L\).
Indeed on a component of dimension \(n\) the hyperplane powers in
degrees \(0,\ldots,2n\) of even parity are nonzero by the top
intersection number, so \(j\le 2n\le 2b\) for any contributing
cohomological degree \(j\). Apply Lemma~\ref{ff:slopes} and use
\(\sum_\nu d_{\nu j}\le L\).

A monomial \(f^z=\prod_j f_j^{z_j}\) is potentially fixed precisely
when \(Jz=0\). By Lemma~\ref{cv:atoms} with both signs of these rows,
every nonnegative integral solution is a sum of solutions each of
coordinate sum at most \(C(b,2b\,b!\,L)\). Hence each resulting
factor of \(f^z\) is potentially fixed and has total degree at most
\(B_\infty\). Its untwisted degree is twice its number of Tate
letters by Lemma~\ref{ff:slopes}. A nonconstant factor cannot use
only Tate letters, since \(q^{-t}\) with \(t>0\) has infinite order.

For the field \(k_e\) suppose in addition that the original
eigenvalue raised to \(e\) equals one. Raise each short factor's
eigenvalue to \(e\). The resulting elements belong to the cyclic
group \(\mu(K)^e\) of order \(m'=m/\gcd(m,e)\), and their product
is one. Partition the factors into blocks of size at most \(m'\)
whose products in this group equal one. Indeed, if at least \(m'\)
terms remain, the \(m'+1\) partial products starting with the empty
one and ending after the first \(m'\) terms have a repetition.
Remove the intervening nonempty block and repeat. Fewer than \(m'\)
remaining terms already have product one. Each grouped polynomial
is fixed over \(k_e\). This proves the required bound at the level
of polynomial generators.

We detail the passage to words because invariants of
\(\mathbb G_a\) are not exact in general. For arbitrary numbers
of copies, the substitutions of Lemma~\ref{cv:pol} give in every
multidegree a surjection from a finite sum of copies of the
corresponding piece of \(A\). This surjection is equivariant for
the entire reductive group \(\prod_\nu\GL(V_\nu)\), since the
substitutions are identities on \(V_\nu\) tensored with linear
maps on copy spaces. The surjection splits for that
product of general linear groups, hence also for the given additive
subgroup. This supplies invariant lifts in the required multidegree.
Equivalently one can split for the auxiliary \(\SL_2\).
Each lift is a sum of monomials of that same multidegree in the
chosen generators, so the eigenvalue test applies to every monomial.

Projecting the substituted products to degree one on each individual
copy partitions all positions among the short factors. Each projection
preserves the additive invariance and the eigenvalue on its assigned
letters. The Tate positions merely supply the indicated twists,
and omitting them only lowers the length. The remaining positions
are cohomological letters on actual subproducts, with their original
variety labels. The K\"unneth decomposition and the decomposition
into generalized eigenwords are Frobenius-stable. Summing the
word spans therefore proves the forward inclusion in \eqref{ff:span}
after scalar extension, including the usual Koszul signs on
permutations. The opposite inclusion follows by products, and
faithful scalar extension gives the rational equality. No projector
onto an eigenword is being asserted algebraic.

If \eqref{ff:map} is surjective for the indicated short products,
external products of cycles and pullbacks by permutations prove
sufficiency. For the converse, write the large product as a short
one times \(Z\). Pull a class back along the projection, represent
it by cycles on the large product over \(k_a\), and restrict to a
rational zero-cycle of degree one on \(Z_{k_a}\). Such a cycle is
a closed point divided by its degree. More precisely, intersect
with the pullback of that zero-cycle and push forward to the short
product. The projection formula recovers the initial class. This
uses rational coefficients and works even in the absence of a
\(k_a\)-point.
\end{proof}

The argument for \eqref{ff:span} also works for words in
Frobenius-stable subquotients of the individual letters. For a
fixed choice of one subquotient per letter, the same ambient bound
applies because dimensions only decrease and the eigenvalues and
slopes are inherited. A cycle interpretation on selected summands
requires specifying the corresponding geometric maps.

\subsection{Smaller constants from the slope multiplicities}

The denominator and Jordan estimates allow a substantial reduction
before any computation of a Hilbert basis. Let \(\Delta\) be the
least common multiple of the denominators of the normalized slopes
at a single place of \(K\) above \(p\), including the Tate line.
All such places give the same multiset of slopes, since the Galois
group of the splitting field permutes the roots with multiplicity.
If \(u_s\) is the multiplicity of a distinct slope \(s\) in the
whole list, then \(u_s s\in\Z\) by the determinant calculation,
also after adding the contributions of component orbits. Thus
\[
 \Delta\mid\operatorname{lcm}_s u_s,\qquad
 \sum_s u_s=b .
\]
In Theorem~\ref{ff:main} the occurrence of \(b!\) in the argument
of \(C\) may be replaced by \(\Delta\). A bound depending just on
\(b\) is obtained by replacing \(\Delta\) by
\[
 D(b)=\max\{\operatorname{lcm}(u_1,\ldots,u_t):
                u_i\in\Z_{>0},\ \sum_i u_i=b\}.
\]
Here one first clears denominators using the actual \(\Delta\)
and then bounds the entries by means of \(D(b)\). Divisibility
by a maximum taken over partitions is unnecessary.

For a direct growth estimate, if \(J(n)=\operatorname{lcm}(1,\ldots,n)\),
then \(J(2n)/J(n)\) divides \(\binom{2n}{n}\). Indeed each prime
in this ratio occurs once and has a power in \((n,2n]\), giving
a positive summand in the factorial valuation of the binomial
coefficient. Iteration at powers of two gives \(\log J(n)=O(n)\).
For any integer \(1\le t\le b\), the parts at most \(t\) contribute
at most \(J(t)\) to the least common multiple, while the larger
parts have product at most \(b^{b/t}\). Taking \(t\) of order
\(\sqrt{b\log(b+1)}\) yields
\[
 \log D(b)=O(\sqrt{b\log(b+1)}).
\]
As \(L=O(b^8)\), both the potential and fixed-field lengths can
therefore be bounded by
\(\exp(O(b^{3/2}\sqrt{\log(b+1)}))\), including the fixed-field
factor \(2(b!)^2\).

For a specified Jordan model one can also replace the bound \(L\)
by one if all blocks have size one. Otherwise let \(j_0\) be the
largest block size minus one. In the proof of Lemma~\ref{ff:jordan}
the augmented representation is faithful because it includes the
standard module. In four matrix coordinates \(\SL_2\) has one
equation of degree two, and all the representation entries have
degree at most \(j_0\), since inversion there is the adjugate.
Consequently \cite[Proposition~1.2 and Theorem~1.1]{cvDer} give
\[
 \sigma\le 2j_0^3,\qquad
 L'=\max\{2,\lceil(3/2)(\textstyle\sum_\nu b_\nu^2+2)
                                  j_0^6\rceil\}.
\]
The Jordan data may depend on \(\ell\). Neither the uniform bound
nor the common extension degree assumes that they are independent.

\subsection{What a common list of cycles can certify}

A uniform length need not provide the same basis of classes at
different primes. A certificate by complementary intersection numbers
does transfer. The linear algebra behind this distinction is the
classical relation between the full Tate conjecture and
semisimplicity at eigenvalue one, cf.\
\cite[Theorems~1.4 and 1.5]{ffMil}. We give the product version
to specify exactly which finite data suffice.

\begin{cor}[A finite certificate for all coefficient primes]\label{ff:rank}
Suppose each \(X_i\) is of pure dimension. Fix \(a\) as in
Theorem~\ref{ff:main}. For \(Z=X^{\mathbf n}\) of dimension \(d\)
write \(\nu_a^r(Z)\) for the sum of the algebraic multiplicities
on \(H^{2r}(Z)(r)\) of those eigenvalues \(\xi\) with \(\xi^a=1\)
when \(a\) is finite, or of all roots of unity when \(a=\infty\).
These numbers are independent of \(\ell\). The following are
equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all \(Z\) with \(|\mathbf n|\le B_a\) and every \(r\)
there are cycles \(A_i,B_j\) over \(k_a\), of codimensions \(r,d-r\)
respectively, such that
\(\operatorname{rank}_\Q(\deg(A_i\cdot B_j))=\nu_a^r(Z)\).
Here rank zero requires no cycles.
\item At one prime \(\ell\ne p\), Frobenius acts semisimply on
every \(H^j(X_i)\) and \eqref{ff:map} is surjective for every
product in every codimension.
\item The assertion in \textup{(ii)} holds at every \(\ell\ne p\).
\end{enumerate}
Under these conditions the same finite lists in \textup{(i)},
enlarged by products and positional permutations, span the required
classes for all coefficient primes.
\end{cor}
\begin{proof}\label{proof:loc37}
Independence of the multiplicities follows from the untwisted
characteristic polynomials, K\"unneth and the twists. At each
prime Poincar\'e duality and the compatibility of intersection
with cycle classes give
\[
 \operatorname{rank}_\Q(\deg(A_i\cdot B_j))
 \le\dim_{\Q_\ell}T_a^r(Z)\le\nu_a^r(Z).
\]
Thus (i) implies equality throughout at every prime for each
short product. The first equality supplies cycle generators.
The second excludes nontrivial Jordan blocks on every indicated
generalized eigenspace, since passing to a positive power in
characteristic zero preserves the size of those blocks.
For the potential version use the common power \(m\) from
Theorem~\ref{ff:main}.

In particular take \(Z=X_i^2\) and \(r=\dim X_i\), a permitted
length since \(B_a\ge2\). Its middle twisted cohomology contains
\(\End H^j(X_i)\) with Frobenius acting by conjugation, by K\"unneth
and duality. A nontrivial Jordan block on \(H^j(X_i)\) would give
a nonidentity unipotent conjugation on the endomorphisms of that
block after scalar extension. Indeed the scalar eigenvalue cancels,
and only scalar matrices commute with every endomorphism. This
contradicts semisimplicity at eigenvalue one on the square. Hence
the original letters are semisimple. Theorem~\ref{ff:main} propagates
the cycle generators to all products, proving (iii).

Clearly (iii) implies (ii). Under (ii) all product representations
are semisimple for this Frobenius, by diagonalizing each letter.
Duality pairs the selected eigenspaces perfectly with the reciprocal
ones in complementary degree, and the selection rule is closed
under inversion. Thus the pairing on the two Tate spaces is perfect.
Surjectivity in both codimensions permits a choice of cycle bases
at this prime. Their pairing matrix consists of rational intersection
numbers, so its nonzero maximal minor is nonzero over \(\Q\).
This proves (i).
\end{proof}

The extra semisimplicity in this last equivalence is a consequence
of a full-rank intersection certificate and an explicit hypothesis
in the reverse direction. It plays no role in \eqref{ff:span}.
In particular surjectivity alone at one prime has not been used
to infer surjectivity at other primes. The arguments also do not
give saturation of integral cycle images.

\section{Odd Dwork pencils and threefolds}\label{odd:sec}
For an integer $g\ge1$ set $d=2g+1$. On the affine line with $t^d=1$ removed, consider
\[
 X_t:\ \sum_{j=1}^d x_j^d=d\,t\prod_{j=1}^d x_j\ \subset\ \PP^{d-1},
 \qquad V_t=H^{d-2}(X_t)^{\ker(\mu_d^d\to\mu_d)/\mu_d}.
\]
We work in characteristic zero. Here $\mu_d$ denotes the group of $d$-th roots of unity, the map is multiplication and the quotient removes simultaneous scalars. The resulting diagonal group $G_d$ has order $d^{d-2}$. To check smoothness, at a singular point the partial derivatives would give
\[
 x_i^{d-1}=t\prod_{j\ne i}x_j,\qquad
 x_i^d=t\prod_j x_j\qquad(1\le i\le d).
\]
A zero coordinate would make all coordinates zero. Multiplying the second equations and cancelling the nonzero product gives $t^d=1$, excluded by our choice of base.

We use only the invariant middle summand. Put $a=d-2$, let $h$ be the hyperplane class, let $\Delta$ be the diagonal and write $\Gamma_\gamma$ for the graph of $\gamma\in G_d$. The following correspondences of codimension $a$ act as projectors on cohomology,
\[
 \pi_a=\Delta-\frac1d\sum_{j=0}^{a} h^{a-j}\boxtimes h^j,
 \qquad
 e_t=\left(\frac1{d^{d-2}}\sum_{\gamma\in G_d}\Gamma_\gamma\right)\circ\pi_a .
\]
Indeed $\int_{X_t}h^a=d$ and the $j$-th product divided by $d$ sends $u$ to $d^{-1}(\int_{X_t}u\,h^{a-j})h^j$. Weak Lefschetz and duality give precisely these hyperplane lines outside the odd middle degree. The average commutes with $\pi_a$ since $G_d$ preserves $h$. Transposition sends $j$ to $a-j$ and $\gamma$ to $\gamma^{-1}$. Hence $e_t$ is self-adjoint and has image $V_t$. The average descends to the parameter field because Galois permutes the graphs, or equivalently by taking normalized trace from a splitting field.

\begin{prop}\label{odd:columns}
For a very general member the Hodge group on $V_t$ is $\Sp_{2g}$. For this member, or any collection with full joint symplectic Hodge group, generalized Hodge on the tensor words reduces to the primitive columns of each label with
\[
 \dim P_k=\binom{2g}k-\binom{2g}{k-2},\qquad
 L_k=k(2g-k),\qquad c_k=\binom{k}2\quad (1\le k\le g).
\]
With an arbitrary fixed $Y$ one adds the mixed tests of Theorem~\ref{intro:ghc}. For a single degree the largest total length required for the mixed tests is
\[
 B_V(D)=qg+\max\{0\le s<g:s(2g-s)\le R\},
 \qquad D=qg^2+R,\qquad 0\le R<g^2.
\]
\end{prop}
\begin{proof}\label{proof:loc38}
At $t=0$ the degree $jd$ part of the Jacobian ring computes the primitive piece of bidegree $(d-2-j,j)$ by residues \cite{Gr}. The ring has monomial basis with exponents in $[0,d-2]$. The residue numerator is invariant under the determinant-one diagonal group, so a surviving monomial must have equal exponents modulo $d$ by using a root and its inverse in two positions. Thus $(\prod x_i)^j$ is the unique one for $0\le j\le d-2$. The ranks of the invariant Hodge bundles are constant by the averaging idempotent. The positive exponents are $2g-1,2g-3,\ldots,1$. Their partial sums give $L_k$ and then $c_k$ by Theorem~\ref{intro:ghc}. Symplectic contraction is onto in this range by the primitive wedge decomposition \cite[\S17]{cvFH}. We take binomial coefficients with negative lower argument to be zero.

Katz's monodromy calculation \cite[Corollary~8.7]{Katz} gives the full symplectic group on this invariant part. The connected monodromy group lies in the derived generic Mumford--Tate group by the fixed part theorem \cite{Andre}, hence in the Hodge group, which is contained in the symplectic group by polarization. This proves the group assertion. For the bound, a column of height $k$ costs $k(2g-k)$ in $L$. Moving one box from a shorter positive column to a longer column below height $g$ decreases cost since successive marginal costs decrease. Two equal heights below $g$ can be treated the same way. Thus among $q'g+s$ boxes the minimum cost is $q'g^2+s(2g-s)$, achieved already on one label. Inverting gives the formula.
\end{proof}

For $d=7$ there are two nontrivial tests. They are both of rank fourteen, one in degree ten at codimension one and the other in degree fifteen at codimension three. Establishing the first by itself would not give the second by external products. For the quintic invariant part $g=2$, one has $(h_1,h_2)=(3,1)$ and $c_2=(6-4)/2=1$. Thus the only nontrivial support condition on this part for a full symplectic member is
\[
 \ker\!\left(\Lambda^2 V_t \xrightarrow{\ \mathrm{cup}\ } \Q(-3)\right)
             \subseteq N^1H^6(X_t^2,\Q).
\]
Here the arrow integrates the cup product. The kernel has dimension $\binom42-1=5$. Its nonzero Hodge types are $(5,1),(4,2),(3,3),(2,4),(1,5)$, each once. Indeed $\Lambda^2 V_t$ has the six pairwise sums of types of the four lines of $V_t$, and contraction removes one of the two copies of $(3,3)$. The computation identifies the required support without constructing it. In the arithmetic setting, taking the simultaneous theorem of \cite[Theorem~A]{Monodromy} as input for distinct rational labels in its domain gives Theorem~\ref{intro:mix} for all primes separately. No arithmetic group assertion in higher degree follows from that input.

\subsection{A density statement in every odd degree}\label{odd:density}
The distinction between a general complex point and an arithmetically specified parameter can be narrowed. We give separate arguments so that the use of a recent preprint is localized. A subset of positive integer $r$-tuples has box density one if its proportion in $\{1,\ldots,H\}^r$ tends to one.

\begin{thm}\label{odd:box}
Fix a finite list of odd degrees $d_i\ge3$, allowing repetitions, and a smooth projective auxiliary variety $Y/\Q$. Choose a finite set of primes $\mathcal L$ before taking the box limit. There is a set $\mathcal D_{\mathcal L,Y}$ of box density one of parameter tuples $(t_i)$ on which, for every $\ell\in\mathcal L$, the connected arithmetic group contains the product of the symplectic factors acting trivially on $H^*(Y)$ and on the Tate line. For the Hodge assertion assume the following one-variable specialization input from \cite[Definition~6.3 and Theorem~6.6]{BBU}. For each individual invariant variation and for the direct sum of two copies translated by a fixed integer $h\ge3$ as below, the number of positive integers at most $H$ in the smooth base where the fibre fails to have generic Mumford--Tate group is $o(H)$ as $H\to\infty$. Under this input the same set can be chosen with corresponding independence for the Hodge groups. The Hodge assertion allows any fixed complex $Y$.

On this same set, for each $b\ge0$ rational Tate or Hodge
surjectivity on all projected products with $Y^b$ is equivalent
to the corresponding assertion on $Y^b$ under the respective inputs.
For Tate this holds for potential classes and also for classes
fixed over any specified number field, at each $\ell\in\mathcal L$.
Generalized Hodge additionally requires exactly the primitive
column supports of Proposition~\ref{odd:columns}.
\end{thm}

\begin{proof}\label{proof:loc39}
On the product of the smooth parameter opens the geometric fundamental group has independent loops in each coordinate. By Katz and comparison its image is Zariski dense in the product of the symplectic factors and trivial on the constant auxiliary and the Tate line. Fix $\ell$ and let $\Gamma$ be the compact image of the arithmetic fundamental group on this entire list. It suffices to specialize onto $\Gamma$.

Here are details of the finite quotient used to do this. After choosing a stable lattice (the span of a compact orbit of a lattice is contained in a bounded lattice), put $U_i=\Gamma\cap(1+\ell^i M_N(\Z_\ell))$ for $i\ge2$. The spaces
\[
       L_i=\{(u-1)/\ell^i\bmod\ell:u\in U_i\}\subset M_N(\F_\ell)
\]
are additive and form an increasing sequence by the binomial expansion of $u^\ell$ modulo $\ell^{i+2}$. Choose $i$ where they have stabilized. A closed subgroup surjecting onto $\Gamma/U_{i+1}$ meets $U_i$ in representatives of every element of $L_i$. Repeated $\ell$-th powers give representatives at all deeper levels. Successive approximation and closedness show that this subgroup contains $U_i$, hence equals $\Gamma$. The finite quotient defines a connected finite Galois cover of the parameter open over $\Q$. The quantitative Hilbert irreducibility theorem for integral points \cite[Theorem~1.2]{Zywina} gives full specialized image outside $o(H^r)$ tuples. The omitted hypersurfaces contribute $O(H^{r-1})$. This proves the assertion for any fixed finite list of primes by intersection. Passing to a finite extension of the ground field at a chosen point preserves the connected closure.

For the Betti part take a single degree and a fixed integer $h\ge3$. On this pure variation equality of Mumford--Tate groups implies equality of Hodge groups. Indeed the Mumford--Tate group is generated by scalar homotheties and the Hodge group, and the connected kernel of the polarization multiplier is the Hodge group. On the common line with parameters $t,t+h$ the two finite puncture sets are disjoint. Small loops about the first set, based by paths in the common open, are trivial for the second variation. They can be chosen to generate the fundamental group after filling the second set, by the usual punctured-plane generators. Interchanging the roles proves full product geometric monodromy. The fixed part theorem gives the generic product Hodge group. The invariant subvariation with the lattice obtained by intersecting the rational image with integral cohomology modulo torsion is geometric in the sense of \cite[Definition~6.3]{BBU}. It is a direct summand over $\Q$ of a smooth projective variation cut out by the finite group action. Equivalently one may apply the integer theorem to the direct sum of the two full middle variations from the fibre product of the translated families by K\"unneth and project the generic group to the invariant parts. Thus for each fixed $h\ge3$ all but $o(H)$ positive integers up to $H$ give the full Hodge product. The same theorem applied once gives full individual groups outside a set of density zero.

Among full individual specializations of this degree, classify the adjoint Lie algebras by rational isomorphism as Hodge structures under conjugation. Equal classes cannot give the full product, since a Hodge isomorphism would intertwine two independent nontrivial actions. For each fixed $h\ge3$ at most $e_h(H)=o(H)$ equal-class pairs have separation $h$. In intervals of length $M>3$ mark the first occurrence of a particular class. At most three occurrences per interval lie within distance two of it, and all others give pairs. Write $a(H)$ for the largest class size, or zero if there
are no full individual specializations. For each fixed $M>3$ we have
\[
 a(H)\le 3\lceil H/M\rceil+\sum_{h=3}^{M-1}e_h(H),\qquad
 \limsup_{H\to\infty}\frac{a(H)}H\le\frac{3}{M}.
\]
Only the finite sum disappears after division by $H$ at this stage.
Sending $M$ to infinity gives $a(H)=o(H)$. The number of ordered
equal-class pairs is at most $H a(H)=o(H^2)$.

The Lie algebra of the joint Hodge group is reductive. A simple projected symplectic algebra is supplied by a unique simple ideal, because distinct ideals have commuting images. A shared ideal gives an isomorphism of adjoint Hodge structures since the conjugation actions of the common circle agree. Distinct degrees have different symplectic ranks, and a fixed auxiliary contributes only finitely many rational simple ideals. Removing the corresponding classes and the equal-class pairs discards $o(H^r)$ tuples. What remains has independent symplectic factors by the Lie algebra criterion and connectedness. The independent factors act trivially on $H^*(Y^b)$ for
every $b$ by K\"unneth, using the very same group on $H^*(Y)$.
No additional exceptional set is needed. On the independent factors
the invariant tensors are generated by pairings, which after the
appropriate twist are represented by projected diagonals over $\Q$.
Odd multiplicity at any label gives zero invariants by the central
sign. In the even case choose a basis among the products of twisted
pairings. Its vectors are fixed over $\Q$, so the coefficients in
$H^*(Y^b)$, with the remaining twist, are fixed over precisely the
required field for a fixed class, or over some common finite extension
for a potential class. The same expansion with circle invariants
proves the ordinary Hodge assertion. For supports, in the proof of
Theorem~\ref{intro:ghc} only $\mu=0$ can occur in $H^j(Y^b)$.
The tests then reduce to $Y^b$ and the columns. Necessity follows by
taking no moving slots, and for the columns by using the unit on
$Y^b$ and restricting at a point. None of these implications asserts
that the conjectures on $Y$ alone imply them on every $Y^b$.
\end{proof}

\paragraph{Quantifiers in the specialization argument.}
The finite intersection above gives no common set for all coefficient
primes. In the Betti argument the estimates for pairs at each fixed
shift are essential. Individual genericity gives no bound on the
multiplicity of a single adjoint Hodge structure. For a different
sampling rule, the presence of a finite pole in a rational function
of the integer parameter permits a simultaneous argument at all primes
by regular unipotent inertia and rank comparison
\cite[Theorem~9.1]{Series10}. In particular, that argument applies
to $1+1/t$ and does not supply a pole for $t$ itself. This comparison
is independent of the proof of Theorem~\ref{odd:box}.

\subsection{A threefold with full symplectic middle group}
For a type with $h^{3,0}=1$, $h^{2,1}=g-1$ the list is $3,1,\ldots,1$ and $L(\mu)=|\mu|+2\mu_1$ on one factor. At fixed total size $m$ for labels of the same rank the least possible sum of first rows is $\lceil m/g\rceil$, realized on one label by filling columns. Thus
\[
 B_V(D)=g\left\lfloor D/(g+2)\right\rfloor+
          \max\{0,(D\bmod(g+2))-2\}.
\]
For a smooth quintic in $\PP^4$, the degree-five Jacobian piece has dimension $\binom94-25=101$ by the complete intersection of the five quartic derivatives. Hence $g=102$ for its full middle cohomology. If its group is full symplectic, the list has $101$ positive column tests, at $c_k=k-1$ for $2\le k\le102$. This last hypothesis cannot be inferred from full monodromy on the four invariant dimensions of a Dwork member. Indeed the diagonal averaging operator on the latter threefold already gives a proper rational splitting of its $204$ dimensions.

\section{A quadratic exponent for disjoint generation}\label{b:entry}
We now improve the two-step estimate of Theorem~\ref{cv:explicit}. For this argument we restate the word conventions locally. The proof incorporates central weights and the comparison inequalities before taking the final invariant ring.
For an effective pure rational Hodge structure $W$ of weight $d$, write
$M^cW$ for the largest rational Hodge substructure with $p,q\ge c$.
In particular, $M^{d/2}W$ in even weight is the space of rational
Hodge classes. Let $W_1,\ldots,W_a$ be nonzero effective polarizable
rational pure Hodge structures, of possibly different weights $d_i$.
Put
\[
 b_i=\dim W_i,\qquad b=\sum_i b_i\ge1,\qquad
 h=\max_{i,W_i^{p,q}\ne0}|p-q|.
\]
For a labelled finite set $I$ with a fixed order, let
$W_I=\bigotimes_{j\in I}W_{i(j)}$ and $d(I)=\sum_{j\in I}d_{i(j)}$.
For a partition $\mathcal P$ of $I$, the map $\tau_{\mathcal P}$
restores the order of the positions.

\subsection*{Main results}
For $h_0=\max(1,h)$, define
\begin{align}
 D_0&=b(b+1)/2,\quad P_0=\lfloor D_0/2\rfloor,\quad
 m_0=\max(1,b-1,P_0),\nonumber\\
 K&=b!(2h_0)^{b-1},\qquad M=b^2K,\qquad
 N=b^2+b\,2^{P_0}+(K+1)^b,\nonumber\\
 \Sigma&=(D_0+b)!\,m_0^{D_0}(2M)^b,\quad
 \Sigma_0=D_0!\max(1,b-1)^{D_0}(2h_0)^b,\nonumber\\
 \bM&=\max\{2,\lceil3N\Sigma^2/8\rceil\},\qquad
 \bH=\max\{2,\lceil3b^2\Sigma_0^2/8\rceil\}.
 \label{b:eq}
\end{align}

\begin{thm}[Disjoint generation]\label{b:main}
For every such list, every labelled word and every $c\in\bN$,
\[
 M^cW_I=
 \sum_{\substack{\mathcal P,\ 1\le |J|\le B\ (J\in\mathcal P)\\
                  c_J\in\bN,\ \sum_{J\in\mathcal P}c_J=c}}
 \tau_{\mathcal P}\left(\bigotimes_{J\in\mathcal P}M^{c_J}W_J\right).
\]
One may take $B=\bM$ throughout, and $B=\bH$ when $d(I)=2c$.
The empty product contributes $\bQ$ in index zero only. In particular,
\[
 \log\bM=O(b^2\log(b+h+1)),\qquad
 \log\bH=O(b^2\log(b+1)+b\log(h+1)).
\]
\end{thm}
See \hyperref[b:proof]{the proof in Subsection~\ref{b:end}}.

\begin{cor}[Complex varieties]\label{b:geom}
Let $X_1,\ldots,X_t$ be smooth projective connected complex varieties
and $b=\sum_{i,k}\dim H^k(X_i,\bQ)$. For either the ordinary rational
Hodge conjecture or the generalized rational Hodge conjecture in every
degree and index, one has
\[
 \text{validity on all products}
 \quad\Longleftrightarrow\quad
 \text{validity on products of length at most }B,
\]
allowing repetitions, where $B$ is respectively $\bH$ or $\bM$ evaluated
with $h=b-1$. Thus in each case a length
$\exp(O(b^2\log(b+1)))$ suffices.
\end{cor}
See \hyperref[b:geopf]{the geometric deduction in Subsection~\ref{b:end}}.

\subsection*{What the estimate changes}
The key issue concerns the order of two operations. One can first take
highest vectors and then solve inequalities on their products. A
degree bound $L$ for those vectors can occur to a power growing
linearly in $b$ in the resulting length estimate. Here we test
inequalities on the $b$ original weight positions, then realize each
region of highest vectors as the image of a reductive invariant ring.
The argument uses Derksen's theorem \cite[Theorem~1.1]{cvDer} once
per region. All regions obey the same estimate, so their number does
not multiply the bound. Subsection~\ref{b:cost} compares the two
calculations. No optimality or lower bound of quadratic order in the
exponent is asserted.

\subsection{Dependencies for the sharper bound}
In the filtered case we choose a single conjugate attaining the largest
circle exponent on a rational isotypic sum. Requiring the same
conjugate to attain the maximum on the short factors ensures that the
largest allowable coniveau indices add. In the ordinary case the
abelian quotient of the Hodge group admits direct parameters from
conjugates of the Hodge circle. This eliminates the variables used for
the inequalities.

\begin{center}
\begin{tikzpicture}[
 box/.style={draw,thin,align=center,text width=39mm,inner sep=3pt,
 minimum height=11mm,font=\small},
 ext/.style={box,dashed,draw=citeblue}, con/.style={box,double,double distance=0.7pt,line width=.6pt,draw=linkred},
 res/.style={box,thick,fill=black!7}, edge/.style={-{Stealth[length=2mm]}}]
\node[con] (h) at (-4.8,0) {Polarized effective\\letters};
\node[ext] (l) at (0,0) {Highest weights\\\cite{b:mil,b:et}};
\node[ext] (d) at (4.8,0) {Derksen\\\cite[Theorem~1.1]{cvDer}};
\node[box] (p) at (-4.8,-1.8) {Conjugate maxima\\Lemma~\ref{b:pack}};
\node[box] (c) at (0,-1.8) {Weight inequalities\\Lemma~\ref{b:cone}};
\node[box] (n) at (4.8,-1.8) {Null cone\\Lemma~\ref{b:null}};
\node[box] (s) at (-2.4,-3.65) {Filtered generators\\Proposition~\ref{b:slack}};
\node[box] (o) at (2.4,-3.65) {Ordinary generators\\Lemma~\ref{b:ordinary}};
\node[res] (t) at (0,-5.45) {Polarization and\\Theorem~\ref{b:main}};
\node[ext] (f) at (-4.8,-7.25) {Deligne\\\cite[Theorem~2.1]{cvBO}};
\node[res] (g) at (0,-7.25) {Geometric tests\\Corollary~\ref{b:geom}};
\foreach \a/\b in {h/p,l/p,l/c,d/n,p/s,c/s,n/o,s/t,o/t,t/g,f/g}
 \draw[edge] (\a)--(\b);
\draw[edge] (n.south west) -- (2.5,-2.68) -- (0.25,-2.68) -- (s.north east);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.92\linewidth}\footnotesize
Thin borders denote internal steps, dashed borders external results,
a double border hypotheses, and shaded boxes the main conclusions.
Both degree estimates use the group and dimension bounds of
Subsection~\ref{b:weights}. The filtered estimate also uses the
fundamental modules from highest weight theory.
\end{minipage}
\end{center}

\subsection{Weights and the rational filtration}\label{b:weights}
Let $G$ be the smallest rational algebraic subgroup of
$\bGL(\bigoplus W_i)$ containing the Hodge circle in its real points,
with action $z^{p-q}$ for $|z|=1$. The circle is connected, hence lies
in the identity component and $G$ is connected by minimality.
In a word of fixed weight, a rational subspace is a sub-Hodge structure
if and only if it is $G$-stable. Indeed the exponents and the weight
determine both Hodge indices, and the stabilizer of the subspace is
defined over $\bQ$. Each letter is semisimple by the orthogonal
complements supplied by its polarization. The unipotent radical acts
trivially on every simple summand, since its fixed space is nonzero
after extension to an algebraic closure, descends and is stable by
normality. Faithfulness now gives reductivity. Preservation of the
polarizations bounds $\dim G$ by $\sum_i b_i(b_i+1)/2\le D_0$.

Choose a maximal torus $T$ inside a Borel subgroup over
$\overline{\bQ}$ and let $U$ be the unipotent radical of that Borel.
Use an embedding into $\bC$. Denote by $\mu$ the dominant cocharacter
of $T_{\bC}$ conjugate to the complexified circle. Let $\Gamma$ be
the finite image of the based Galois action on the character lattice.
To construct it, transport the conjugate pair of torus and Borel back
by inner conjugation. The ambiguity acts through $T$, trivially on
characters. A finite field of definition of the pair and splitting of
the torus suffices. We use the split highest weight classification
\cite[20.3--20.7]{b:mil}, complete reducibility and the Weyl dimension
formula \cite[Theorem~18.8 and \S\S25--26]{b:et}.

\begin{lem}\label{b:pack}
In any word $W_I$, $(M^cW_I)_{\bC}$ consists of the full isotypic
components with highest weights $\lambda$ satisfying
\[
 x(\lambda):=\max_{\gamma\in\Gamma}
       \langle\gamma\lambda,\mu\rangle\le d(I)-2c.
\]
\end{lem}
\begin{proof}\label{proof:loc40}
The joint action of the Hodge group respects every fixed multidegree. Work first over $\overline{\bQ}$ and then extend scalars to $\bC$. Conjugation of a simple type is computed by transport of the Borel pair, so its orbit consists exactly of the types indexed by $\gamma\lambda$. The highest exponent on one simple component equals
$\langle\lambda,\mu\rangle$, since every weight there differs from
$\lambda$ by subtraction of positive roots. A rational submodule
containing a type contains all its conjugate types. Conversely the sum
of the full indicated components descends, since their collection is
Galois stable. Complex conjugation on the resulting rational Hodge
structure exchanges exponents with their negatives. The upper bound
therefore also gives the lower bound $2c-d(I)$. This proves the claim
without descending an individual simple copy.
\end{proof}

Set
\[
 E=\bigoplus_{i=1}^a W_{i,\bC}\otimes\bC^{b_i},\qquad
 A=\bSym E=\bC[E^*].
\]
Here the symmetric algebra is ordinary even for odd cohomological
degrees. Each multidegree has a rational form, using rational copy
spaces. The argument of Lemma~\ref{b:pack} applies in each such
multidegree. For $\eta\in\Gamma$ let $A_\eta\subset A^U$ be the sum
of the highest weight spaces satisfying
$\langle\eta\lambda,\mu\rangle=x(\lambda)$, in all multidegrees.
It is a subalgebra because all the defining inequalities are linear.
The next sections bound generators of each $A_\eta$ and, separately,
of $A^{G_{\bC}}$.

\subsection{A degree estimate with multiplicative parameters}
The usual null-cone argument can retain the degree in each parameter.
This matters when the exponents of the torus variables are large and
the root subgroup degrees are small.

\begin{lem}\label{b:null}
Let a connected complex reductive group $L$ act linearly on $R$.
Suppose a morphism
$\mathbb A^D\times(\bbG)^z\to L$ takes $(0,1)$ to the identity
with surjective differential. Assume its action entries are polynomial
of degree at most $m$ in each additive variable and Laurent with
exponents in $[-M',M']$ in each multiplicative variable, with
$m,M'\ge1$. Then $\bC[R]^L$ has generators in degrees at most
\[
 \max\{2,\lceil 3(\dim R)\sigma_*^2/8\rceil\},\qquad
 \sigma_*=(D+z)!\,m^D(2M')^z .
\]
\end{lem}
\begin{proof}\label{proof:loc41}
Fix $x\in R$ where some homogeneous invariant of positive degree
is nonzero. The irreducible closure $Z=\overline{Lx}$ misses $0$.
Put $p=\dim Z$. The differential of the orbit map has rank $p$
in characteristic zero. Choose $p$ independent columns in the
differential of the parametrized orbit, using $p_1$ additive and
$p_2$ multiplicative variables. Set the remaining variables at their
base values. The restricted map has dense image in $Z$, since its
image closure has dimension at least $p$.

Write $[t:y]$ for coordinates on the projective closure of $Z$ in
$\mathbb P(\bC\oplus R)$. The linear forms in $y$ have no common
zero there. Choose $p+1$ such forms $u_0,\ldots,u_p$ without a common
zero, cutting the dimension successively by avoiding the finitely many
components. Projection to $[t:u_0:\dots:u_p]$ has closed image and
finite fibres. Indeed each fibre is projective and contained as a
closed subset in the affine chart defined by a nonzero target
coordinate pulled back to the source. Its image is therefore an
irreducible hypersurface missing $[1:0:\dots:0]$. Its affine equation
$f$ has $f(0)\ne0$ and degree $\delta$.

Pull back polynomials of degree at most $j\ge\delta$ on the affine
hypersurface along the restricted parametrization. Density gives
injectivity, and the coordinatewise degree bounds give
\[
 \binom{j+p+1}{p+1}-\binom{j-\delta+p+1}{p+1}
 \ \le\ (mj+1)^{p_1}(2M'j+1)^{p_2}.
\]
The subtracted term counts the multiples of $f$ of degree at most $j$.
The leading terms imply $\delta\le p!\,m^{p_1}(2M')^{p_2}\le\sigma_*$,
including $p=0$. The polynomial $1-f(u_0,\ldots,u_p)/f(0)$ vanishes
at zero and equals one on $Z$. Apply a Reynolds projection on the
polynomials of degree at most $\delta$, preserving the stable
subspaces vanishing on $Z$ and at zero. Such a projection is given by
projection onto the trivial isotypic summand. A positive homogeneous
invariant component of degree at most $\delta$ is nonzero at $x$.
This bounds the null-cone degree by $\sigma_*$. If there are no
nonconstant invariants the claim is immediate. Otherwise apply
\cite[Theorem~1.1]{cvDer}, bounding the Krull dimension of the invariant
ring by $\dim R$.
\end{proof}

For a semisimple group of dimension $D$, one may use $D$ additive
parameters. The span of all adjoint translates of root vectors is an
ideal meeting each simple factor nontrivially, hence is the whole Lie
algebra. Choose a basis among these vectors and multiply the associated
conjugate one-parameter root subgroups in order. This has invertible
differential at zero. In each variable separately the degree is bounded
by the degree of the corresponding root exponential. Passing through
a central isogeny preserves the assertion on the differential.

\begin{lem}\label{b:ordinary}
The algebra $A^{G_{\bC}}$ admits multihomogeneous generators of
degree at most $\bH$.
\end{lem}
\begin{proof}\label{proof:loc42}
Let $D$ be the dimension of the derived group, and $z$ the dimension
of the abelian quotient. The images there of the based conjugates of
$\mu$ span the rational cocharacter space. Otherwise their span
intersected with the integral lattice would define a proper subtorus
over $\bQ$ by Galois descent. Its inverse image in $G$ would contain
the Hodge circle, contrary to minimality. Inner conjugation does not
affect this quotient. Choose $z$ conjugate cocharacters independent
there. Their exponents on $E^*$ have absolute values at most $h$,
since the Galois action permutes the original weights.

Multiply these cocharacters after the $D$ root parameters just
described. The differential is surjective, and each root exponential
has degree at most $b-1$ by nilpotence on each dual letter. Apply
Lemma~\ref{b:null} with $\dim E^*\le b^2$, $D+z\le D_0$ and
$z\le b$. Splitting generators into multidegrees preserves invariance
and generation.
\end{proof}

\subsection{Encoding the comparison of conjugates}
Decompose each $W_{i,\bC}$ into simple $G_{\bC}$-blocks, with a
distinct label $B$ for each copy. Write $k$ for the number of blocks.
List the $b$ weights $\psi_1,\ldots,\psi_b$ in a weight basis,
including multiplicities. Write $j\in B$ when the basis vector labelled
$j$ belongs to $B$. Denote the simple coroots by
$\alpha_i^\vee$, $1\le i\le s$. For $u\in\bN^b$ put
\[
 \Psi(u)=\sum_j u_j\psi_j,\qquad
 \beta(u)=\left(\left(\sum_{j\in B}u_j\right)_B,\
         \big(\langle\Psi(u),\alpha_i^\vee\rangle\big)_{i=1}^s\right)
 \ \in\bZ^{k+s}.
\]
If $\beta(u)=\beta(u')$, the two weights agree on the connected
centre because that centre acts by scalars on each block. They agree
on the derived torus because the simple coroots span its rational
cocharacter space. These subtori generate $T$, so $\Psi(u)=\Psi(u')$.
Moreover $k+s\le b$. Indeed each simple root occurs as a difference
of two weights within one block, by the nontrivial action of its root
vector in the faithful representation. The vectors in $\bQ^b$ with
zero sum on each block thus map onto a space containing $s$ independent
roots and have dimension $b-k$.

For $\gamma\in\Gamma$ set $a_{\gamma j}=\langle\gamma\psi_j,\mu\rangle$
and write $\mathbf a_\gamma$ for this row. For each $\eta\in\Gamma$ define the additive monoid
\[
 \mathcal C_\eta=\{u\in\bN^b:(\mathbf a_\eta-\mathbf a_\gamma)u\ge0
                      \ \text{for all }\gamma\in\Gamma\}.
\]
The entries $a_{\gamma j}$ have absolute value at most $h$. In particular
\[
 u\in\mathcal C_\eta\iff
 \langle\eta\Psi(u),\mu\rangle=\max_{\gamma\in\Gamma}
                         \langle\gamma\Psi(u),\mu\rangle .
\]
This equivalence compares weights. It imposes no dominance constraint on the individual monoid generators. Dominance will enter through the degrees of the fundamental modules.

\begin{lem}\label{b:cone}
There is a finite generating set $\mathcal U_\eta$ of
$\mathcal C_\eta$ with
\[
 0<\|u\|_\infty\le K,\qquad
 |\mathcal U_\eta|\le(K+1)^b,\qquad \|\beta(u)\|_\infty\le M
 \quad(u\in\mathcal U_\eta).
\]
\end{lem}
\begin{proof}\label{proof:loc43}
The real cone is pointed. At an extreme ray $b-1$ linearly independent
constraints are active, including coordinate inequalities when needed.
Otherwise opposite small perturbations independent of the ray would
keep all inequalities. Cofactors give a primitive integral ray vector
after division by a common factor, with each entry at most
$(b-1)!(2h_0)^{b-1}$, using the empty determinant for $b=1$.
Slicing by coordinate sum one gives generation by these rays.
A linear dependence allows one to reduce any conic expression to
at most $b$ rays, by subtracting a multiple of the dependence until
one coefficient vanishes. For an integral point subtract the integer
parts of those coefficients times the primitive vectors. The remaining
integral point has every entry at most $K$. Take all nonzero points
in this box belonging to the monoid. This includes every primitive ray
vector. For a zero cone the empty set suffices.
The coroot pairings on an original letter have absolute value at most
$b-1$ by restriction to the root $\mathfrak{sl}_2$. Hence every entry
in $\beta(u)$ is bounded by $b^2K$ in absolute value.
\end{proof}

\begin{prop}\label{b:slack}
For each $\eta$, the algebra $A_\eta$ has multihomogeneous highest
weight generators of degree at most $\bM$.
\end{prop}
\begin{proof}\label{proof:loc44}
Let $S$ be the simply connected cover of the derived group, with
fundamental modules $F_i$ of highest weights $\omega_i$ and chosen
nonzero highest vectors $v_i$. Use the polynomial ring
\[
 \mathcal R=A\otimes\bSym\left(\bigoplus_{i=1}^s F_i^*\right)
                 \otimes\bC[y_u:u\in\mathcal U_\eta].
\]
The group $S$ acts naturally on the first two factors and fixes the
variables $y_u$. Give the \emph{polynomial variables} the following
weights for a commuting torus $D'=(\bbG)^{k+s}$. A variable in a
copy of block $B$ of $E$ has the corresponding standard weight $e_B$.
Each variable of $F_i^*$ has standard weight $e_{k+i}$. Give $y_u$
weight $-\beta(u)$. The underlying affine space has the opposite
torus weights.

We claim that evaluation at $(v_i)_i$ and $y_u=1$ has image
\[
              \operatorname{ev}(\mathcal R^{S\times D'})=A_\eta .
\]
To see the forward inclusion, split the invariants according to their
degrees $r_B$ in each block, $n_i$ in each $F_i^*$, and $m_u$ in
each $y_u$. All these gradings commute with the action. After removing
the monomial in the $y_u$, such an invariant corresponds to an
$S$-equivariant linear map
\[
       \bigotimes_i\bSym^{n_i}F_i \longrightarrow A_{\mathbf r},
\]
where $A_{\mathbf r}$ denotes the block multidegree.
Its value at $\bigotimes_i v_i^{n_i}$ is zero or a highest vector,
with derived highest weight $\sum_i n_i\omega_i$ and central character
determined by $\mathbf r$. In the latter case let $\lambda$ be its
full weight. Torus invariance gives
\[
        (\mathbf r,\mathbf n)=\beta(w),\qquad
        w=\sum_u m_u u\in\mathcal C_\eta .
\]
The equality on the centre and the coroots shows that
$\lambda=\Psi(w)$, so $\eta$ attains its maximum.

Conversely, split a highest vector of $A_\eta$ of weight $\lambda$
into block multidegrees, which does not change the weight.
For a nonzero component $f$ of degree $\mathbf r$, choose a nonzero
monomial in its expansion in the chosen weight bases in the
copies of the letters in $E$. Count all occurrences of each position $j$ across
the copies, obtaining $w\in\bN^b$. Every monomial has the weight of
$f$, so $\Psi(w)=\lambda$. Consequently $w\in\mathcal C_\eta$ and
$\beta(w)=(\mathbf r,\mathbf n)$ with
$n_i=\langle\lambda,\alpha_i^\vee\rangle\ge0$. Write
$w=\sum m_u u$ using Lemma~\ref{b:cone}. The tensor
$\bigotimes v_i^{n_i}$ generates a simple $S$-submodule of highest
weight $\sum n_i\omega_i$. In fact the highest weight space at
that weight is one-dimensional because attaining the sum forces
every factor to be highest. Complete reducibility gives a map as
above sending that tensor to $f$, by extending from that submodule
by zero on a complement. In coordinates the map evaluated at
$\bigotimes z_i^{n_i}$ for $z_i\in F_i$ is an $S$-invariant
polynomial with coefficients in $A$. Multiplication by
$\prod y_u^{m_u}$ makes it $D'$-invariant, and evaluation recovers
$f$. This proves the claim even for a trivial derived group, with
empty tensor products interpreted as scalars.

It remains to check the parameters in Lemma~\ref{b:null}. Write $P$
for the number of positive roots of $S$, so $P\le P_0$. With $\rho$
the sum of the fundamental weights, the Weyl dimension formula gives
\[
 \dim F_i=\prod_{\alpha>0}
 \left(1+\frac{\langle\omega_i,\alpha^\vee\rangle}
               {\langle\rho,\alpha^\vee\rangle}\right)\le2^P.
\]
Every positive coroot has height at most $P$. Indeed a nonsimple
positive coroot has positive inner product with at least one of its
simple coroot summands by taking its inner product with itself.
Subtracting this summand leaves a positive coroot by the root string
property in the dual system. Repetition exhibits as many distinct
positive coroots as the height. Moving a coroot to the dominant
chamber by the Weyl group shows that its largest eigenvalue on
$F_i$ is at most $P$, by evaluation on $\omega_i$ there.
The associated $\mathfrak{sl}_2$ strings bound each root exponential
degree by $P$. For $E^*$ the bound is $b-1$. Thus the additive
degree is at most $m_0$, the multiplicative exponents have absolute
values at most $M$, and the affine space has dimension at most $N$.
There are at most $D_0$ additive parameters and at most $b$
multiplicative ones. Lemma~\ref{b:null} gives the bound $\bM$.
Taking multihomogeneous generators before evaluation and dropping
zero or constant images yields the claim, since evaluation can
only decrease the degree.
\end{proof}

\subsection{From polynomial generators to disjoint products}\label{b:end}
\phantomsection\label{b:proof}
\begin{proof}[Proof of Theorem~\ref{b:main}]\label{proof:loc45}
The empty word and $2c>d(I)$ are immediate. For a nonempty word let
$r_i$ be the number of its positions of kind $i$. In
\[
 A(\mathbf r)=\bSym\!\left(\bigoplus_i W_{i,\bC}\otimes\bC^{r_i}\right)
\]
the individually multilinear subspace, with degree one in each copy,
is the complexified word. Fix the total degrees $r_i$ by kind.
The full component of those degrees is spanned by images of the
corresponding component in $A$ under linear substitutions on copy
spaces $\bC^{b_i}\to\bC^{r_i}$. Indeed products of pure powers
$\prod_i w_i^{r_i}$ span by polarization. Each $w_i$ is a map
$W_{i,\bC}^*\to\bC^{r_i}$ of rank at most $b_i$, so factors through
$\bC^{b_i}$. Finitely many tuples of substitutions suffice by finite
dimensionality. The resulting equivariant surjection from a finite
direct sum splits by reductivity. Thus every highest vector lifts to
highest vectors of the same weight and every invariant to invariants.

For a highest vector of weight $\lambda$ in the left hand side,
choose one $\eta$ attaining $x(\lambda)$. The lifted vectors belong
to $A_\eta$. Expand them in generators from
Proposition~\ref{b:slack}, retaining just the terms of the required
weight and multidegree. In each product of weights $\lambda_j$
and Hodge weights $d_j'$ the same $\eta$ attains every maximum, so
\[
   \sum_j \frac{d_j'-x(\lambda_j)}{2}
        =\frac{d(I)-x(\lambda)}{2}\ge c .
\]
Each summand is a nonnegative integer, since every conjugate type
occurs in the same rational multidegree with the same weight and
exponents of its parity. For precision, let $q_j=(d_j'-x(\lambda_j))/2$ for $1\le j\le t$ and set $c_j=\min(q_j,c-\sum_{a<j}c_a)$. Induction gives
\[
 c-\sum_{j=1}^u c_j=\max\left(0,c-\sum_{j=1}^u q_j\right)
 \quad(1\le u\le t).
\]
Thus $0\le c_j\le q_j$ and the sum of the assigned indices is exactly $c$. Choosing a common maximizing conjugate is essential for the capacity equality above.

After substitution project to degree one in each labelled position.
For the substituted factors $f_j$, let $[f_j]_J$ denote their component of degree one on $J$ and zero elsewhere. Then
\[
 \left[\prod_{j=1}^t f_j\right]_I
   =\sum_{I=J_1\sqcup\cdots\sqcup J_t}
     \prod_{j=1}^t [f_j]_{J_j}.
\]
Indeed each degree-one coordinate must come from exactly one factor, since all the degrees are nonnegative. Each nonzero term has $|J_j|=\deg f_j\le\bM$. Each resulting factor is zero
or a highest vector of the original factor's weight on its assigned
subword, since the substitutions and projections commute with the
group. The factor belongs to the complexification of its assigned
$M$-space by Lemma~\ref{b:pack}. Thus the right hand side contains
all highest vectors required on the left after scalar extension.
It is a sub-Hodge structure, so contains the components they generate.
The reverse inclusion follows by addition of Hodge indices. Equality
descends to $\bQ$ by faithful scalar extension.

When $2c=d(I)$, lift the invariants directly and use
Lemma~\ref{b:ordinary}. Every nonzero invariant factor has even
weight, since exponent zero occurs only in even weight. Assigning
half of each weight gives the claimed ordinary bound.
Finally $\log K,\log M=O(b\log(b+h+1))$ and
$\log N,\log\Sigma=O(b^2\log(b+h+1))$. The estimate for $\Sigma_0$
follows immediately from \eqref{b:eq}. This proves Theorem~\ref{b:main}.
\end{proof}

\phantomsection\label{b:geopf}
\begin{proof}[Proof of Corollary~\ref{b:geom}]\label{proof:loc46}
Take the nonzero cohomology groups as the letters. The powers of an
ample class from the unit through top degree are nonzero, so each
dimension of a variety is at most $b-1$ and the same holds for the
level. The K\"unneth decomposition is a direct sum of rational Hodge
structures. Its projections therefore preserve $M^c$. Theorem~\ref{b:main}
gives the sum of products on the full cohomology, because a permutation
in a fixed word adds only the scalar Koszul sign
$(-1)^{\sum d_i d_j}$ over inverted positions, using their respective degrees.
No algebraic K\"unneth projector is required.

For ordinary classes one takes exterior products of the given short
cycles and permutes the factors. For generalized Hodge let $N^c$ be
the space of classes vanishing outside a closed set of codimension at
least $c$. For smooth proper complex varieties with rational
coefficients, Deligne's comparison as stated in
\cite[Theorem~2.1]{cvBO} describes this space by proper pushforwards
from smooth varieties of dimension at most the target dimension minus
$c$. A pushforward from dimension smaller by $r\ge c$ increases both
Hodge indices by $r$, hence $N^c\subseteq M^c$. An exterior product
of classes with supports of codimensions at least $c_J$ has support
on their product, by the exterior product in cohomology with supports.
The sum of the indices is $c$, and finite sums use the finite union
of the resulting supports. Thus the short inclusions $M^u\subseteq N^u$
imply every required inclusion. The converse is restriction of the
assertion to a sublist of products. This proves Corollary~\ref{b:geom}.
\end{proof}

\subsection{Comparison and limits}\label{b:cost}
For clarity, consider a two-step estimate for the same filtered
assertion. First drop the torus and scalar variables from
Proposition~\ref{b:slack}. Evaluation of the $S$-invariants then
generates all highest vectors by the same proof. A valid degree
bound at this stage is
\[
 L=\max\left\{2,\left\lceil
 \frac38\big(b^2+\lfloor b/2\rfloor\,2^{P_0}\big)
 (D_0m_0)^{2D_0}\right\rceil\right\}.
\]
Indeed the polarizations bound the rank by $R=\lfloor b/2\rfloor$
using the ranks of orthogonal and symplectic groups. The factorial
$D_0!$ in Lemma~\ref{b:null} is at most $D_0^{D_0}$. Next take
the matrix of differences of conjugate exponents on these generators,
divided by two for parity. Its entries are integral of absolute value
at most $hL$ and its rank is at most $R$, since the columns come
from weights. A valid bound obtained this way is
\[
 B_{\mathrm{two}}=L(2hL+1)^R(R+1)!\max(1,hL)^R .
\]
To verify it, collapse identical columns by adding their multiplicities.
There are at most $(2hL+1)^R$ distinct columns by choosing independent
rows, and decompositions after collapse lift by distributing occurrences.
An extreme ray of the nonnegative comparison cone has at most $R+1$
nonzero entries, since on its support the active comparison rows must
have rank one less than the support size. Cofactors bound its primitive
coordinate sum by $(R+1)!\max(1,hL)^R$. Subtracting integral ray
multiples as in Lemma~\ref{b:cone} uses at most the number of distinct
columns as the multiplier of this bound. The common maximizer makes
the capacities additive exactly as in Theorem~\ref{b:main}.

For $h=b-1$ and $b\to\infty$ one has
$\log L=\Theta(b^2\log b)$ and
$\log B_{\mathrm{two}}=\Theta(b^3\log b)$.
Consequently $\bM/B_{\mathrm{two}}\to0$ in this regime. This is a
strict asymptotic improvement of the displayed upper estimate.
For small lists or a small actual comparison rank the two-step
calculation may be preferable. Both bounds may be far above the
least possible length.

Dependence on level for arbitrary summands cannot be suppressed.
For example, on an elliptic curve with multiplication by $i$, split
$H^1$ over $\bQ(i)$ into lines of circle exponents $1,-1$. For $n>0$
their respective $n$-fold tensor powers together descend to a
two-dimensional effective letter $T_n$. For coprime positive integers
$r,s$, take $s$ copies of $T_r$ and $r$ of $T_s$. The component
choosing $+r$ on each first position and $-s$ on each second position
has exponent zero, as does its conjugate. Their sum descends to a
rational Hodge substructure of type $(rs,rs)$. A product of Hodge
classes on smaller disjoint blocks has zero projection there, since
a nonempty block would require $ur=vs$ for $u\le s$ and $v\le r$,
forcing $u=s$ and $v=r$. Thus $b=4$ permits unbounded length.

\section{Uniform tests over finitely generated fields}\label{fg:sec}
We now treat arbitrary transcendence degree. In positive characteristic
one can retain the arithmetic unipotent radical. In characteristic
zero only the cohomology of the repeated varieties needs to be
semisimple. There is also a criterion in terms of the Hodge--Tate
weights of their socles. A separate estimate for the finite component
group will keep the fixed-field bound within the same order as the
potential bound.

Let $K$ be finitely generated over its prime field and write $G_K$ for its absolute Galois group. Take smooth
projective geometrically connected varieties $X_1,\ldots,X_s$ over
$K$ and an optional such $Y$ used once, and $\ell\ne\operatorname{char}K$.
All cohomology in this section is geometric with coefficients in
$\Q_\ell$. Write $n$ for the total dimension of all the cohomologies
including $Y$ if present, plus one for $\Q_\ell(1)$. We take a nonempty repeated list, since with no such factors the only test is the auxiliary itself. Recall $A_n=\operatorname{lcm}(1,\dots,n)$ of
\eqref{nf:formula} and $U_n=2(n!)^2$ of Lemma~\ref{nf:components}. Define
\[
\begin{aligned}
  D&=n^2+3,& M&=2nA_n^2,&
  \Sigma&=(D+n)!\,n^D(2M)^n,\\
  B_*&=\max\{2,\lceil 3(n^2+2)\Sigma^2/8\rceil\},&&&
  P_*&=5^{2n^2}U_n^n .
\end{aligned}
\]
Here $B_*$ depends only on $n$, as does $P_*$. In a product with
$Y$ we count only the $X_i$ positions.

\begin{thm}\label{fg:length}
In characteristic zero suppose that every $H^j(X_i)$ is semisimple
as a $\Q_\ell[G_K]$-module at the chosen prime $\ell$. In positive characteristic impose no semisimplicity
condition. Rational Tate spaces on all products are spanned by
external products on disjoint positions of length at most
\[
 B_{\rm pot}=B_*\quad\text{for potential classes},\qquad
 B_{\rm base}=P_*B_*\quad\text{for classes fixed over }K.
\]
Twists add exactly and one block uses $Y$ if present. Each bound
is $\exp(O(n^2\log(n+1)))$. For either problem, surjectivity in
all codimensions on a specified product is equivalent to surjectivity
on its subproducts through the corresponding bound, retaining $Y$
if present. These assertions use the same integers over every finite
extension and at every coefficient prime at which the hypotheses
hold. Uniformity here concerns lengths alone.
\end{thm}

\subsection{Finite components with a smaller exponent}
\begin{lem}\label{fg:pack}
Let $R\subseteq\GL_n$ over an algebraically closed field of
characteristic zero have reductive identity component. If every
element of $\pi_0(R)$ has order at most $u$, then
\[
              |\pi_0(R)|\le 5^{2n^2}u^n .
\]
\end{lem}
\begin{proof}\label{proof:loc47}
Let $T$ be a maximal torus of $R^\circ$. As in
Lemma~\ref{nf:components}, $\Gamma=N_R(T)/T$ is finite and surjects
onto $\pi_0(R)$. We first lift $\Gamma$ to a finite subgroup, without
requiring a splitting of its extension by $T$. Choose representatives
$s_a$ with $s_1=1$ and write
$c(a,b)=s_as_bs_{ab}^{-1}\in T$. Conjugation gives an action of
$\Gamma$ on $T$. Put $m=|\Gamma|$, $b_a=\prod_{t\in\Gamma}c(a,t)$.
Multiplying the identity
$c(a,b)c(ab,t)=a(c(b,t))c(a,bt)$ over $t$ gives
\[
 c(a,b)^m=b_a\,a(b_b)b_{ab}^{-1}.
\]
Choose $d_a^m=b_a$ in $T$ with $d_1=1$. Replacing $s_a$ by
$d_a^{-1}s_a$ makes every factor of the cocycle lie in $T[m]$.
The union of these translated representatives times $T[m]$ is
therefore a finite subgroup $F$ mapping onto $\pi_0(R)$.

Realize the finitely many matrices over $\C$ by embedding their
finitely generated coefficient field, then make $F$ unitary by
averaging. We use the commutator method for Jordan's theorem
\cite[\S1.1]{fgTao}, keeping an explicit index. Use operator norm. All members of $F$ satisfying
$\|x-1\|<1/2$ commute pairwise. Otherwise choose a pair $x,y$
in that ball with $0<\|[x,y]-1\|$ as small as possible.
For unitary matrices
\[
          \|[x,y]-1\|=\|xy-yx\|
                 \le 2\|x-1\|\,\|y-1\|.
\]
Thus $z=[x,y]$ is in the ball and commutes with each of $x,y$,
since any nontrivial further commutator with either gives a smaller
distance. On a nonzero $\zeta$-eigenspace of $z$,
$yxy^{-1}=\zeta^{-1}x$. The spectrum of $x$ there would contain
a full orbit under multiplication by $\zeta$. For $\zeta\ne1$ this
orbit sums to zero, impossible since all its members have positive
real part. This proves the assertion.

The subgroup generated by the ball is abelian. Representatives of
its left cosets are at pairwise distance at least $1/2$. The open
balls of radius $1/4$ about them in the real normed space of all
complex matrices are disjoint in the ball of radius $5/4$.
Volume bounds the index by $5^{2n^2}$. Simultaneous diagonalization
shows the abelian subgroup is generated by at most $n$ elements,
since it lies in a product of $n$ finite cyclic groups. Its image
in $\pi_0(R)$ has order at most $u^n$. This proves the bound.
\end{proof}

\subsection{The arithmetic group in positive characteristic}
Choose a smooth geometrically connected model $S$ of $K$ over
its finite field of constants $\F_q$. Shrink it so that all the
varieties extend to smooth projective families. Write $R$ for the
Zariski closure of the joint action on the full cohomologies and
the Tate line, and $H$ for the closure of the geometric fundamental
group. The representations factor through $\pi_1(S)$ by smooth proper
base change, and $G_K\to\pi_1(S)$ is onto by normality. We work over
$\overline{\Q}_\ell$ for the group calculations.

\begin{lem}\label{fg:rad}
Here $H^\circ$ is semisimple and
\[
 R=R_0\times U,\qquad H\subseteq R_0,\qquad
 (R_0^\circ)^{\rm der}=H^\circ,\qquad
 U=1\ \text{or}\ U\simeq\mathbb G_a,
\]
where $R_0^\circ$ is reductive and $U$ is the unipotent radical.
\end{lem}
\begin{proof}\label{proof:loc48}
Each degree is punctually pure by \cite[Th\'eor\`eme~1.6]{Weil}.
Deligne's geometric semisimplicity theorem and his monodromy
corollary \cite[3.4.1(iii), 1.3.9 and its proof]{fgWeilII}
give the assertion for the geometric image in each degree.
The joint connected image maps onto each of these connected
images, so its connected solvable radical projects trivially to
every one of them. The geometric action on the Tate line is trivial.

The normal subgroup $H$ has commutative quotient $R/H$, the closure
of a cyclic group generated by the image of a lift of geometric
Frobenius on the constants. The closure of the powers of one matrix
in a faithful linear representation is the product of the closure
of the powers of its semisimple part and at most one additive group,
obtained by exponentiating the logarithm of its unipotent part.
Indeed both parts belong to the closure by Jordan decomposition,
and their commuting subgroups intersect trivially.
More explicitly, if $\bar g$ is the generator in the quotient and $\bar g_u$ its unipotent part, put $N=\log\bar g_u$. The map $t\mapsto\exp(tN)$ is polynomial and its values on $\Z$ are precisely the powers of $\bar g_u$. For $N\ne0$ its image is a closed copy of $\mathbb G_a$, since the logarithm gives the inverse on this image. The powers of the semisimple part lie in a diagonalizable group and have diagonalizable closure.

The unipotent radical $U$ of $R^\circ$ is normal in $R$.
Its intersection with $H$ is trivial since a normal unipotent
subgroup of $H$ has trivial identity component and a finite unipotent
group in characteristic zero is trivial. Hence $U$ embeds in the
additive factor of $R/H$, and is central by injectivity and
commutativity of the quotient. If $U\ne1$ the projection onto that
factor restricts to an isomorphism on $U$. Indeed the image of a nontrivial connected unipotent group in $\mathbb G_a$ with trivial kernel is all of $\mathbb G_a$, and we are in characteristic zero. After identifying the target with $U$, write this retraction as $\rho:R\to U$. Its kernel $R_0$ contains $H$. Explicitly the inverse to multiplication $R_0\times U\to R$ is
\[
               g\longmapsto \bigl(g\rho(g)^{-1},\rho(g)\bigr).
\]
Centrality makes this a group map on all components. Otherwise take $R_0=R$.
Now $R_0^\circ$ is reductive by construction. Its derived group
lies in $H^\circ$ and contains $H^\circ$ by semisimplicity.
\end{proof}

\subsection{Specialization in characteristic zero}
Let $k$ be the number field of constants of $K$. Choose a smooth
geometrically connected model $S/k$ and spread the families as above.
For every finite set of primes there is a closed point $s\in S$
with full joint image at those primes. This is the
Frattini--Hilbert argument recorded in
\cite[pp.~390--391, \S3.1]{fgCad}. Here are details of the image
step. After choosing stable lattices the compact joint image $C$
has an open normal subgroup $N$ contained in a product of principal
congruence groups of levels $\ell$ for odd $\ell$ and $4$ for
$\ell=2$. It is a product of finitely generated pro-$\ell$ groups.
Indeed one separates the factors by limits of powers with exponents
converging to $1$ at one prime and $0$ at the others. For each
factor the successive congruence quotients embed in the additive
matrix space over $\F_\ell$ via $1+\ell^a X\mapsto X\bmod\ell$.
Taking $\ell$-th powers identifies each image with a subspace
of the next since $a\ge2$ at $2$. The images stabilize, so lifts
of bases through stabilization generate topologically by successive
approximation. Consequently the product $\Phi$ of the pro-$\ell$
Frattini subgroups is open and normal in $C$. In fact each factor
modulo the closure of commutators and $\ell$-th powers is a finite
elementary abelian group. Any proper closed subgroup of a pro-$\ell$
factor has proper image in a finite quotient and there lies in a
subgroup of index $\ell$, which proves the required Frattini property.
A closed subgroup mapping onto $C/\Phi$ intersects $N$ in a subgroup
mapping onto $N/\Phi$. The same limits of powers used for $N$ show that this closed intersection is the product of its prime projections. Each projection is the corresponding whole pro-$\ell$ factor by the Frattini property. Hence the subgroup contains $N$ and equals $C$.
Hilbert irreducibility gives a closed point with connected fibre
in the connected finite \'etale cover for $C/\Phi$. Explicitly,
restrict to an affine open finite \'etale over an open in affine
space and specialize the composite cover to an irreducible fibre.
The result is immediate for $\dim S=0$.

Under transport to $s$ the same group acts on every labelled word,
so all invariant spaces and all external product maps are identified.
This asserts neither a lift of cycles on $s$ nor a single full-image
specialization for infinitely many primes. For one prime it allows
the group estimates over number fields to be used verbatim over $K$.
Independence of the kernel of the component quotient in this
compatible setting also follows from \cite[\S3.1.1--3.1.2]{fgCad}.

\subsection{Imposing the central characters before taking invariants}
\begin{proof}[Proof of Theorem~\ref{fg:length}]\label{proof:loc49}
In characteristic zero specialize as just described. For potential
classes take the connected joint group, and for fixed classes the
full joint group. In either case project to the repeated letters and
the Tate line, replacing each auxiliary letter by invariants under
the entire kernel of this projection as in Theorem~\ref{red:tate}.
The resulting group $R$ has reductive identity component. Put
$R_0=R$, $U=1$. In positive characteristic use the entire list,
including $Y$ if present, and the groups of Lemma~\ref{fg:rad}.
It suffices first to bound the ring of $R^\circ$-invariants on
these letters with copies. The characteristic zero argument for
fixed classes uses the auxiliary spaces just defined with the full
kernel throughout, even at this intermediate stage.

Over an algebraic closure write the sum of the letters as
\[
 E=\bigoplus_{i=1}^{a}D_i\otimes M_i,\qquad d_i=\dim D_i,
\]
using isotypic components for $R_0^\circ$ separately in each
label. The spaces $D_i$ are irreducible. The central group $U$
acts on the multiplicity spaces $M_i$. In the symmetric algebra
$A$ take as many copies of each original letter as its dimension,
using just one for the Tate line and each auxiliary degree.
Thus $\dim A_1\le n^2$. Set $J=(R_0^\circ)^{\rm der}$.

In multidegree $e=(e_i)$ counting the indicated isotypic spaces
over all copies, every nonzero vector fixed by $J$ transforms under
$R_0^\circ$ by one character $\lambda_e$, since the connected
centre acts by scalars and generates $R_0^\circ$ together with $J$.
For $z$ in the connected centre, let $\theta_i(z)$ denote its scalar on $D_i$. Then $\lambda_e(z)=\prod_i\theta_i(z)^{e_i}$ and $\det D_i(z)=\theta_i(z)^{d_i}$. Both sides in the following identity are trivial on $J$. Since $d_i\mid A_n$ this proves the identity on $R_0^\circ$ without extracting roots of characters,
\begin{equation}\label{fg:det}
 \lambda_e^{A_n}=\prod_i(\det D_i)^{e_i A_n/d_i}.
\end{equation}
Only a multidegree with a nonzero $J$-fixed part is being considered. In particular no sufficiency of the central equations for the existence of $J$-invariants is needed.
Pass to a finite connectedness field for the ambient joint group,
so that Frobenius elements project into $R^\circ$. In characteristic
zero take good degree-one places as in Theorem~\ref{nf:bound}.
In positive characteristic take one closed point on a smooth
model over the new constants with good reduction. Write $Q$ for
the size of the residue field at the chosen point $x$ and $\phi_x$
for geometric Frobenius. Let $P_x$ be the splitting field over $\Q$ of the product of the characteristic polynomials on the original cohomologies and the Tate line at $x$. We view it in $\overline\Q_\ell$ via the eigenvalues. By purity and rationality these polynomials have rational coefficients and total degree $n$, so $[P_x:\Q]\le n!$. For every place $w$ of $P_x$ above the residue characteristic put $v_w(\alpha)=\operatorname{ord}_w(\alpha)/\operatorname{ord}_w(Q)$. Form rows
\[
       a_{xw,i}=\frac{A_n^2}{d_i}
                   v_w(\det D_i(\operatorname{pr}_0\phi_x)),
\]
where $\operatorname{pr}_0$ removes $U$. The eigenvalues on $D_i$
occur on the original letters. Indeed they occur on the multiplicity
block since the removed action is commuting unipotent. In
characteristic zero use the inclusion of the auxiliary spaces
into the original cohomology. In that case the degree-one argument
of Theorem~\ref{nf:bound} clears each eigenvalue denominator by
$A_n$. In positive characteristic Lemma~\ref{ff:slopes} and its
slope-multiplicity proof give the same conclusion since every
denominator divides a multiplicity at most $n$. The second $A_n$
clears $d_i$. The entries are integral of absolute value at most
$M$, using the bounds $-1$ and $2n$ on individual slopes.

Set $g_x=\operatorname{pr}_0\phi_x$. In the indicated multidegrees the assertion is
\begin{equation}\label{fg:char}
 \lambda_e=1\quad\Longleftrightarrow\quad
 \sum_i a_{xw,i}e_i=0\quad\text{for every chosen }x,w .
\end{equation}
Indeed by \eqref{fg:det} the sum equals $A_n v_w(\lambda_e^{A_n}(g_x))$. This proves necessity. Conversely the equations make $\lambda_e^{A_n}(g_x)$ a unit at every place over the residue characteristic. It is a product of original eigenvalues, hence a unit away from that characteristic by the argument of Lemma~\ref{ff:slopes}. Each $D_i$ occurs in a fixed cohomological degree of weight $k_i$ (take $k_i=-2$ for the Tate line). Thus all archimedean absolute values are $Q^{A_n\sum_i k_ie_i/2}$. The norm of a unit has absolute value one, giving $\sum_i k_i e_i=0$. Kronecker's argument gives a root of unity in $P_x$, of order at most $U_n$. In characteristic zero the degree-one places considered above are dense for Chebotarev, as in Theorem~\ref{nf:bound}. It follows that $\lambda_e^{A_n U_n!}=1$ on a Zariski dense subgroup and therefore on $R_0^\circ$. A connected group has no nontrivial finite character.
In positive characteristic the character pulled back to the
connected arithmetic group kills the connected geometric group,
which is semisimple. Some power consequently kills the full
geometric group over this connectedness field. It factors through
the constants on the fundamental group. More explicitly, let $b_0$ be the order of the geometric component group over this field and let $F$ denote geometric Frobenius on the new field of constants. Writing $\chi$ for the descended character of $\lambda_e^{b_0}$, we have
\[
 \chi(F)^{\deg x}=\chi(F^{\deg x})=\lambda_e(g_x)^{b_0}.
\]
The right hand side is torsion. Thus $\chi(F)$ is torsion, and continuity of $\chi$ on the procyclic constant group makes its image finite. Zariski density and connectedness again imply $\lambda_e=1$. This proves \eqref{fg:char} using only one closed point in positive characteristic.

Retain a rational basis of the rows, say $z\le n$ of them.
Introduce a torus $T'=(\mathbb G_m)^z$ acting by their columns
on each block. If $A_e$ denotes the multidegree-$e$ part and $C$ the matrix of retained rows, the $T'$-weight of this part is $Ce$. The new torus commutes with $J$ and $U$. Consequently \eqref{fg:char} gives
\[
 A^{R^\circ}=\bigoplus_{e:\,Ce=0} (A_e^J)^U
              =A^{J\times T'\times U}.
\]
In particular no degree bound for generators of $A^J$ has yet
entered the central calculation.

If $U\ne1$, choose a Jordan basis on each $M_i$ and extend its
action to the positive unipotent subgroup of one $\SL_2$ using
symmetric powers as in Lemma~\ref{ff:jordan}. This commutes with
$J\times T'$. Take the dual of the generating space $A_1$ and add
the standard module of this $\SL_2$, trivial on the other factors.
Evaluation there at a highest vector maps polynomial invariants of
$J\times T'\times\SL_2$ onto the desired algebra. Indeed the
highest-vector extension of Lemma~\ref{cv:highestbound} applies
inside each finite-degree part of $A^{J\times T'}$, since these
spaces are $\SL_2$-stable. If $U=1$, omit the extra module and group.

For precision we give the parameter count. The semisimple factors,
using their simply connected covers, have dimension at most $D$.
Parametrize them by products of conjugates of root groups as in
Lemma~\ref{cv:orbit}, with surjective differential at zero. Add
the $z$ torus coordinates at the identity. Entries of the action
have degree at most $n$ in each additive coordinate separately
and Laurent exponents in $[-M,M]$ in each torus coordinate.
The first assertion follows from the dimensions of the individual
letters before taking copies and from the added standard module.
For an orbit closure of dimension $p$ missing zero, select $p$
independent differential columns at the identity and fix all other
parameters there. The image is still dense in the orbit closure.
With $p_1$ additive and $p_2$ torus columns selected, the same
hypersurface projection of degree $\delta$ as in
Lemma~\ref{cv:orbit} now gives
\[
 \binom{j+p+1}{p+1}-\binom{j-\delta+p+1}{p+1}
 \le (nj+1)^{p_1}(2Mj+1)^{p_2}\qquad (j\ge\delta).
\]
This counts the monomials in the pullback, allowing negative
exponents in the torus coordinates. Comparing leading coefficients
gives $\delta\le p!\,n^{p_1}(2M)^{p_2}\le\Sigma$, also for $p=0$.
Averaging the separating polynomial and applying
\cite[Theorem~1.1]{cvDer} as in that lemma gives degree at most
$B_*$. Evaluation at the extra highest vector cannot increase degree.
Taking homogeneous components in the original labels is allowed
since all the actions preserve them.

For fixed classes the component group acts on $A^{R^\circ}$. Indeed $R^\circ$ is normal and $g(A^{R^\circ})=A^{R^\circ}$ for every $g\in R$. Neither the chosen decomposition into blocks nor the auxiliary $\SL_2$ needs to be preserved by the components.
Every element of $\pi_0(R_0)$ has order at most $U_n$ by the
eigenvalue argument of Lemma~\ref{nf:components}. In positive
characteristic use the Chebotarev theorem \cite[Ch.~9]{fgSerre} for closed points on the
smooth model when its dimension is positive, and the single
Frobenius generator otherwise. The projection removing $U$ does
not change eigenvalues. Lemma~\ref{fg:pack} and the finite-group
argument of Theorem~\ref{nf:fixed} now give degree at most $P_*B_*$.

For passage to words, substitutions split equivariantly under the
product of the general linear groups of the original letters as
in the proof of Theorem~\ref{ff:main}. This supplies invariant lifts
even in the presence of $U$. Projection to individual degree one
partitions all positions. Auxiliary degree one places $Y$ in just
one block. If a block contains $u_{ij}$ letters of type $H^j(X_i)$, auxiliary degree $k$ (zero when absent) and $t$ copies of $\Q_\ell(1)$, purity applied at a good point of a field fixing the block gives
\[
     1=Q^{(\sum_{i,j}j u_{ij}+k-2t)/2},\qquad
     2t=\sum_{i,j}j u_{ij}+k .
\]
Here $Q>1$ is the residue cardinality. Thus $t$ is precisely the codimension and sums to the required twist. The span identity descends by extension of scalars since kernels of linear equations for invariance and images of linear product maps commute with field extension.
The cycle implications follow by products and restriction against
a closed point divided by its degree as in Theorem~\ref{nf:fixed}.
Finally $A_n\le n!$ gives the asserted growth. Finite extensions
preserve the hypotheses by finite-index restriction, and purely
inseparable extensions preserve the \'etale action.
\end{proof}

\subsection{Determinants of socles}
In characteristic zero fix a full-image specialization at $\ell$ as
above, with residue field $L$. For each nonzero repeated degree
$V_i=H^{j_i}(X_{a(i)})$ let $S_i$ be its $\Q_\ell$-socle, the sum of
all simple submodules, and put $m_i=\dim S_i$, $\psi_i=\det S_i$.
These subspaces are the same for $G_L$ and $G_K$ under transport.
At $v\mid\ell$ of $L$ write $w_{vi}$ for the single Hodge--Tate
weight of $\psi_i$, with $\Q_\ell(-1)$ of weight one.
Form the integer matrix $B_{vi}=2w_{vi}-j_i m_i$.

\begin{thm}\label{fg:socle}
Assume surjectivity for \emph{all} products through the corresponding
bound of Theorem~\ref{fg:length}, in either the fixed or the potential
setting at $\ell$, retaining $Y$ if present. Then
\[
  \text{every $V_i$ is semisimple}\quad\Longleftrightarrow\quad
       \exists\,t\in\Z_{>0}^{\#\{i\}}\quad Bt=0 .
\]
Consequently the weight condition suffices to propagate the tests
to all products.
\end{thm}
\begin{proof}\label{proof:loc50}
Semisimplicity gives $S_i=V_i$. The perfect pairing with values
in $\Q_\ell(-j_i)$ from hard Lefschetz and duality then gives
\[
 V_i\simeq V_i^\vee(-j_i),\qquad
 \psi_i^{\,2}\simeq\Q_\ell(-j_i m_i),\qquad 2w_{vi}=j_i m_i .
\]
For $j_i$ above the middle degree one uses the inverse of the corresponding hard Lefschetz isomorphism before applying cup product and trace. In particular every column vanishes. Conversely assume the cone $\{t\ge0:Bt=0\}$
contains a positive vector. Each coordinate is positive on some
extreme ray by intersecting the cone with $\sum t_i=1$ and taking
vertices. On a ray of support size $h+1$ the corresponding columns
have rank $h$, since a second kernel direction would allow small
perturbations to either side. The signed maximal minors of $h$
independent rows give an integral vector on the ray after a possible
sign change. For $h=0$ take a unit vector. Since
$0\le w_{vi}\le j_i m_i\le 2n^2$, summing at most $n$ such
vectors yields a positive solution with
\[
                 \sum_i m_i t_i\le n^2 n!(2n^2)^n\le B_* .
\]
The last inequality follows from $D=n^2+3$ and $n\ge2$.

Let $\chi_\ell$ be the cyclotomic character. For every $v\mid\ell$ the equations read
\[
      \sum_i j_i m_i t_i=2\sum_i w_{vi}t_i=2r .
\]
In particular $r$ is an integer independent of $v$. The character $(\prod_i\psi_i^{t_i})\chi_\ell^r$ has weight $\sum_i w_{vi}t_i-r=0$ at every $v\mid\ell$.
It has finite image over $L$ by Sen's theorem and the last paragraph
of the proof of Lemma~\ref{nf:parallel}, hence over $K$ by full
image. In the fixed problem let $e$ be its order, at most $U_n$
by a good Frobenius realizing a generator over $L$ as in
Corollary~\ref{nf:fixedshort}. In the potential problem take $e=1$.

For $Z_t=\prod_i X_{a(i)}^{e m_it_i}$, exterior antisymmetrization and the K\"unneth inclusion give
\[
   \mathcal D=\left(\bigotimes_i(\det S_i)^{\otimes et_i}\right)(er)
          \hookrightarrow H^{2er}(Z_t)(er).
\]
The length of $Z_t$ is $\sum_i e m_i t_i\le eB_*$. It is at most $B_*$ in the potential case and at most $P_*B_*$ in the fixed case since $U_n\le P_*$. The line therefore lies in the cycle span by the tests, removing $Y$ by a zero-cycle of degree one with rational coefficients. Apply the polarization
argument of Theorem~\ref{nf:short} to the generic product with an
embedding $\overline K\hookrightarrow\C$. Over a finite extension
fixing finitely many cycles spanning a vector on the line, their
rational Betti span is definite under the signed primitive polarization.
Their $\Q_\ell$-span $W$ is therefore a nondegenerate trivial submodule by comparison. This assertion concerns the restriction to $W$ of a rational form. The line $\mathcal D$ itself could be isotropic over $\Q_\ell$. Orthogonal projection onto $W$ followed by any linear retraction $W\to\mathcal D$ gives an equivariant retraction $\pi$ over a finite extension $K'/K$. Since $\mathcal D$ is $G_K$-stable,
\[
    [G_K:G_{K'}]^{-1}\sum_{g\in G_K/G_{K'}}g\pi g^{-1}
\]
is a well-defined $G_K$-equivariant retraction, each summand restricting to the identity on $\mathcal D$. For each $i$ restrict the retraction, after untwisting,
to $\bigwedge^{m_i} V_i$ tensored with all the other determinant
lines, then cancel those other lines by their duals. This splits
$\det S_i$, so contraction as in Theorem~\ref{nf:short} splits
$S_i\subseteq V_i$. Any nonzero complement would contain a simple
submodule, contradicting the definition of the socle.
\end{proof}

This condition requires information on the submodules and their
weights. For the split CM example after Theorem~\ref{nf:short}
both individual simple summands have nonparallel characters while
their sum has parallel determinant. Demanding parallelism for
every submodule would be strictly stronger.

\begin{cor}\label{fg:constants}
The weight condition is automatic if the field of constants $k$ of
$K$ satisfies Lemma~\ref{nf:parallel}. For either problem the short
tests also force semisimplicity if for each repeated variety some
automorphism of $K$ inducing a complex conjugation on $k$ carries
that variety to a $K$-isomorphic copy of a member of the list.
\end{cor}
\begin{proof}\label{proof:loc51}
Some power $\psi_i^b$ factors through $G_k$ because the connected
geometric monodromy group is semisimple by Deligne
\cite[Corollaire~4.2.9(a)]{fgHodge} and comparison. Indeed the
topological fundamental group is dense in its profinite completion
and Zariski closure of rational monodromy matrices commutes with
extension of scalars by the linear equations on polynomial coefficients
in each bounded degree. The descended character is unramified
outside finitely many places and Hodge--Tate above $\ell$ by
restriction to $L$. For unramifiedness exclude also places ramified
in $L/k$. Hodge--Tate comparison descends through finite local
extensions by taking a normal closure and applying semilinear
Galois descent to the invariant period spaces.

In the first case Lemma~\ref{nf:parallel} applies by its proof.
Purity at a good specialization gives $2w_{vi}=j_i m_i$. In the
second case transport the socle by the chosen automorphism.
The exponents for the transported determinant power at an embedding
$\sigma$ of $k$ are the original exponents at $\sigma c$, where $c$
denotes the conjugation on $k$. The mean-zero calculation in
Theorem~\ref{nf:short} shows their sum is constant as $\sigma$ varies,
using a lift of $c$ to complex conjugation on the normal closure.
Thus the product of the two determinant powers is cyclotomic up to
finite order. Purity forces the sum of weights to be $b j_i m_i$.
Consequently the product of the two determinants twisted by $j_i m_i$
has finite order itself. Split this pair as in Theorem~\ref{fg:socle},
using at most $2n$ positions before raising to the order in the
fixed problem. Cancel the transported determinant line and contract
to split $S_i$. This works separately for each letter.
\end{proof}

For potential tests the conjugation condition may use a geometric
isomorphism in an embedding $K\subset\C$. Work over the compositum
of $K$ and its conjugate, enlarged by a finite extension defining
the isomorphism and its conjugate, inside $\C$. This finitely
generated field is stable under conjugation and its Galois image
in $G_K$ is open since the relative algebraic closure of $K$ there
is finite and the remaining extension is regular. Potential invariant
spaces are unchanged and the given cycles are available by base
change. Apply the two-line argument to the socle over that field,
then average over cosets to deduce semisimplicity over $K$.

\subsection{A common criterion from the top weight}
Assume $\operatorname{char}K=p>0$ and omit the auxiliary, allowing
every variety on the list to repeat. Write $d=\dim S$. For any product
$Z$ and codimension $r$ consider the lisse sheaf $\mathcal V_\ell$
of the spread of $H^{2r}(Z)(r)$ on $S$ and its geometric generic
stalk $V_\ell$. Here $|S|$ denotes the set of closed points, $\deg x=[\kappa(x):\F_q]$ and $\phi_x$ is geometric Frobenius at $x$. Let $F$ be geometric Frobenius on the constants. For the fixed problem define $\nu_K(Z,r)$ as the
order of the pole at $t=q^{-d}$ of
\[
 L(S,\mathcal V_\ell,t)=\prod_{x\in |S|}
     \det(1-t^{\deg x}\phi_x\mid\mathcal V_{\ell,\bar x})^{-1}.
\]
An absent pole counts as zero. For the potential problem use
\[
        \nu_{\rm pot}(Z,r)=\sup_{K'/K}\nu_{K'}(Z_{K'},r)
\]
over finite separable extensions, with their own models and
constant fields. The following lemma shows that the supremum is a maximum. To compute dimensions for algebraic groups we extend $V_\ell$ to $\overline\Q_\ell$, retaining its notation.

\begin{lem}\label{fg:poles}
With $R_0$ as in Lemma~\ref{fg:rad}, the two numbers are independent
of $\ell$ and of the chosen good model and equal respectively
\[
                   \dim V_\ell^{R_0},\qquad
                   \dim V_\ell^{R_0^\circ}.
\]
One finite extension of degree at most $P_*$ attains all the maxima
simultaneously in $\ell,Z,r$ and fixes all potential Tate classes
there.
\end{lem}
\begin{proof}\label{proof:loc52}
The Euler product has rational coefficients independent of $\ell$
by \cite[Th\'eor\`eme~1.6]{Weil}. The trace formula
\cite[Rapport, Th\'eor\`eme~3.1]{fgSGA} gives
\[
 L(S,\mathcal V_\ell,t)=
 \prod_{i=0}^{2d}
  \det\!\left(1-tF\mid H_c^i(S_{\overline{\F}_q},\mathcal V_\ell)\right)^{(-1)^{i+1}} .
\]
In particular the series is rational
over $\Q$. Indeed a normalized denominator of any fixed admissible
degree, with a fixed numerator degree bound, satisfies linear
equations over $\Q$ on finitely many unknowns. Finitely many equations
span the augmented row space, so solvability over $\Q_\ell$ implies
solvability over $\Q$. By \cite[Th\'eor\`eme~3.3.1 and 3.3.4]{fgWeilII} the
terms of degree $i<2d$ have weights at most $i$ since the sheaf is
pure of weight zero. They cannot contribute or cancel at $q^{-d}$.
By Poincar\'e duality for lisse sheaves the top group is
\[
 H_c^{2d}(S_{\overline{\F}_q},\mathcal V_\ell)
       =(V_\ell)_H(-d)=V_\ell^H(-d),
\]
using geometric semisimplicity for the canonical map from invariants to coinvariants. Indeed the dual of the untwisted coinvariants is the fixed subspace of $V_\ell^\vee$, identified with global sections on the geometric base. The canonical map is an isomorphism on each trivial geometric summand and both sides vanish on each nontrivial simple summand. Since the twist $(-d)$ multiplies Frobenius by $q^d$, the order in question is
\[
 \nu_K(Z,r)=\dim\ker\!\left((F-1)^{m}\mid V_\ell^H\right),
 \qquad m=\max(1,\dim V_\ell).
\]
In particular this is an algebraic multiplicity, which can exceed the dimension of the kernel of $F-1$.

The group $R_0/H$ is commutative with reductive identity component,
hence diagonalizable over the algebraic closure. Its action on
$V_\ell^H$ commutes with $U$. The semisimple part of Frobenius
there comes from a dense cyclic generator of $R_0/H$, while the
unipotent part comes from $U$. In fact on a character summand of $R_0/H$ of character $\xi$ the operator has the form $\xi(\bar F)\exp(N_\xi)$ for a nilpotent $N_\xi$, where $\bar F$ is the projection to $R_0/H$. Thus $F-1$ is invertible if $\xi(\bar F)\ne1$, and nilpotent otherwise. Since the powers of $\bar F$ are dense, the second case occurs precisely for the trivial character. This identifies the generalized eigenspace at $1$ with $V_\ell^{R_0}$. Its dimension depends only on the generic representation. Indeed the filtration by kernels of successive powers of the logarithm of $U$ is stable under $R_0$, with trivial $U$-action on the successive quotients. It splits as a filtration of $R_0$-modules by reductivity, so deleting $U$ realizes the semisimplification. For $U=1$ this argument uses the one-step filtration.
For a finite separable extension the algebraic image contains
$R^\circ$ and is a union of components, hence its reductive factor
contains $R_0^\circ$. The connectedness extension gives the maximum
and has degree at most $P_*$ by the component argument above.
Choose this extension at one prime. As the pole orders over
\emph{every} finite separable extension are independent of $\ell$,
this single extension attains the maximum at all primes and for
every product. For any such extension the fixed spaces of the
reductive factors are included in $V_\ell^{R_0^\circ}$, hence equal
by dimension. Taking $U$-invariants on both sides gives equality
of the actual fixed and potential spaces because $U$ is connected.
No uniform choice of Jordan forms is used.
\end{proof}

\begin{thm}\label{fg:transfer}
Let $\operatorname{char}K=p>0$ and let every factor be repeatable,
with no separate one-use auxiliary. For the fixed or potential Tate
problem let $\nu$ denote the corresponding number above.
The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On every product $Z$ through the corresponding bound of Theorem~\ref{fg:length} and in every codimension $r$ there are finite lists of cycles $A_i,B_j$ of codimensions $r,\dim Z-r$ over $K$ (respectively $\overline K$) satisfying
\[
           \operatorname{rank}_\Q \bigl(\deg(A_i\cdot B_j)\bigr)_{ij}=\nu(Z,r).
\]
The empty matrix is allowed when $\nu(Z,r)=0$.
\item At one prime $\ell\ne p$, the repeated cohomologies are
semisimple as $G_K$-modules and rational Tate surjectivity holds
on all products in the stated setting.
\item The same assertion holds at every prime $\ell\ne p$.
\end{enumerate}
Under these conditions the same finite lists of cycles, with
external products and permutations, suffice at all primes.
\end{thm}
\begin{proof}\label{proof:loc53}
Fix $\ell\ne p$. Let $R'=R_0$ in the fixed setting and $R'=R_0^\circ$ in the potential setting. The actual invariant space is $(V_\ell^{R'})^U$. The cycle map followed by pairing against the classes of the $B_j$ gives the inequalities
\[
 \operatorname{rank}_{\Q}(\deg(A_i\cdot B_j))_{ij}
 \le\dim\langle\operatorname{cl}(A_i)\rangle
 \le\dim (V_\ell^{R'})^U
 \le\dim V_\ell^{R'}=\nu(Z,r).
\]
The left rank is unchanged by extension of scalars and the last equality is Lemma~\ref{fg:poles}. Under (i) all inequalities are equalities at every prime. Hence on the tested products the cycles span the actual invariants and $U$ fixes the entire $R'$-invariant subspace.

Take $Z=X_i^2$ and $r=a=\dim X_i$, which is allowed since both bounds are at least two. For $W=H^j(X_i)$, duality and K\"unneth exhibit an equivariant summand
\[
  \End(W)\simeq W\otimes H^{2a-j}(X_i)(a)
                         \subset H^{2a}(X_i^2)(a).
\]
This inclusion is needed only on cohomology. If $U$ acts nontrivially on $W$, decompose $W=\bigoplus_\alpha D_\alpha\otimes M_\alpha$ into isotypic components for the full $R_0$, after extension to $\overline\Q_\ell$. By centrality its infinitesimal action is $\bigoplus_\alpha 1\otimes N_\alpha$ with some nonzero nilpotent $N_\alpha$. Choose a Jordan chain $N_\alpha v_2=v_1$, $N_\alpha v_1=0$, and take the coordinate projection $P$ onto $v_1$ in a Jordan basis. Then
\[
           (N_\alpha P-PN_\alpha)v_2=-v_1\ne0 .
\]
Extending $1\otimes P$ by zero on the other summands gives an $R_0$-fixed endomorphism moved by $U$, contradicting equality in the last inequality in either setting. Thus $U$ acts trivially on each repeated degree, proving semisimplicity. The short cycle bases propagate by
Theorem~\ref{fg:length}, proving (iii).

Conversely under (ii) the radical acts trivially. The dual representation decomposes as the sum of the duals of the trivial isotypic component and of its complement, the latter having no invariant vectors by complete reducibility. Poincar\'e duality identifies this dual with $H^{2\dim Z-2r}(Z)(\dim Z-r)$. Thus the two invariant spaces in complementary degrees pair perfectly. Choose cycles giving bases at
the indicated prime. Their intersection matrix has rational entries
and rank $\nu$ at that prime, hence over $\Q$. This gives (i), and
(iii) implies (ii).
\end{proof}

The pole order uses the whole family. For example, if the geometric group on a rank-four
letter contains the standard $\Sp_4$, its endomorphism invariants
are the scalars, fixed by arithmetic Frobenius. The pole order for
that endomorphism sheaf is one, whereas a local semisimple matrix
with distinct eigenvalues has commutant of dimension four. Using
a summand as a cycle test still requires its algebraic projection.
The pole description is a finite list of numerical conditions.
No procedure to recover the rational functions from a prescribed
number of local factors is asserted. Ambrosi
\cite[Conjecture~1.1.1 and Theorem~1.2.1]{fgAmb} assumes potential Tate surjectivity and equivariant splitting of the inclusion of the fixed space for every smooth proper variety over every finite extension of $\F_p$ in the given codimension and at the chosen prime. He deduces potential Tate surjectivity over finitely generated fields of characteristic $p$.
Here the hypotheses concern the products of a specified list over
the given field, and the conclusion involving all primes retains
the semisimplicity requirement.

\section{Scope and reproducibility}
Theorems~\ref{fg:length} and~\ref{fg:transfer} establish Theorem~\ref{intro:fields}. The characteristic-zero socle criterion uses information on submodules. The positive-characteristic pole tests use the entire family. None of the finite reductions constructs the required primitive supports. They identify where a geometric construction would suffice and, for mixed products, how to propagate it. Density in the integral boxes is independent of a claim for every rational tuple. All correspondence operations here allow rational denominators.

\subsection*{Code and reproducibility}
For a list of first indices $p_i$ of weight $w$, the primitive character in column $k$ is
\[
 [z^k](1-z^2 x^w)\prod_{i=1}^{2g}(1+zx^{p_i}).
\]
Indeed subtracting the contracted exterior power shifts first indices by $w$. The file \texttt{characters.py} checks the odd Dwork and threefold lists in Section~\ref{odd:sec} for $2\le g\le32$ and $g=50,102$, including columns zero and one. The CPU uses the Gaussian binomial recursion for consecutive indices and ordinary binomial expansion for the threefold. The CUDA kernel multiplies one factor at a time over eight distinct primes. All exterior and primitive coefficients lie between zero and $2^{204}$ by the dimension bound, below the product of the primes. The program compares every residue to the CPU value before hashing. The run on a GeForce RTX 3050 Laptop GPU with CuPy 14.2.0 agreed on $1\,515\,780$ coefficients across $1\,424$ characters. The check is independent of the proofs. These are archived figures. The new companion script \texttt{bounds.py} compares the two-step and single-step integer estimates in \eqref{b:eq} and Subsection~\ref{b:cost}. It is independent of the proof. The file \texttt{historical/characters.py} preserves the earlier computation.

The computational supplement is identified in \cite{ZenodoCode}. The separate archive contains the source programs, input data and runnable instructions.
The accompanying files and checksums specify the version used here.

\section*{Provenance statement}
OpenAI tools assisted with mathematical drafting, checking arguments, locating sources, programming and typesetting. The references identify external mathematical inputs. The density assertion on the Hodge side explicitly uses a preprint. This manuscript is a research draft for independent verification.


\begin{thebibliography}{99}\raggedright
\bibitem{LZ} G.~I.~Lehrer and R.~B.~Zhang, The Brauer category and invariant theory, \emph{J. Eur. Math. Soc.} \textbf{17} (2015), 2311--2351. \href{https://arxiv.org/abs/1207.5889}{arXiv:1207.5889}.

\bibitem{cvFH} W.~Fulton and J.~Harris, \emph{Representation Theory.
A First Course}, Graduate Texts in Mathematics 129, Springer, 1991.
\href{https://doi.org/10.1007/978-1-4612-0979-9}{doi:10.1007/978-1-4612-0979-9}.

\bibitem{Monodromy} S.~Pineda Montoya, \emph{Simultaneous arithmetic monodromy and Tate classes for rational mirror quintics}, Hexagon preprint \href{https://hexagonmath.org/pdf/2612.02079v1}{2612.02079v1} (2026).

\bibitem{Series02} S.~Pineda Montoya, \emph{Integral Tate classes and intersection pairings on products of mirror quintics}, companion preprint, 17 December 2026.

\bibitem{Series07} S.~Pineda Montoya, \emph{Zero-cycles, coniveau and torsion on quintic threefolds}, companion preprint, 17 December 2026.

\bibitem{Series11} S.~Pineda Montoya, \emph{From finite cycle lists to Hodge and Tate tensors on arbitrary products}, companion preprint, 17 December 2026.

\bibitem{fgWeilII} P.~Deligne, La conjecture de Weil, II,
\emph{Publ. Math. IH\'ES} \textbf{52} (1980), 137--252.
\href{https://doi.org/10.1007/BF02684780}{doi:10.1007/BF02684780}.

\bibitem{fgSGA} P.~Deligne et al., \emph{Cohomologie \'etale
(SGA $4\frac12$)}, Lecture Notes in Mathematics 569,
Springer, 1977, Rapport sur la formule des traces.

\bibitem{fgCad} A.~Cadoret, On $\ell$-independency in families of
motivic $\ell$-adic representations, \emph{Manuscripta Math.}
\textbf{147} (2015), 381--398.
\href{https://doi.org/10.1007/s00229-015-0737-7}{doi:10.1007/s00229-015-0737-7}.

\bibitem{cvBO} O.~Benoist and J.~C.~Ottem, Two coniveau filtrations,
\emph{Duke Math. J.} \textbf{170} (2021), 2719--2753.
\href{https://doi.org/10.1215/00127094-2021-0055}{doi:10.1215/00127094-2021-0055}.

\bibitem{cvHa} F.~Hazama, The generalized Hodge conjecture for stably
nondegenerate abelian varieties, \emph{Compos. Math.} \textbf{93} (1994),
129--137. \href{https://www.numdam.org/item/CM_1994__93_2_129_0/}{Numdam}.

\bibitem{cvAb} S.~Abdulali, Abelian varieties and the general Hodge conjecture,
\emph{Compos. Math.} \textbf{109} (1997), 341--355.
\href{https://doi.org/10.1023/A:1000274922979}{doi:10.1023/A:1000274922979}.

\bibitem{cvVial} C.~Vial, Generic cycles, Lefschetz representations,
and the generalized Hodge and Bloch conjectures for Abelian varieties,
\emph{Ann. Sc. Norm. Super. Pisa Cl. Sci.} (5) \textbf{21} (2020),
1411--1451.
\href{https://doi.org/10.2422/2036-2145.201811_010}{doi:10.2422/2036-2145.201811\_010}.
Numbering follows \href{https://arxiv.org/abs/1803.00857}{arXiv:1803.00857}.

\bibitem{cvSpr} T.~A.~Springer, \emph{Linear Algebraic Groups},
second edition, Birkh\"auser, 1998.
\href{https://doi.org/10.1007/978-0-8176-4840-4}{doi:10.1007/978-0-8176-4840-4}.

\bibitem{cvPV} V.~L.~Popov and E.~B.~Vinberg, Invariant theory, in
\emph{Algebraic Geometry IV}, Encyclopaedia of Mathematical Sciences 55,
Springer, 1994, 123--278.
\href{https://doi.org/10.1007/978-3-662-03073-8}{doi:10.1007/978-3-662-03073-8}.

\bibitem{cvAra} D.~Arapura, Motivation for Hodge cycles,
\emph{Adv. Math.} \textbf{207} (2006), 762--781.
\href{https://doi.org/10.1016/j.aim.2006.01.005}{doi:10.1016/j.aim.2006.01.005}.

\bibitem{cvDer} H.~Derksen, Polynomial bounds for rings of invariants,
\emph{Proc. Amer. Math. Soc.} \textbf{129} (2001), 955--963.
\href{https://doi.org/10.1090/S0002-9939-00-05698-7}{doi:10.1090/S0002-9939-00-05698-7}.

\bibitem{cvCLO} D.~A.~Cox, J.~Little and D.~O'Shea,
\emph{Ideals, Varieties, and Algorithms}, fourth edition, Springer, 2015.
\href{https://doi.org/10.1007/978-3-319-16721-3}{doi:10.1007/978-3-319-16721-3}.

\bibitem{cvFulton} W.~Fulton, \emph{Intersection Theory}, second edition,
Ergebnisse der Mathematik und ihrer Grenzgebiete (3) 2, Springer, 1998.
\href{https://doi.org/10.1007/978-1-4612-1700-8}{doi:10.1007/978-1-4612-1700-8}.

\bibitem{cvMil} J.~S.~Milne, The Tate and standard conjectures for
certain abelian varieties, \href{https://arxiv.org/abs/2112.12815}{arXiv:2112.12815}.
Numbering follows the
\href{https://www.jmilne.org/math/articles/tcav2.pdf}{author's version}.

\bibitem{cvKP} H.~Kraft and C.~Procesi,
\href{https://dmi.unibas.ch/fileadmin/user_upload/dmi/Personen/Kraft_Hanspeter/Classical_Invariant_Theory.pdf}{\emph{Classical Invariant Theory. A Primer}},
preliminary version, July 1996.

\bibitem{BeilHT} A.~Beilinson, $p$-adic periods and derived de Rham cohomology, \href{https://arxiv.org/abs/1102.1294v5}{arXiv:1102.1294v5}, \S3.6.

\bibitem{Weil} P.~Deligne, La conjecture de Weil, I, \emph{Publ. Math. IH\'ES} \textbf{43} (1974), 273--307. \href{https://doi.org/10.1007/BF02684373}{doi:10.1007/BF02684373}.

\bibitem{nfMoonen} B.~Moonen, A remark on the Tate conjecture, \href{https://arxiv.org/abs/1709.04489}{arXiv:1709.04489}. See also the \href{https://www.math.ru.nl/~bmoonen/Papers/RTC.pdf}{author's text}.

\bibitem{nfSen} S.~Sen, Lie algebras of Galois groups arising from Hodge--Tate modules,
\emph{Ann. of Math.} (2) \textbf{97} (1973), 160--170.
\href{https://doi.org/10.2307/1970879}{doi:10.2307/1970879}.

\bibitem{SO} G.~I.~Lehrer and R.~B.~Zhang, Invariants of the special orthogonal group and an enhanced Brauer category. \href{https://arxiv.org/abs/1612.03998}{arXiv:1612.03998}.

\bibitem{ffZ} Yu.~G.~Zarhin, Tate classes on self-products of Abelian
varieties over finite fields, \emph{Ann. Inst. Fourier (Grenoble)}
\textbf{72} (2022), 2339--2383.
\href{https://doi.org/10.5802/aif.3483}{doi:10.5802/aif.3483}.

\bibitem{ffZc} Yu.~G.~Zarhin, Corrigendum to \textquotedblleft Tate classes on
self-products of Abelian varieties over finite fields\textquotedblright,
\emph{Ann. Inst. Fourier (Grenoble)} \textbf{75} (2025), 2317--2320.
\href{https://doi.org/10.5802/aif.3724}{doi:10.5802/aif.3724}.

\bibitem{ffLi} Y.~Li, Frobenius relation lattices and finite detection
of the Tate conjecture for powers of K3 surfaces, Hexagon preprint
\href{https://hexagonmath.org/pdf/2612.02647v1}{2612.02647v1} (2026).

\bibitem{ffKM} N.~M.~Katz and W.~Messing, Some consequences of the
Riemann hypothesis for varieties over finite fields,
\emph{Invent. Math.} \textbf{23} (1974), 73--77.
\href{https://doi.org/10.1007/BF01405203}{doi:10.1007/BF01405203}.

\bibitem{ffMil} J.~S.~Milne, The Tate conjecture over finite fields
(AIM talk), \href{https://arxiv.org/abs/0709.3040}{arXiv:0709.3040}.
Numbering follows the
\href{https://jmilne.org/math/articles/2007e.pdf}{author's notes}.

\bibitem{Gr} P.~A.~Griffiths, On the periods of certain rational integrals, I and II, \emph{Ann. of Math.} \textbf{90} (1969), 460--541. \href{https://doi.org/10.2307/1970746}{doi:10.2307/1970746}, \href{https://doi.org/10.2307/1970747}{doi:10.2307/1970747}.

\bibitem{Katz} N.~M.~Katz, \href{https://web.math.princeton.edu/~nmk/dworkfam63.pdf}{Another look at the Dwork family}, in \emph{Algebra, Arithmetic, and Geometry}, Progress in Mathematics \textbf{270}, Birkh\"auser, 2009, 89--126.

\bibitem{Andre} Y.~Andr\'e, Mumford--Tate groups of mixed Hodge structures and the theorem of the fixed part, \emph{Compos. Math.} \textbf{82} (1992), 1--24. \href{https://www.numdam.org/item/CM_1992__82_1_1_0/}{Numdam}.

\bibitem{BBU} G.~Baldi, G.~Binyamini and D.~Urbanik, Algebraic Hodge generic points are dense, \href{https://arxiv.org/abs/2606.08882v3}{arXiv:2606.08882v3} (2026).

\bibitem{Zywina} D.~Zywina, Hilbert's irreducibility theorem and the larger sieve, \href{https://arxiv.org/abs/1011.6465}{arXiv:1011.6465}.

\bibitem{Series10} S.~Pineda Montoya, \emph{Independent specialization of simple factors and products of exceptional motives}, companion preprint, 17 December 2026.

\bibitem{b:mil}
J.~S.~Milne, \emph{Reductive Groups}, course notes, version 2.00,
10 March 2018, \S20.
\href{https://www.jmilne.org/math/CourseNotes/RG.pdf}{Author's text}.

\bibitem{b:et}
P.~Etingof, \emph{Lie groups and Lie algebras}, version 7,
14 December 2026.
\href{https://arxiv.org/abs/2201.09397v7}{arXiv:2201.09397v7}.

\bibitem{fgTao} T.~Tao, \emph{Hilbert's Fifth Problem and Related Topics},
\S1.1, proof of Jordan's theorem. \href{https://terrytao.wordpress.com/wp-content/uploads/2012/03/hilbert-book.pdf}{Author's draft}.

\bibitem{fgSerre} J.-P.~Serre, \emph{Lectures on $N_X(p)$},
Research Notes in Mathematics 11, CRC Press, 2012, Chapter~9.

\bibitem{fgHodge} P.~Deligne, Th\'eorie de Hodge, II,
\emph{Publ. Math. IH\'ES} \textbf{40} (1971), 5--57.
\href{https://doi.org/10.1007/BF02684692}{doi:10.1007/BF02684692}.

\bibitem{fgAmb} E.~Ambrosi, A note on the behaviour of the Tate
conjecture under finitely generated field extensions.
\href{https://arxiv.org/abs/1810.06480}{arXiv:1810.06480}.

\bibitem{ZenodoCode} S.~Pineda Montoya, \emph{Algebraic cycles on products, Dwork quintics and finite tensor tests: computational supplement}, 2026, separate archive. Proposed Zenodo DOI: \href{https://doi.org/10.5281/zenodo.25302368}{10.5281/zenodo.25302368} (deposit of this version not verified).
\end{thebibliography}
\end{document}